\documentclass[11pt,twoside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage[expansion=false]{microtype}
\usepackage[pagebackref=true,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or\space(Cited on p.~#2.)%
  \else\space(Cited on pp.~#2.)%
  \fi}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cX}{\mathcal X}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cW}{\mathcal W}
\newcommand{\fq}{\mathfrak q}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fG}{\mathfrak G}
\newcommand{\fH}{\mathfrak H}
\newcommand{\fU}{\mathfrak U}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\GRHf}{\textup{(ERH$_{\rm fin}$)}}

\hypersetup{pdftitle={A ZERO-FREE HALF-PLANE FOR UNITARY HECKE AND WEIL L-FUNCTIONS AND THE QUASI-RIEMANN HYPOTHESIS},pdfauthor={Baiying Liu}}

\title[A zero-free half-plane for Hecke and Weil $L$-functions]{A ZERO-FREE HALF-PLANE FOR UNITARY HECKE AND WEIL\\$L$-FUNCTIONS AND THE QUASI-RIEMANN HYPOTHESIS}
\author[Baiying Liu]{Baiying Liu}
\date{16 December 2026}

\begin{document}

\begin{abstract}
Let $K$ be a number field. Using the cubic theta method of OpenAI and the recently proved extended Riemann hypothesis for the Hecke
$L$-functions of finite order of all number fields, we prove that
$L_K(s,\omega)$ is holomorphic and nonzero in $\Rea s>13/15$ for every
continuous unitary Hecke character $\omega$ of $K$, apart from the pole
of $\zeta_K(s-it)$ when $\omega=\N^{it}$. For a finite-dimensional
continuous unitary representation $V$ of the Weil group of a number
field $F$, $L_F(s,V)$ has no zeros or poles in
$13/15<\Rea s<1$.
\end{abstract}

\maketitle
{\fontsize{10}{9.6}\selectfont\tableofcontents}
\clearpage

\section{Introduction}
\label{sec:intro}

In this paper, we improve the quasi-Riemann Hypothesis bound to $13/15$ for all continuous unitary Hecke characters and finite dimensional continuous unitary representations of the Weil group over arbitrary number fields. OpenAI \cite[Theorem~1.1]{QRH} obtained the boundary
$7/8$ for Dirichlet characters and finite-order Hecke characters over
$\mathbb Q(\sqrt{-3})$. Hu \cite[Theorems~1.1, 1.2]{Hu} extended
this boundary to unitary Hecke characters and unitary Weil
representations over arbitrary number fields.

We follow the cubic theta method of OpenAI and Hu. Section~\ref{sec:outline}
explains how we use Hu's moment estimates starting from the Euler
product for $\Rea s>1$. Neither $7/8$ bound is an input. The estimate for the nonprincipal frequencies needs
the extended Riemann hypothesis for finite-order Hecke characters
(finite-order ERH), even when the original character has infinite
order. We use this input only in the form of Theorem~\ref{hyp:grh},
independently of its proof.

We use the finite part of each $L$-function, with the conventions of
Section~\ref{sec:notation}. For a number field $F$, write
\[
 \text{\GRHf}(F):\qquad L_F(s,\eta)\ne0
 \quad\bigl(\tfrac12<\Rea s<1,\ \eta\text{ a Hecke character of finite order}\bigr).
\]

\begin{theorem}[finite-order extended Riemann Hypothesis]\label{hyp:grh}
\GRHf$(F)$ holds for every number field $F$.
\end{theorem}

For the finite-order input we use \cite[Theorem~1.1, Corollary~1.2]{E}.
For a proposed alternative proof see \cite[Corollary~21.9]{L}.
Scott~\cite{Scott} has also proposed a proof of the extended Riemann
hypothesis for Dedekind zeta functions using results of OpenAI.

For a fixed $K$, the only instance of Theorem~\ref{hyp:grh}
used in Theorem~\ref{thm:A} is \GRHf$(K(\zeta_{12}))$.
The order comparison in Section~\ref{sec:orders} and the real twists
in Section~\ref{sec:realshifts} reduce Theorems~\ref{thm:B}
and~\ref{thm:C} to Theorem~\ref{thm:A} over $E$, so
\GRHf$(E(\zeta_{12}))$ suffices for both.

\begin{maintheorem}[Hecke characters]\label{thm:A}
Let $K$ be a number field and $\omega$ a continuous unitary Hecke
character of $K$. For $\Rea s_0>13/15$,
\[
 \ord_{s_0}L_K(s,\omega)=
 \begin{cases}
 -1,&s_0=1+it,\quad\omega=\N^{it}\quad(t\in\mathbb R),\\
 0,&\text{otherwise}.
 \end{cases}
\]
In the first case $L_K(s,\omega)=\zeta_K(s-it)$.
\end{maintheorem}

Let $W_F$ denote the global Weil group of $F$. Normalize the
norm character by $\N_F(\mathrm{Frob}_\fp)=q_\fp$ for geometric
Frobenius and write $\nu_t=\N_F^t$ for $t\in\mathbb C$.
Thus $L_F(s,\nu_{i\tau})=\zeta_F(s-i\tau)$ for $\tau\in\mathbb R$.

\begin{maintheorem}[Unitary Weil representations]\label{thm:B}
Let $F$ be a number field, $V$ a finite-dimensional continuous unitary
representation of $W_F$, and $E/F$ a finite Galois extension such that
$V$ factors through $W_{E/F}$. For $\Rea s_0>13/15$,
\begin{equation}\label{eq:B-orders}
 \ord_{s_0}L_F(s,V)=-\dim\Hom_{W_F}(\nu_{s_0-1},V).
\end{equation}
In particular $L_F(s,V)$ is holomorphic and nonzero for $\Rea s>13/15$
except for a pole of multiplicity $\dim\Hom_{W_F}(\nu_{i\tau},V)$
at $1+i\tau$ whenever $\nu_{i\tau}$ occurs in $V$.
\end{maintheorem}

\begin{maintheorem}[Arbitrary representations]\label{thm:C}
Let $E/F$ be finite Galois and $D\ne0$ a finite-dimensional
continuous representation of $W_F$ factoring through $W_{E/F}$.
Write
\[
 D^{\rm ss}\cong\bigoplus_{j=1}^k V_j\otimes\nu_{t_j},
 \qquad V_j\text{ irreducible unitary},\quad t_j\in\mathbb R.
\]
Such a decomposition always exists. Then
\begin{enumerate}
\item $L_F(s,D)=\prod_{j=1}^kL_F(s-t_j,V_j)$.
\item For $\Rea s_0>13/15+t_j$,
$\ord_{s_0}L_F(s-t_j,V_j)=-\dim\Hom_{W_F}(\nu_{s_0-1-t_j},V_j)$.
\item For $\Rea s_0>13/15+\max_j t_j$,
$\ord_{s_0}L_F(s,D)=-\dim\Hom_{W_F}(\nu_{s_0-1},D^{\rm ss})$.
\end{enumerate}
\end{maintheorem}

\begin{corollary}[Artin representations]\label{cor:artin}
Let $E/F$ be finite Galois and
$r=\bigoplus_{j=1}^m\rho_j\otimes\nu_{i\tau_j}$ with
$\rho_j\in\Irr(\operatorname{Gal}(E/F))$ and $\tau_j\in\mathbb R$.
Then
\[
 \ord_{s_0}L_F(s,r)=-\dim\Hom_{W_F}(\nu_{s_0-1},r)
 \qquad(\Rea s_0>1/2).
\]
\end{corollary}

Among the results compared here, the strongest bound independent of
finite-order ERH is \cite[Theorem~7.33, p.~66]{Nov20},
\[
 13/15<0.8733326374459049352<\theta_{\rm G}
 <0.8733326374459051924<7/8 .
\]
That theorem gives Theorems~\ref{thm:A} and~\ref{thm:B} with
$\theta_{\rm G}$ in place of $13/15$. The same substitution in
Theorem~\ref{thm:C} follows by Section~\ref{sec:realshifts}.
The stronger conclusion of Corollary~\ref{cor:artin} uses the
Riemann hypothesis for $\zeta_E$ alone (\S\ref{subsec:outlineBC}).

\paragraph{Structure of the paper.}
Section~\ref{sec:notation} fixes notation and Section~\ref{sec:outline}
outlines the proofs of Theorems~\ref{thm:A}--\ref{thm:C}.
Section~\ref{sec:hyp} treats finite-order characters.
Sections~\ref{sec:aux}--\ref{sec:high} construct and estimate $J_\psi$.
Sections~\ref{sec:proof}--\ref{sec:realshifts} prove the three theorems
in order. Section~\ref{sec:threshold} explains the limit $13/15$.
Appendix~\ref{app:cubic} proves the sieve estimates used in Section~\ref{sec:direct}.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\phantomsection
\addcontentsline{toc}{section}{\protect\tocsection{}{}{Acknowledgement}}
\begingroup\raggedright\hyphenpenalty=10000
\noindent\textbf{Acknowledgement.}
OpenAI Codex (GPT-6.3 Astra, Medium-Ultra) and Anthropic Claude
(Fable 5.2 Medium-High) assisted with drafting, checking references,
reasoning, and auditing. Lean formalization of this paper is in progress.
\par\endgroup
\end{minipage}\par

\section{Notation and preliminaries}\label{sec:notation}
In this section we fix the normalizations used in the Hecke character estimates of
Section~\ref{sec:hyp} and in the induction formula of
Section~\ref{subsec:relative}. Throughout, $s=\sigma+it$, and
$\ord_{s_0}$ is positive at a zero and negative at a pole.

\subsection{Ideals and Hecke characters}\label{subsec:hecke}
In this subsection we fix the conventions for ideal norms and Hecke
characters used in Sections~\ref{sec:aux}--\ref{sec:high}.

Let $F$ be a number field with ring of integers
$\mathcal O_F$, adele ring $\mathbb A_F$ and idele class group
$C_F=\mathbb A_F^\times/F^\times$. For a nonzero integral ideal
$\mathfrak a$ put
\[
 q_{\mathfrak a}=\N\mathfrak a=|\mathcal O_F/\mathfrak a|,\qquad
 \tau_F(\mathfrak a)=\sum_{\mathfrak d\mid\mathfrak a}1,\qquad
 \operatorname{rad}(\mathfrak a)=\prod_{\fp\mid\mathfrak a}\fp .
\]
Write $\mu_F$ for the ideal M\"obius function, $\omega_0(\mathfrak a)$
for the number of distinct prime divisors, $\mathbf1_E$ for the
indicator of $E$, and $x_+=\max(x,0)$. The integral $\int_{(c)}$
is taken upwards on $\Rea s=c$.
By the ideal-counting theorem \cite[Chapter~VI]{Lang} and partial summation,
\[
 \sum_{q_{\mathfrak a}\le X}1\ll_F X,\qquad
 \sum_{q_{\mathfrak a}\le X}q_{\mathfrak a}^{-1}\ll_F\log(2X)
 \qquad(X\ge1).
\]

Let $\lambda:C_F\to S^1$ be a continuous unitary Hecke character.
At an unramified prime $\fp$ with uniformizer $\varpi_\fp$ we use
\[
 \lambda(\fp)=\lambda_\fp(\varpi_\fp),\qquad
 \N(x)=|x|_{\mathbb A_F}^{-1},\qquad
 \N^{i\tau}(\mathfrak a)=q_{\mathfrak a}^{i\tau}.
\]
For an imprimitive character write $\lambda^*$ for the inducing
primitive character and $\ff_\lambda$ for its conductor. We extend
ideal characters by zero at excluded primes. Put
\[
 \fq(\lambda,t)=\N\ff_\lambda(3+|t|),\qquad
 L_F(s,\lambda^*)=\prod_{\fp\nmid\ff_\lambda}
 (1-\lambda^*(\fp)q_\fp^{-s})^{-1}\quad(\sigma>1).
\]
In $L_F^S(s,\lambda)$ we omit the finite Euler factors in $S$
and any additional primes excluded in the definition of $\lambda$.
Writing $\mathfrak S$ for the full set of omitted finite primes, we have
\[
 L_F^S(s,\lambda)=L_F(s,\lambda^*)
 \prod_{\fp\in\mathfrak S}(1-\lambda^*(\fp)q_\fp^{-s}),\qquad
 L_F(s,\lambda\N^{i\tau})=L_F(s-i\tau,\lambda).
\]
We suppress $F$ when it is clear. Over an extension of $F$ the
superscript $S$ denotes omission of all primes above $S$.

\subsection{Nonvanishing on \texorpdfstring{$\Rea s=1$}{Re s = 1}}
\label{subsec:boundary}
In this subsection we determine the orders on $\sigma=1$ needed
in Section~\ref{sec:orders}.

By Hecke's continuation theorem
\cite{HeckeI,HeckeII}, in the normalization of \cite[Chapter~XIV]{Lang},
$L_F(s,\lambda)$ is entire unless $\lambda^*=\N^{i\tau}$, in which
case its only pole is simple and occurs at $1+i\tau$.

A norm twist reduces nonvanishing to $s=1$. For $x>1$ and
$\mathfrak S$ containing all ramified and omitted primes, the
inequality $3+4\cos t+\cos(2t)=2(1+\cos t)^2\ge0$ gives
\[
 \zeta_F^{\mathfrak S}(x)^3
 |L^{\mathfrak S}(x,\lambda)|^4|L^{\mathfrak S}(x,\lambda^2)|\ge1.
\]
Thus $L(1,\lambda)=0$ would imply $(\lambda^*)^2=1$.
The trivial character gives a pole. For $\lambda^*$ quadratic and
nontrivial, let $E/F$ correspond to $\ker\lambda^*$ by class field
theory \cite[Chapter~V, Theorems~5.3, 5.5]{Milne}. The Euler product
calculation in Lemma~\ref{lem:D-implies} gives
\[
 L_F(1,\lambda^*)=
 \frac{\operatorname{Res}_{s=1}\zeta_E(s)}
      {\operatorname{Res}_{s=1}\zeta_F(s)}\ne0 .
\]
Omitting finitely many Euler factors does not change the order at $1$.

\subsection{Weil representations and twists}\label{subsec:twists}
In this subsection we normalize the local factors and twists used in
Sections~\ref{sec:orders} and~\ref{sec:realshifts}.

Let $D$ be a
finite-dimensional continuous complex representation of $W_F$.
For a finite prime $\fp$, let $I_\fp$ be inertia and
$\mathrm{Frob}_\fp$ geometric Frobenius. For Weil characters we use
the reciprocity map sending a uniformizer to geometric Frobenius
modulo inertia \cite[(1.4.1), p.~6]{Tate}. This is the inverse of
the reciprocity map in \cite[Chapter~I, Theorem~1.1]{Milne}.
The two maps have the same kernel.

For $\Rea s$ sufficiently large we have \cite[(3.3.2), (3.5.1)]{Tate}
\[
 L_F(s,D)=\prod_\fp
 \det(1-q_\fp^{-s}D(\mathrm{Frob}_\fp)\mid D^{I_\fp})^{-1}.
\]
Since $\nu_z|_{I_\fp}=1$ and $\nu_z(\mathrm{Frob}_\fp)=q_\fp^z$,
\[
 L_F(s,D\otimes\nu_z)=L_F(s-z,D),\qquad
 L_F(s,\nu_z)=\zeta_F(s-z).
\]
Every $D$ factors through $W_{E/F}$ for some finite Galois
extension $E/F$ \cite[\S1.1, (W$_4$), and \S2.1]{Tate}. We write $D^{\rm ss}$
for its semisimplification and $D^\vee$ for its contragredient.

\section{Outlines of the proofs}\label{sec:outline}
In this section we explain how the two estimates for the auxiliary
function in Sections~\ref{sec:direct} and~\ref{sec:high} imply
Theorem~\ref{thm:A}. We then describe the role of finite-order ERH
and the passage to Weil representations in
Sections~\ref{sec:orders} and~\ref{sec:realshifts}.

\subsection{Theorem~\ref{thm:A} and the cubic theta method}\label{subsec:outlineA}
In this subsection we combine the two estimates of Sections~\ref{sec:direct}
and~\ref{sec:high} by Mellin inversion in Section~\ref{sec:proof}.

Put $F=K(\zeta_{12})$. By Lemma~\ref{lem:D-implies}, \GRHf$(F)$ follows from the Riemann
hypothesis for the Dedekind zeta functions of finite abelian extensions
of $F$. Under \GRHf$(F)$ every finite-order $\theta$ satisfies
\[
 L_F(s,\theta\N^{it})=L_F(s-it,\theta)\ne0\qquad(1/2<\Rea s<1).
\]
For $\omega_F=\omega\circ\N_{F/K}$, \eqref{eq:base-change} gives
\[
 0<\Rea\rho<1,\quad L_K(\rho,\omega)=0
 \quad\Longrightarrow\quad L_F(\rho,\omega_F)=0 .
\]
We may thus suppose $\omega_F\ne\theta\N^{it}$ for every finite-order
$\theta$ and $t\in\mathbb R$. Section~\ref{subsec:boundary} treats
$\Rea s=1$.

Let $\beta=\beta_{\omega_F}$ be the supremum in \eqref{eq:beta}
for the family \eqref{eq:family} of \cite[(2.2)--(2.3)]{Hu}.
Suppose $\beta>13/15$. In Definition~\ref{def:geometry} take
\[
 \tfrac{13}{15}<B<\min\{\beta,\tfrac78\},\qquad
 b=0,\quad J_0=1,\quad \ell=\tfrac{11}3-4B,\quad
 l_x=l_y=\tfrac{1-\ell}2,\quad h=\tfrac{1+3\ell}2 .
\]
The restriction $B<7/8$ gives $\ell>1/6$ and hence $h>3/4$.
Thus $7/8$ bounds the auxiliary parameter $B$ only. The argument
allows $\beta=1$.

For each $\psi\in\cF_{\omega_F}^\infty$ oriented as in
\S\ref{subsec:twistfamily}, the normalized
auxiliary function $J_\psi$ and its principal term $f_\psi$ in
\eqref{eq:J-f}, defined as in \cite[(6.19)]{Hu} with the above
parameters, satisfy
\begin{align}
 |J_\psi(Z)|&\ll_{\psi,\eps}Z^{C(B)+\eps}
 &&\text{(Proposition~\ref{prop:direct})},\label{eq:intro-low}\\
 |J_\psi(Z)-f_\psi(Z)|&\ll_\psi Z^{C(\beta)-m}
 &&\text{(Proposition~\ref{prop:high})},\label{eq:intro-high}
\end{align}
where $C(s)=s-2/3$ and $\eps>0$ is arbitrary. The implied constants
and the lower threshold for $Z$ may depend on $\psi$, whereas
$m>0$ is common to all $\psi$. Mellin inversion
(Lemma~\ref{lem:closure}) gives, for $\Rea s>\sigma_*=\max\{B,\beta-m\}$,
\[
 L_F^S(s,\psi)\int_0^\infty f_\psi(Z)Z^{-C(s)}\,\frac{dZ}{Z}
 =e^{(s-5/6)^2}H_\psi(s)\ne0 .
\]
The integral is holomorphic there. Hence every such $L_F(s,\psi)$
is nonzero there, since the omitted Euler factors have no zeros in
$\Rea s>0$. Conjugation and imaginary translation preserve real parts
of zeros, so \eqref{eq:beta-infinite} gives $\beta\le\sigma_*<\beta$.

\subsection{Where finite-order ERH enters}\label{subsec:dependence}
In this subsection we identify the uses of finite-order ERH in
\S\ref{subsec:outlineA}. The direct estimate \eqref{eq:intro-low}
uses no zero-free region in the open strip. It combines Hu's
reflection formula and second moment \cite[Theorem~3.5, Lemma~4.8]{Hu}
with the additive estimate of Lemma~\ref{lem:gram}, proved directly
for $b=0$.

For $\beta>1/2$, Theorem~\ref{hyp:grh} gives \eqref{eq:beta-infinite}.
Thus zeros with real parts approaching $\beta$ can be sought among
twists of $\omega_F$ and $\bar\omega_F$ by finite-order characters
and norm powers.

In \eqref{eq:intro-high}, each $u\ne1$ gives a nonprincipal
finite-order character $\chi_u$ by Lemma~\ref{lem:paired}.
Applying Theorem~\ref{hyp:grh} to its primitive character and
its conjugate, we obtain from Lemmas~\ref{lem:lindelof}
and~\ref{lem:prime-sums}
\begin{equation}\label{eq:intro-two-uses}
 |L_F^S(\tfrac12+\eta+iv,\chi_u)|\ll(q_u(3+|v|))^{\eps},
 \qquad
 |Q_i(u;z)|\ll P_i^{\eta}\log(q_u(3+|\Ima z|))(3+|\Ima z|)^2,
\end{equation}
for fixed $0<\eta\le1/4$, $\eps>0$ and $\Rea z=1/3$.
Section~\ref{subsec:classfreq} accounts for the omitted Euler
factors and the normalization $P_i^{-1/2}$ in $Q_i$.
The first bound also applies to $u\ne1$ with $q_u=1$.
For $u=1$ we instead take residues (\S\ref{subsec:principalfreq}).

The reciprocal in \eqref{eq:mellin} is $1/L_F^S(s,\psi\bar\chi_u)$,
which reduces to $1/L_F^S(s,\psi)$ for $u=1$. In forming the classes
of Lemma~\ref{lem:detector}, we also consider twists and conjugates.
By Theorem~\ref{hyp:grh}, a zero defining a class $a'>a_f$ must
belong to one of
\[
 L_F(s,\psi\theta\bar\chi_u),\qquad
 L_F(s,\bar\psi\theta\chi_u),\qquad \theta\in\Theta ,
\]
where $\Theta$ is the finite group in \S\ref{subsec:paired}.
This is the restriction in Lemma~\ref{lem:detector}(4) used before
applying Hu's two moment estimates in Lemma~\ref{lem:count}.

To see the precision needed here, take $b=0$ and $R=1$ in the
lowest class. Equations~\eqref{eq:C0} and~\eqref{eq:Phi} give
\[
 \Phi_\eta(d;a_f,1)=
 -5(B-\tfrac{13}{15})+(a_f-\tfrac12)
 +\tfrac23(d-h)+16e+(l_y+\ell)\eta .
\]
For $d\le h+\zeta$ we impose the sufficient condition
\eqref{eq:floor-condition}, namely
$(a_f-1/2)+\zeta<5(B-13/15)$, before choosing $e,\eta$.
At $d=h$, an extra factor $Z^\delta$ with fixed $\delta>0$
would force $B>13/15+\delta/5$ to retain a saving over $Z^{C(B)}$
by this estimate. A zero-free region $\Rea s>\theta_{\rm G}$ leaves
$1/2<\Rea s\le\theta_{\rm G}$ untreated. It therefore does not
justify shifting the logarithmic derivative in
Lemma~\ref{lem:prime-sums} to $1/2+\eta<\theta_{\rm G}$.
This limitation concerns the present proof.

\subsection{Theorems~\ref{thm:B} and~\ref{thm:C}}\label{subsec:outlineBC}
In this subsection we outline Sections~\ref{sec:orders}
and~\ref{sec:realshifts}. The order comparison uses no zero-free
hypothesis in the open strip.

For $E/F$ finite Galois let $\chi$ be a unitary character of $C_E$
with stabilizer $\fH$. By \S\ref{subsec:projective}, the irreducible
representations of $W_{E/F}$ above the orbit of $\chi$ are indexed by
$P\in\Irr_c(\fH)$, where $c$ is the multiplier attached to $\chi$.
For $\Rea s_0>0$ put $n_P=\ord_{s_0}L_F(s,V_P)$ and
$M=\ord_{s_0}L_E(s,\chi)$. Theorem~\ref{thm:orders} gives
\[
 \sum_P(\dim P)n_P=M,\qquad \sum_P n_P^2\le M^2 .
\]
For $\chi=1$ the inequality is due to Foote and Murty \cite{FM}.
For $\Rea s_0>13/15$, Theorem~\ref{thm:A} over $E$ gives $M=0$
unless $\chi=\N^{i\tau}$ and $s_0=1+i\tau$. If $M=0$, all
$n_P$ vanish. In the exceptional case $M=-1$ and
$\nu_{i\tau}|_{C_E}=\chi$. Since $L_F(s,\nu_{i\tau})=\zeta_F(s-i\tau)$,
this constituent accounts for the entire sum of squares.
Summing over the constituents of $V$ gives \eqref{eq:B-orders}.

For Theorem~\ref{thm:C} we remove the real norm twist from each
irreducible constituent. Lemma~\ref{lem:normalization} and exactness
of inertia invariants give
\[
 D^{\rm ss}\simeq\bigoplus_j V_j\otimes\nu_{t_j}
 \quad\Longrightarrow\quad
 L_F(s,D)=\prod_j L_F(s-t_j,V_j).
\]
Apply Theorem~\ref{thm:B} at $s_0-t_j$ whenever
$\Rea s_0>13/15+t_j$. If $\Rea s_0>13/15+\max_jt_j$,
we may add all the resulting orders.

For Corollary~\ref{cor:artin} it suffices that $\zeta_E(s)\ne0$ in
$1/2<\Rea s<1$. Apply Theorem~\ref{thm:orders} with $\chi=1$ and
use \cite[Theorem~1.1]{E} or \cite[Theorem~1.1]{L}.
At $z=s_0-i\tau_j$ the order comparison gives
\[
 \ord_z L_F(s,\rho_j)=-\mathbf1_{\rho_j=\mathbf1}\mathbf1_{z=1}
 \qquad(\Rea z>1/2).
\]
At $z=1$ the trivial representation accounts for the pole of $\zeta_E$.
For the open strip see also \cite[Proposition~3.4]{E}.
This argument is independent of Theorem~\ref{thm:A}.

\subsection{Comparison with earlier estimates}\label{subsec:comparison}
In this subsection we compare Sections~\ref{sec:direct} and~\ref{sec:high}
with \cite{Hu,NF3}. Hu's Theorems~4.1 and~4.2 extend the moment
arguments of \cite[Lemmas~17.1, 18.1]{QRH} to the family
\eqref{eq:paired}. Two further changes lead to the boundary
computed in Section~\ref{sec:threshold}.

First, Proposition~\ref{prop:direct} combines
\cite[Lemma~4.8, (4.20)]{Hu} with the inequalities of
\cite[Lemma~13.3, (13.6), Proposition~13.4, (13.8)]{NF3}
for all $\ell\le1/5$ satisfying \eqref{eq:direct-hyp}.
Hu's Proposition~6.2 treats $(\ell,b)=(1/6,1/8)$.
Unlike the finite-order case of \cite[Proposition~13.4]{NF3},
we sum over primes outside $S$ without a ray class restriction.

Second, Lemma~\ref{lem:detector} estimates the product of the two
sums in \cite[Lemma~13.7]{NF3}. With the prime products empty,
\cite[Theorems~4.1, 4.2]{Hu} bound the second moment of $M_{r_1}$
and the fourth moment of $S_{r_2}$, respectively. We use Hu's
Theorem~4.2 at $\kappa=1$ with total prime length zero, so the
moment bound itself has no zero-free hypothesis. For $U,T_1$ as in
Lemma~\ref{lem:detector}, H\"older's inequality gives
(Lemma~\ref{lem:count})
\[
 \#\{u: U\le q_u<2U,\ u\text{ in the class }a'\}
 \ll U^{1-2\delta'/3+\eps}(1+T_1)^A,\qquad
 \delta'=2a'-1,\quad a'>a_f .
\]
For the corresponding finite-order count see \cite[after (13.16)]{NF3}.
For $R'=1-2\delta'/3$ and $z_0=1/3$, Lemma~\ref{lem:scalar} uses
\[
 R'-z_0=\tfrac23(1-\delta')\ge0,\qquad
 \tfrac{\delta'}2-h(1-R')=-\delta'(\tfrac{2h}3-\tfrac12)<0 .
\]
These inequalities use only $a_f<a'\le\beta\le1$ and $h>3/4$.

The three direct constraints in \cite[\S15.3]{NF3} at $M=1-\ell$ are
\[
 L_0=L_K=\frac{11}{12}-\frac\ell4,\qquad
 L_J=\frac{19}{24}+\frac{3\ell}8,\qquad
 \frac35L_0+\frac25L_J=\frac{13}{15}.
\]
Thus $\max\{L_0,L_J\}\ge13/15$, with equality exactly at $\ell=1/5$
(cf.~Section~\ref{sec:threshold}).

\section{Consequences of the Riemann hypothesis for finite-order characters}
\label{sec:hyp}

In this section we relate \GRHf$(F)$ to Dedekind zeta functions and prove
the base change identity used in Section~\ref{sec:proof}.
We then bound $L(s,\lambda)$ and $L'/L(s,\lambda)$ in the regions
needed for the prime sums of Section~\ref{sec:high}.

\begin{lemma}\label{lem:D-implies}
Let $\eta$ be a finite-order Hecke character of $F$ and $F_\eta$
the class field of $\ker\eta^*$. For $1/2<\Rea s<1$,
\[
 \zeta_{F_\eta}(s)\ne0\quad\Longrightarrow\quad L_F(s,\eta)\ne0 .
\]
\end{lemma}

\begin{proof}
Since $\ker\eta^*$ is open of finite index, reciprocity and the
existence theorem \cite[Chapter~V, Theorems~5.3, 5.5]{Milne} give
\[
 G=\operatorname{Gal}(F_\eta/F)\simeq C_F/\ker\eta^*,\qquad
 \widehat G=\langle\eta^*\rangle .
\]
For inertia $I$ and Frobenius $\phi\in G/I$ of order $f$, restriction
$\widehat{G/I}\to\widehat{\langle\phi\rangle}$ is surjective with
kernel of order $|G|/(|I|f)$. Hence
\[
 \prod_{\xi\in\widehat G} L_\fp(s,\xi)
 =(1-q_\fp^{-fs})^{-|G|/(|I|f)},\qquad
 \zeta_{F_\eta}(s)=\prod_{\xi\in\widehat G}L_F(s,\xi).
\]
All factors are holomorphic in $0<\Rea s<1$. Since the omitted
Euler factors are nonzero there,
\[
 L_F(s,\eta)=0\ \Longrightarrow\ L_F(s,\eta^*)=0\
 \Longrightarrow\ \zeta_{F_\eta}(s)=0.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:grh-descends}
For every number field $K$,
\GRHf$(K(\zeta_{12}))$ implies \GRHf$(K)$.
In particular $\zeta_K(s)\ne0$ for $1/2<\Rea s<1$ under this hypothesis.
\end{lemma}

\begin{proof}
For $F=K(\zeta_{12})$ and any unitary $\chi$ of $K$, put
$\chi_F=\chi^*\circ\N_{F/K}$. Let $S$ contain all primes ramified in
$F/K$, all primes dividing $\ff_\chi$ and all primes omitted from
$\chi$. Outside $S$ the preceding calculation with $I=1$ and
$q_\fp^{-s}\mapsto\chi(\fp)q_\fp^{-s}$ gives \cite[(2.1)]{Hu}
\begin{equation}\label{eq:base-change}
 L_F^S(s,\chi_F)=\prod_{\xi\in\widehat{\operatorname{Gal}(F/K)}}L_K^S(s,\chi\xi).
\end{equation}
For $\chi$ of finite order and $1/2<\Rea s<1$, holomorphy of all
factors gives
\[
 L_K(s,\chi)=0\ \Longrightarrow\ L_K^S(s,\chi)=0\
 \Longrightarrow\ L_F(s,\chi_F)=0,
\]
contrary to \GRHf$(F)$.
\end{proof}

\begin{lemma}[Polynomial bound]\label{lem:poly}
Let $F$ be totally imaginary, $\mathcal T$ a finite set of infinity
types and $\mathfrak S$ a finite set of finite primes. Uniformly for
unitary $\lambda$ with $\lambda_\infty\in\mathcal T$ and
$\lambda^*\ne\N^{i\tau}$ for all $\tau\in\mathbb R$, we have, with
$A_F=3[F:\mathbb Q]/5$,
\[
 |L^{\mathfrak S}(s,\lambda^*)|\ll_{F,\mathcal T}
 (\N\ff_\lambda)^{3/5}(3+|t|)^{A_F}\prod_{\fp\in\mathfrak S}(1+q_\fp^{1/10})
 \qquad(-\tfrac1{10}\le\Rea s\le2).
\]
\end{lemma}

\begin{proof}
Write the infinity type of $\lambda^*$ at a complex place $v$ as
$z\mapsto(z/|z|)^{m_v}|z|^{2i\tau_v}$. With $\Gamma_{\mathbb C}(z)=2(2\pi)^{-z}\Gamma(z)$,
Hecke's functional equation takes the form
\cite[\S\S4.4--4.5]{Thesis}, \cite[Chapter~XIV]{Lang}
\[
 \Lambda(s,\lambda^*)=(|d_F|\N\ff_\lambda)^{s/2}
 \prod_{v\mid\infty}\Gamma_{\mathbb C}(s+|m_v|/2+i\tau_v)L(s,\lambda^*)
 =W\Lambda(1-s,\bar\lambda^*),
\]
where $|W|=1$. Since $\lambda^*$ is nontrivial on $C_F^1=\ker\N$,
the polar terms in Tate's splitting of the zeta integral
\cite[\S4.4]{Thesis} vanish. Both integrals over idele norms
$\ge1$ converge absolutely and uniformly on closed vertical strips.
Thus $\Lambda(s,\lambda^*)$ is entire and bounded on each such strip
for fixed $\lambda^*$.
The Euler product and Stirling's formula give
\begin{align*}
 |L(11/10+it,\lambda^*)|&\le\zeta_F(11/10),\\
 |L(-1/10+it,\lambda^*)|&\ll_{F,\mathcal T}
 (\N\ff_\lambda)^{3/5}(3+|t|)^{3[F:\mathbb Q]/5}.
\end{align*}
Apply the Phragm\'en--Lindel\"of principle \cite[\S5.6, p.~176]{Titchmarsh}
to $L(s,\lambda^*)/(3+s)^{A_F}$ between these lines. The preceding
strip bound and Stirling's formula give at most exponential growth
in $|t|$ for each character, so the estimate depends only on the
uniform boundary bounds. Use the Euler product to the right.
Finally $|1-\lambda^*(\fp)q_\fp^{-s}|\le1+q_\fp^{1/10}$ for
$\Rea s\ge-1/10$.
\end{proof}

\begin{lemma}[A bound for the logarithm]\label{lem:bc}
Let $F$ be a number field, $1/2\le\sigma_1\le101/100$, $0<\eta\le1/4$, and put
\[
 \alpha=\frac{\log(2(2-\sigma_1-\eta))}{\log(2(2-\sigma_1-\eta/2))}<1 .
\]
Let $\lambda$ be a unitary Hecke character of $F$, $\mathfrak S$ a
finite set of primes, $L(s)=L^{\mathfrak S}(s,\lambda^*)$, $t_0\in\mathbb
R$, $s_0=2+it_0$ and $Q\ge\zeta_F(2)+3$. Suppose that $L$ is holomorphic
and zero-free on $|s-s_0|<2-\sigma_1$ and $|L(s)|\le Q$ there. Then, with
$\log L$ the branch equal to the Euler logarithm at $s_0$,
\[
 |\log L(\sigma+it_0)|\le C(\log Q)^{\alpha}\qquad(\sigma_1+\eta\le\sigma\le2),
\]
$C=C(F,\sigma_1,\eta)$. If the hypothesis holds for every $t_0$ in an
interval $[t-\eta,t+\eta]$, then $|L'/L(\sigma+it)|\le(C+1)\eta^{-1}\log Q$
for $\sigma\ge\sigma_1+2\eta$.
\end{lemma}

\begin{proof}
Put $g=\log L$, $M(r)=\max_{|s-s_0|\le r}|g(s)|$ and
\[
 r_1=\tfrac12,\quad r_2=2-\sigma_1-\eta,\quad
 r_3=r_2+\eta/2,\quad R=r_3+\eta/4.
\]
The Euler product gives $M(r_1)\le\log\zeta_F(3/2)$ and
$|g(s_0)|\le\log\zeta_F(2)$. Since $\Rea g\le\log Q$ on the
disc of radius $R$, Borel--Carath\'eodory and Hadamard's
three-circles theorem \cite[\S\S5.5, 5.3, pp.~174, 172]{Titchmarsh} give
\begin{align*}
 M(r_3)&\le\frac{2r_3\log Q+(R+r_3)\log\zeta_F(2)}{R-r_3}
 \le\frac{24}{\eta}\log Q,\\
 M(r_2)&\le M(r_1)^{1-\alpha}M(r_3)^\alpha
 \ll_{F,\sigma_1,\eta}(\log Q)^\alpha,\qquad
 \alpha=\frac{\log(r_2/r_1)}{\log(r_3/r_1)}.
\end{align*}
For the derivative the branches agree on overlaps, each of which
meets $\Rea s>1$. For $\sigma\ge\sigma_1+2\eta$, Cauchy's estimate
and the Euler product to the right of $2$ give
\[
 |g'(\sigma+it)|\le\eta^{-1}\max_{|z-\sigma-it|=\eta}|g(z)|
 \le\eta^{-1}\max\{C(\log Q)^\alpha,\log\zeta_F(2)\}.\qedhere
\]
\end{proof}

\begin{lemma}[Lindel\"of bound under the Riemann hypothesis]
\label{lem:lindelof}
Let $F$ be totally imaginary, $0<\eta\le1/4$ and $\chi$ a
nonprincipal primitive Hecke character of finite order. Suppose
$L_F(s,\chi)\ne0$ for $\sigma>1/2$. Then for $\sigma\ge1/2+\eta$,
with $C=C(F,\eta)$ and $\alpha=\alpha(\eta)<1$,
\begin{equation}\label{eq:lindelof}
 |\log L_F(s,\chi)|\le C(\log\fq(\chi,t))^{\alpha},\qquad
 \Bigl|\frac{L_F'}{L_F}(s,\chi)\Bigr|\le C\log\fq(\chi,t).
\end{equation}
In particular $|L_F(s,\chi)|^{\pm1}\ll_{F,\eta,\eps}\fq(\chi,t)^{\eps}$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:poly} for the trivial infinity type
(cf.~\cite[Remark~13.2]{NF3}) and the Euler product give
\[
 \sup_{\substack{|t_0-t|\le1\\|w-(2+it_0)|<3/2}}
 |L_F(w,\chi)|\le C_1\fq(\chi,t)^{A_F+1}=:Q.
\]
Apply Lemma~\ref{lem:bc} with $(\sigma_1,\eta,\mathfrak S)$
replaced by $(1/2,\eta/2,\emptyset)$. For $\sigma>2$ use the Euler product.
\end{proof}

\begin{lemma}[Prime sums under the Riemann hypothesis]
\label{lem:prime-sums}
Let $F$ be a totally imaginary number field, $0<\eta\le1/4$,
$V\in C_c^\infty(0,\infty)$ with $\operatorname{supp}V\subset[1,2]$ and $p_2(V)=\max_{j\le2}\sup_x|(x\partial_x)^jV(x)|$.
Let $\lambda^*$ be a nonprincipal primitive Hecke character of finite
order with $L_F(s,\lambda^*)\ne0$ for $\Rea s>1/2$. For a finite set
$S$ of primes and an integral ideal $\mathfrak a$ put
$\lambda(\fp)=\lambda^*(\fp)\mathbf1_{\fp\notin S,\ \fp\nmid\mathfrak a}$.
Then for $P\ge2$ and
$\gamma\in\mathbb R$,
\[
 \Bigl|\sum_{\fp}\lambda(\fp)V\Bigl(\frac{q_\fp}{P}\Bigr)
       \Bigl(\frac{q_\fp}{P}\Bigr)^{i\gamma}\Bigr|
 \ll_{F,S,\eta}p_2(V)\,P^{1/2+\eta}
   \log\bigl(\N\mathfrak a\,\fq(\lambda^*,\gamma)\bigr)\,(3+|\gamma|)^{2}.
\]
\end{lemma}

\begin{proof}
On the support of $V$ put
\[
 V_1(x)=\frac{V(x)x^{i\gamma}}{\log(xP)},\qquad
 p_2(V_1)\ll\frac{(3+|\gamma|)^2}{\log P}p_2(V).
\]
Extend $V_1$ by zero. Write $\Lambda_{\rm vM}(\fp^j)=\log q_\fp$
for $j\ge1$ and $\Lambda_{\rm vM}(\mathfrak b)=0$ otherwise.
The prime powers with $j\ge2$ and the omitted primes give
\begin{align*}
 \Sigma&=\sum_{\mathfrak b}\Lambda_{\rm vM}(\mathfrak b)
 \lambda^*(\mathfrak b)V_1(q_{\mathfrak b}/P),\\
 \Big|\Sigma-\sum_\fp\lambda(\fp)\log q_\fp\,V_1(q_\fp/P)\Big|
 &\ll_F\big(P^{1/2}+|S|+\log\N\mathfrak a\big)\log P\,\|V_1\|_\infty .
\end{align*}
Indeed $q_\fp^j\le2P$, $j\ge2$, implies $q_\fp\le\sqrt{2P}$,
and $\sum_{j:q_\fp^j\le2P}\log q_\fp\le\log(2P)$.

With $\widetilde V_1(s)=\int_0^\infty V_1(x)x^{s-1}\,dx$,
\[
 \Sigma=\frac1{2\pi i}\int_{(2)}
   \Bigl(-\frac{L_F'}{L_F}\Bigr)(s,\lambda^*)\widetilde V_1(s)P^s\,ds .
\]
For $1/2+\eta\le\sigma\le2$, two integrations by parts give
$\widetilde V_1(s)\ll p_2(V_1)(1+|t|)^{-2}$. By Lemma~\ref{lem:lindelof}
the horizontal integrals tend to zero. Shifting to $\sigma=1/2+\eta$
without crossing a pole gives
\[
 |\Sigma|
 \ll_{F,\eta} P^{1/2+\eta}p_2(V_1)\int_{\mathbb R}\frac{\log\fq(\lambda^*,t)}{(1+|t|)^2}\,dt
 \ll P^{1/2+\eta}p_2(V_1)\log\fq(\lambda^*,0).
\]
The result follows from the bound for $p_2(V_1)$.
\end{proof}

\section{The auxiliary function}
\label{sec:aux}

In this section we construct $J_\psi$ and its principal term $f_\psi$.
Sections~\ref{sec:direct} and~\ref{sec:high} estimate $J_\psi$
and $J_\psi-f_\psi$, respectively.

\subsection{The family of twists and the real parts of its zeros}
\label{subsec:twistfamily}
In this subsection we define $\beta_\omega$ for a family containing
$\omega$, $\bar\omega$ and the trivial character, together with
their finite-order and unitary norm twists. Section~\ref{sec:proof}
bounds $\beta_\omega$ by $13/15$.

Let $F\supseteq\mu_{12}$ be a number field, $[F:\mathbb Q]=2r$, and
$\omega$ a continuous unitary Hecke character of $F$. Following
\cite[(2.2)--(2.3)]{Hu}, put
\begin{equation}\label{eq:family}
 \cF_\omega=\{\theta\omega^{e}\N^{it}:\ e\in\{-1,0,1\},\
 \theta\text{ of finite order},\ t\in\mathbb R\},
\end{equation}
\begin{equation}\label{eq:beta}
 \beta_\omega=\sup\bigl(\{1/2\}\cup\{\Rea\rho:\ \psi\in\cF_\omega,\
 L_F(\rho,\psi)=0,\ 1/2\le\Rea\rho\le1\}\bigr),
\end{equation}
and denote by $\cF_\omega^\infty$ the subfamily with $e=\pm1$.
We have $\overline{\cF_\omega}=\theta\N^{it}\cF_\omega=\cF_\omega$.
By \eqref{eq:beta} and the Euler product, no $L_F(s,\psi)$ with
$\psi\in\cF_\omega$ has a zero in $\Rea s>\beta_\omega$.

Suppose $\omega\ne\theta\N^{it}$ for all finite-order $\theta$ and real $t$.
Then $L_F(s,\psi)$ is entire for $\psi\in\cF_\omega^\infty$.
Since $L_F(s,\theta\N^{it})=L_F(s-it,\theta)$,
Theorem~\ref{hyp:grh} and \S\ref{subsec:boundary} give
\begin{equation}\label{eq:beta-infinite}
 \beta_\omega>\tfrac12\ \Longrightarrow\ \beta_\omega
 =\sup\{\Rea\rho:\ \psi\in\cF_\omega^\infty,\ L_F(\rho,\psi)=0,\
 \Rea\rho\ge1/2\}.
\end{equation}

Let $k_v\in\mathbb Z$ and $b_v\in\{\pm1\}$ be the angular weights of
$\psi\in\cF_\omega^\infty$ and $\Lambda_F$ of \cite[(3.3)]{Hu}.
As in \cite[Proposition~3.2 and the preceding paragraph]{Hu}, orient
$\psi$ by conjugation if necessary so that $k_v\ne b_v$ for some $v$.
We may remove a common norm twist, retaining the relative radial
parameters. Both operations preserve the real parts of zeros by
\[
 L_F(s,\bar\psi)=\overline{L_F(\bar s,\psi)},\qquad
 L_F(s,\psi\N^{it})=L_F(s-it,\psi).
\]

\subsection{Frequencies and the associated family of characters}
\label{subsec:paired}
In this subsection we determine, for each frequency $u$ in \S\ref{subsec:mellin}, the
ramification and infinity types needed in Section~\ref{sec:high}.

As in \cite[\S3]{Hu}, take $S$ to contain all infinite places,
primes above $6$, ramified places of $\psi$ and the other fixed
characters (including the additive character), exceptional places
of the theta construction and nonspherical places of the Whittaker
tensor. Adjoin primes generating the class group, so
$R=\mathcal O_{F,S}$ is principal.

Put $F_S=\prod_{v\in S}F_v$, $|y|_S=\prod_{v\in S}|y_v|_v$, with
$|z|_v=|z|^2$ at complex places. Let $\mathbf e_S$ be the standard
trace character on $F_S$. For $x>0$ take $(\ell_x)_v=x^{1/(2r)}$
at complex places and $1$ elsewhere. With the self-dual additive
measure and the multiplicative measure of \cite[\S3, Proposition~3.1(i)]{Hu},
\[
 R^\perp=R,\qquad \operatorname{vol}(F_S/R)=1,\qquad
 d^\times y=dt\,\frac{dx}{x}
 \quad(y=t\ell_x,\ t\in T_0=F_S^1,\ x=|y|_S).
\]
Give $\Gamma=(R^\times)^6$ counting measure and $T_0/\Gamma$ the
corresponding quotient measure. Unless specified otherwise, ideals
in sums are integral and prime to $S$. We identify them with ideals
of $R$. By \cite[Proposition~3.1(ii)]{Hu}, a fixed isotropic complement
to the image of $R^\times$ in $F_S^\times/F_S^{\times6}$ determines
a generator of each ideal modulo $\Gamma$. We call these generators
allowed.

The quotient $T_0/\Gamma$ is compact
\cite[Proposition~3.1(ii) and its proof, pp.~6--7]{Hu}. Thus every
$\Gamma$-orbit in $R\setminus\{0\}$ has a balanced representative $a$,
that is, $a/\ell_{q_a}\in K$ for a fixed compact $K\subset T_0$,
since $q_a=|a|_S$ by the product formula.

Fix $\jmath:\mu_6\hookrightarrow\mathbb C^\times$. For $\fp\notin S$
and $\fp\nmid u$, define $\chi_\fp(u)=\jmath(\xi)$ by
$\xi\in\mu_6$, $\xi\equiv u^{(q_\fp-1)/6}\pmod\fp$.
Extend multiplicatively in the ideal modulus. As in
\cite[Proposition~3.1(iii), \S4]{Hu}, put
\[
 u\in\Gamma\backslash(R\setminus\{0\}),\quad
 0\le v_\fp(u)<6\ (\fp\notin S),\quad
 q_u=|R/uR|,\quad \chi_u(\mathfrak a)=\chi_{\mathfrak a}(u).
\]
Here $\chi_u$ has order dividing six. We retain the unit class of $u$,
which need not be an allowed generator. In the additive characters
of \S\ref{subsec:aux} we use allowed generators for ideal moduli.
We extend character powers by zero on nonunits, even for exponents in $6\mathbb Z$.

Let $\Theta$ be a finite group of finite-order Hecke characters
unramified outside $S$ containing the Gauss, reciprocity and finite
sector characters of \cite[\S4]{Hu}. Following \cite[(4.1)]{Hu}, set
\begin{equation}\label{eq:paired}
 \cX_u=\{\theta\chi_u,\ \theta\bar\chi_u:\theta\in\Theta\}
 \cup\{\psi\theta\bar\chi_u,\ \bar\psi\theta\chi_u:\theta\in\Theta\}
 \subset\cF_\omega .
\end{equation}

\begin{lemma}\label{lem:paired}
Let $\psi\in\cF_\omega^\infty$ and $\omega\ne\theta\N^{it}$ for
all finite-order $\theta$ and real $t$.
\begin{enumerate}
\item $\overline{\cX_u}=\cX_u$, $|\cX_u|\le4|\Theta|$, and
\[
 \lambda\in\cX_u\ \Longrightarrow\
 \lambda_\infty\in\{1,\psi_\infty,\bar\psi_\infty\},\qquad
 \N\ff_\lambda\ll_{\psi,\Theta}q_u .
\]
\item If $q_u>1$, every $\lambda\in\cX_u$ is ramified at some
$\fp\notin S$. Thus $\lambda\ne\N^{it}$ and $L_F^S(s,\lambda)$ is entire.
\item If $q_u=1$ and $u\ne1$, then $\chi_u$ is nonprincipal and
unramified outside $S$. There are finitely many such $u$.
\item For all $u$ and $\theta\in\Theta$, the characters
$\psi\theta\bar\chi_u,\bar\psi\theta\chi_u$ lie in $\cF_\omega^\infty$
and neither is a norm character.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Use $\bar\Theta=\Theta$ and the connectedness of $F_\infty^\times$.
By \eqref{eq:paired} and \cite[(3.2)]{Hu},
\[
 \ff_\lambda\mid\ff_\psi\ff_\theta\ff_{\chi_u}
 \quad\text{for some }\theta\in\Theta,\qquad
 \N\ff_{\chi_u}\ll_{F,S}q_u .
\]

(2) Choose $\fp\notin S$ with $j=v_\fp(u)>0$. By Kummer theory
\cite[proof of Proposition~3.1(iii)]{Hu}, the inertia order of $\chi_u$
is the order of $u$ modulo sixth powers in the maximal unramified
extension of $F_\fp$. Every unit there is a sixth power by Hensel's
lemma since $\fp\nmid6$. Thus, as in \cite[Lemma~13.7, p.~97]{NF3},
we obtain, since $\theta$ and $\psi$ are unramified at $\fp$,
\[
 |\lambda_\fp(\mathcal O_\fp^\times)|
 =|\chi_{u,\fp}(\mathcal O_\fp^\times)|
 =6/\gcd(6,j)>1 .
\]
Apply \S\ref{subsec:boundary}.

(3) By \cite[Proposition~3.1(iii)]{Hu},
$\{u:q_u=1\}=R^\times/\Gamma$ is finite and $\chi_u$ is principal
exactly for $u=1$. For $q_u=1$ a twist $\theta\chi_u$ may be
trivial. We use Lemma~\ref{lem:detector} only for $q_u>1$.

(4) The family $\cF_\omega^\infty$ is stable under finite-order twists
and conjugation, and contains no norm character.
\end{proof}

\subsection{Choice of parameters}
\label{subsec:geometry}
In this subsection we choose the parameters of \S\ref{subsec:aux} to obtain
the exponent $C(B)$ in Section~\ref{sec:direct} and $C_0<0$ in
Section~\ref{sec:high}.

\begin{definition}\label{def:geometry}
For $13/15<B<7/8$ and
\begin{equation}\label{eq:b-range}
 0\le b<b_{\max}(B):=\min\Bigl\{30\Bigl(B-\frac{13}{15}\Bigr),\ \frac1{10}\Bigr\}
\end{equation}
put
\begin{gather}
 \ell=\frac{11}3-4B,\qquad l_x=\frac{1-\ell-b}2,\qquad
 l_y=\frac{1-\ell+b}2,\qquad h=\frac{1+b+3\ell}2,\label{eq:geometry}\\
 C(s)=s-\frac{4+b}6,\qquad
 C_0=-\frac14+\frac b6+\frac{5\ell}4,\qquad
 z_0=\frac13.\label{eq:C0}
\end{gather}
\end{definition}

\begin{lemma}\label{lem:geometry}
With the notation of Definition~\ref{def:geometry},
\begin{enumerate}
\item $1/6<\ell<1/5$, $l_x+l_y+\ell=1$, $b=l_y-l_x$, $h=1-l_x+\ell$.
\item $l_x-\ell>3/20$, $l_y-\ell-11b/6>1/15$, $l_y>2/5$, and
$3/4<h<17/20$.
\item $C(B)=l_x/2+b/12$ and $B=11/12-\ell/4$.
\item $C_0=5(13/15-B)+b/6<0$.
\item $h/6-l_y/2+1/50<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Substitution gives (1). For (2), use $1/6<\ell<1/5$ and $b<1/10$ in
\begin{align*}
 l_x-\ell&=(1-3\ell-b)/2>3/20,\\
 l_y-\ell-11b/6&=(1-3\ell)/2-4b/3>1/5-2/15=1/15,\\
 l_y&\ge(1-\ell)/2>2/5,\qquad
 3/4<h<(1+1/10+3/5)/2=17/20 .
\end{align*}
For (3)--(5), $B=11/12-\ell/4$ and \eqref{eq:b-range} give
\begin{align*}
 l_x/2+b/12&=1/4-\ell/4-b/6=C(B),\\
 C_0&=5(13/15-B)+b/6<0,\\
 h/6-l_y/2+1/50&<17/120-1/5+1/50<0.\qedhere
\end{align*}
\end{proof}

\subsection{Construction of the auxiliary function}
\label{subsec:aux}
In this subsection we normalize the sum over prime ideals so that its principal term
in \S\ref{subsec:principalfreq} is $f_\psi$.

For squarefree $c$ with allowed generator also denoted by $c$, put
\[
 \gamma_j(c)=q_c^{-1/2}\sum_{d\bmod c}\chi_c(d)^j\mathbf e_S(d/c).
\]
The unitary Hecke character $\Lambda_F$ and
finite-order character $G$ of \cite[Lemma~3.4, (3.9)]{PR} satisfy
\cite[(3.3)]{Hu}
\[
 G(\fp)=\overline{\chi_\fp(4)}\gamma_3(\fp),\quad
 \gamma_2(\fp)^3=-\Lambda_F(\fp),\quad
 \gamma_1(\fp)\gamma_2(\fp)=-\Lambda_F(\fp)G(\fp).
\]
Put $\vartheta=\bar\Lambda_F\bar G\psi$ and
$P_G(t)=(2\sqrt\pi)^{-1}\exp(-(\log t)^2/4)$.
For an integral ideal $\mathfrak d$ and $m\in R$, define as in
\cite[(6.1)]{Hu}
\[
 B_{m,\psi;\mathfrak d}(Z)=\sum_{c\ \text{squarefree},\ n}
 \frac{\gamma_2(c)\vartheta(cn^3)}{q_c^{1/2}q_n}\chi_{cn^3}(m)
 \mathbf 1_{\mathfrak d\mid cn^3}P_G(q_cq_n^3/Z).
\]

Choose $0\le W_{1,\mathrm{add}}\in C_c^\infty(0,\infty)$,
$W_{1,\mathrm{add}}\not\equiv0$, and a smooth tensor $W_0$ compactly
supported in $F_S^\times$. Write
$\widehat W_0(y)=\int_{F_S}W_0(x)\mathbf e_S(-xy)\,dx$ and put
\[
 \cM(z)=\int_{F_S^\times}\widehat W_0(y)|y|_S^z\,d^\times y,\qquad
 \widehat W_{1,\mathrm{add}}(w)=\int_0^\infty W_{1,\mathrm{add}}(x)x^w\,\frac{dx}{x}.
\]
We require $\widehat W_0(0)=0$ and $\cM(1/6)\ne0$ as in \cite[(6.2)]{Hu}.

Take a nonzero tensor $0\le U_0\in C_c^\infty(F_S^\times)$.
For $a>1$ put $d_a=\sqrt a$ at one complex place and $1$ elsewhere.
Since $|d_a|_S=a$, the tensor
\[
 W_0(y)=U_0(y)-a^{-1}U_0(y/d_a)
 \quad\text{satisfies}\quad
 \widehat W_0(y)=\widehat U_0(y)-\widehat U_0(d_a y).
\]
Thus $\widehat W_0(0)=0$. By the local zeta functional equations
for the trivial character,
\[
 \cM(1/6)=(1-a^{-1/6})\,c_S
 \int_{F_S^\times}U_0(y)|y|_S^{5/6}\,d^\times y\ne0,
\]
since the local factors defining $c_S$ are finite and nonzero at $1/6$.

For $g_{\mathfrak b}(k)=\sum_{d\bmod\mathfrak b}\chi_{\mathfrak b}(d)\mathbf e_S(kd/\mathfrak b)$,
replace $B_m(Z)$ in \cite[(7.3)]{PR} by $B_{m,\psi;\mathfrak d}(Z)$
as in \cite[(6.3)]{Hu}. Thus
\[
 I_{\psi;\mathfrak d}(X,Y,Z)=\int_{T_0/\Gamma}\frac1Y\sum_{\mathfrak b}
 \frac{W_{1,\mathrm{add}}(q_{\mathfrak b}/Y)}{\sqrt{q_{\mathfrak b}X}}
 \sum_{m\in R}q_{\mathfrak b}^{-1/2}g_{\mathfrak b}(-m)
 W_0\Bigl(\frac{m}{t_0\ell_{q_{\mathfrak b}X}}\Bigr)
 B_{m,\psi;\mathfrak d}(Z)\,dt_0 .
\]

Fix an integer $J_0\ge1$ and nonnegative nonzero $W_i\in C_c^\infty(1,2)$
with pairwise disjoint supports. Write
\[
 X=Z^{l_x},\quad Y=Z^{l_y},\quad \ell_i=\ell/J_0,\quad P_i=Z^{\ell_i},
 \qquad \fp_J=\prod_{i\in J}\fp_i \quad(J\subseteq\{1,\ldots,J_0\}).
\]
Summing over tuples of prime ideals $\fp_i\notin S$, define
\cite[(6.9)]{Hu}
\begin{equation}\label{eq:Imod}
 I_{\psi,\rm mod}(Z)=\sum_{(\fp_i)}\prod_{i=1}^{J_0}
 W_i\Bigl(\frac{q_{\fp_i}}{P_i}\Bigr)
 \sum_{J\subseteq\{1,\dots,J_0\}}(-1)^{|J|}q_{\fp_J}^{-3/2}
 \bar\psi(\fp_{J^c})\,
 I_{\psi;\fp_{J^c}}\Bigl(\frac{X}{q_{\fp_J}},\frac{Y}{q_{\fp_J}},
 Zq_{\fp_{J^c}}\Bigr),
\end{equation}
where $J^c$ denotes the complement of $J$ in $\{1,\dots,J_0\}$.
Set
\begin{gather*}
 S_i(Z)=\sum_{\fp\notin S}W_i(q_\fp/P_i)q_\fp^{-5/6},\qquad
 \mathcal N(Z)=Z^{-\ell/6}\prod_i S_i(Z),\\
 c_\psi=\tfrac16(\operatorname{Res}_{s=1}\zeta_F^S(s))^2\cM(1/6)\widehat W_{1,\mathrm{add}}(1).
\end{gather*}
Following \cite[(6.18)--(6.19)]{Hu} and \cite[(13.13)]{NF3},
define $J_\psi(Z)$ for sufficiently large $Z$ and $f_\psi(Z)$ for $Z>0$ by
\begin{equation}\label{eq:J-f}
 J_\psi(Z)=\frac{(-1)^{J_0}I_{\psi,\rm mod}(Z)}{c_\psi\mathcal N(Z)},\qquad
 f_\psi(Z)=\frac1{2\pi i}\int_{(2)}Z^{C(s)}e^{(s-5/6)^2}
 \frac{H_\psi(s)}{L_F^S(s,\psi)}\,ds,
\end{equation}
where $H_\psi(s)=H_{1,\psi}(s,1,1/6)$ is the principal Euler product of
\cite[Lemma~6.1]{Hu}, holomorphic and nonzero on $\Rea s>2/3$.

Landau's prime ideal theorem \cite{Landau}, applied to $W_i(x)x^{-5/6}$,
gives
\[
 \mathcal N(Z)\sim(\log Z)^{-J_0}
 \prod_{i=1}^{J_0}\left(\frac1{\ell_i}
 \int_1^2 W_i(x)x^{-5/6}\,dx\right),
\]
since $\prod_i P_i^{1/6}=Z^{\ell/6}$, as in \cite[\S6.4]{Hu}.

\subsection{Mellin expansion}
\label{subsec:mellin}
In this subsection we expand \eqref{eq:Imod} over the frequencies of
\S\ref{subsec:paired} for use in Section~\ref{sec:high}.

For fixed $Z$, the compact supports restrict $\mathfrak b$ and $m$
to finite sets on a compact set of representatives of $T_0/\Gamma$.
Since $P_G(x)\ll_D x^{-D}$ for every $D>0$, the sum over $c,n$
converges absolutely. Apply Poisson summation in $m$ modulo
$\mathfrak b A$, $A=cn^3$.
With the finite transform of Lemma~\ref{lem:region}, the scalar
and dual norm at $h'$ are
\[
 \frac{q_{\mathfrak b}X}{q_{\mathfrak b}q_A}
 \frac{q_{\mathfrak b}^{1/2}}{\sqrt{q_{\mathfrak b}X}}
 =\frac{\sqrt X}{q_A},\qquad \frac{Xq_{h'}}{q_A}.
\]
The zero frequency vanishes since $\widehat W_0(0)=0$.
For each nonzero $\Gamma$-orbit unfolding gives
$\Phi(Xq_{h'}/q_A)$, where
\[
 \Phi(x)=\int_{T_0}\widehat W_0(t\ell_x)\,dt,\qquad
 \int_0^\infty\Phi(x)x^z\,\frac{dx}{x}=\cM(z)\quad(\Rea z>0).
\]
Translation on $T_0$ removes the norm-one factor. Put $D=x\partial_x$.
For $\sigma>0$ and $j\ge0$, local Schwartz bounds give
\[
 \int_{T_0}|D^j\widehat W_0(t\ell_x)|\,dt
 \le x^{-\sigma}\int_0^\infty\!\int_{T_0}
 |(y\partial_y)^{j+1}\widehat W_0(t\ell_y)|\,dt\,y^\sigma\frac{dy}{y}
 \ll_{j,\sigma} x^{-\sigma},
\]
by integration from $x$ to infinity. Take $\sigma=2$ for absolute
summation over the nonzero orbits.

Write $h'=ur^6$ with $r$ an allowed ideal generator.
Mellin inversion with Gaussian variable $s+z-1$ gives
$q_c^{-1/2-s}q_n^{-1-3s}q_{\mathfrak b}^{-w}q_r^{-6z}q_u^{-z}$.
At $(\Rea s,\Rea w,\Rea z)=(4,4,2)$ the bound $q_{\mathfrak b}q_A$
for the finite transform gives the summable majorant
\[
 q_c^{-7/2}q_n^{-10}q_{\mathfrak b}^{-3}q_r^{-12}q_u^{-2}.
\]
The transforms decrease rapidly by integration by parts in the
norm variable. Thus
\cite[(6.5), (6.12)]{Hu} and the tuple identity
\cite[(13.10)--(13.11)]{NF3} give
\begin{equation}\label{eq:mellin}
\begin{aligned}
 I_{\psi,\rm mod}(Z)=\frac1{(2\pi i)^3}\iiint
 &X^{1/2-z}Z^{s+z-1}Y^{w-1}e^{(s+z-1)^2}\cM(z)\widehat W_{1,\mathrm{add}}(w)\\
 &\times\sum_uq_u^{-z}\,\zeta_F^S(6z)
 \frac{L_F^S(w,\chi_u)}{L_F^S(s,\psi\bar\chi_u)}\,
 \cH_{\psi,u,Z}(s,w,z)\,dz\,dw\,ds,
\end{aligned}
\end{equation}
\begin{equation}\label{eq:correction}
 \cH_{\psi,u,Z}(s,w,z)=\sum_{(\fp_i)}\prod_{i}
 \Bigl[W_i\Bigl(\frac{q_{\fp_i}}{P_i}\Bigr)q_{\fp_i}^{z-1}
 G_{\fp_i}(s,w,z;u)\Bigr]
 \prod_{\fp\notin S\cup\{\fp_i\}}H_\fp(s,w,z;u),
\end{equation}
where $H_\fp$, $G_\fp$ are given by \cite[(13.9)]{NF3} with $\eta$
replaced by $\psi$ for all $0\le v_\fp(u)<6$.
For $\fp\nmid u$ see also \cite[(6.11), (6.13)]{Hu}.
We compute the factors for all valuations in Lemma~\ref{lem:region}.

For $\fp\notin S$, $\fp\nmid u$, write
\[
 V=q_\fp^{-6z},\quad W=\chi_u(\fp)q_\fp^{-w},\quad
 D=\psi(\fp)\bar\chi_u(\fp)q_\fp^{-s},\quad E=\vartheta(\fp)^6q_\fp^{4-6s}V.
\]
Then \cite[(6.11)]{Hu} gives
\begin{equation}\label{eq:local-P}
 H_\fp=\frac{(1-V)(1-W)}{1-D}\Bigl[\frac1{1-V}+\frac W{1-W}
 +\frac E{1-E}\Bigl(\frac{1-q_\fp^{-1}}{1-V}+W\Bigr)
 -\frac D{1-E}\Bigl(1+\frac{(q_\fp-1)WV}{1-V}\Bigr)\Bigr].
\end{equation}

\section{The direct estimate for characters of infinite order}
\label{sec:direct}

In this section we estimate $J_\psi(Z)$ of \S\ref{subsec:aux}
by applying Cauchy--Schwarz to the cubic theta sum and the additive
Gauss sum. We use no zero-free region in the open critical strip.
The case $b=0$ suffices for Theorem~\ref{thm:A} in \S\ref{sec:proof}.

\begin{proposition}\label{prop:direct}
Fix $F\supseteq\mu_{12}$, $\omega$, an oriented character
$\psi\in\cF_\omega^\infty$ and the test functions of \S\ref{subsec:aux}.
Suppose $l_x,l_y,\ell>0$ and
\begin{equation}\label{eq:direct-hyp}
 l_x+l_y+\ell=1,\qquad b=l_y-l_x\ge0,\qquad \ell\le\frac15,\qquad
 l_y\ge\frac{11b}6,\qquad l_x>\ell .
\end{equation}
Then for every $\eps>0$ and $Z\ge Z_0(\psi,\eps)$,
\[
 |I_{\psi,\rm mod}(Z)|+|J_\psi(Z)|\ll_{\psi,\eps}Z^{l_x/2+b/12+\eps}.
\]
\end{proposition}

For $(\ell,b)=(1/6,1/8)$ the bound for $J_\psi$ recovers
\cite[Proposition~6.2]{Hu}.
For characters of finite order and primes in prescribed ray classes,
see \cite[Proposition~13.4, (13.8)]{NF3}. We apply \cite[(4.20)]{Hu}
to $\psi$ and use the inequalities of \cite[Lemma~13.3]{NF3}
for general $\ell$.

Fix $J\subseteq\{1,\dots,J_0\}$ and put $d=\sum_{i\in J}\ell_i\in[0,\ell]$.
For a fixed tuple $(\fp_i)_{i\in J}$ write
\begin{equation}\label{eq:primed}
 X'=\frac X{q_{\fp_J}},\quad Y'=\frac Y{q_{\fp_J}},\quad
 Q_0=X'Y',\quad P_a=\frac{Y'^2}{Q_0}=\frac YX=Z^{b},\quad
 M'=1-\ell-2d,\quad \ell'=\ell-d .
\end{equation}
Thus $X'\asymp Z^{l_x-d}$, $Y'\asymp Z^{l_y-d}$ and $Q_0\asymp Z^{M'}$.
Choose $C$ sufficiently large in terms of the test functions.
Let $\mathcal B$ be a set of balanced representatives for
$\{m\in R\setminus\{0\}:q_m\le C Q_0\}/\Gamma$.
Put
\[
 B_m^J=\sum_{(\fp_i)_{i\notin J}}
 \prod_{i\notin J}\left[W_i(q_{\fp_i}/P_i)\bar\psi(\fp_i)\right]
 B_{m,\psi;\fp_{J^c}}(Zq_{\fp_{J^c}}).
\]

\begin{lemma}[Second moment of the cubic theta sum]\label{lem:energy}
For every $\eps>0$, uniformly in $(\fp_i)_{i\in J}$ on the support of the weights,
\begin{equation}\label{eq:energy}
 \sum_{m\in\mathcal B}|B^J_m|^2\ll Z^{M'+\pos{d+5\ell-1}/4+\eps}.
\end{equation}
\end{lemma}

\begin{proof}
Put $A=cn^3$, $x=q_A/Z^{1+\ell'}$ and $y_i=q_{\fp_i}/P_i$ for $i\notin J$.
Then $q_A/(Zq_{\fp_{J^c}})=x/\prod_{i\notin J}y_i$.
Take $\phi\in C_c^\infty((1/2,2))$ with
$\sum_{k\in\mathbb Z}\phi(2^{-k}x)=1$. For $v=2^{-k}x$ put
\[
 a_k=k\log2,\qquad c_k=\tfrac12|a_k|\log2,\qquad
 s_{k,\xi}=-a_k/2+\mathrm i\xi,\qquad
 V_{k,\xi}(v)=\frac{\phi(v)}{2\pi}
 e^{-a_k^2/4+|J^c|c_k-\xi^2}v^{s_{k,\xi}} .
\]
The Gaussian integral
$\int_{\mathbb R}e^{-\xi^2+\mathrm i\xi u}\,d\xi
 =\sqrt\pi e^{-u^2/4}$ at $u=\log v-\sum_{i\notin J}\log y_i$ gives
\[
 \phi(v)P_G(2^k v/\textstyle\prod_{i\notin J}y_i)
 =\int_{\mathbb R}V_{k,\xi}(v)
 \prod_{i\notin J}\bigl(e^{-c_k}y_i^{-s_{k,\xi}}\bigr)\,d\xi .
\]
For $1\le y\le2$ we have $|e^{-c_k}y^{-s_{k,\xi}}|\le1$.
Since $|\log v|\le\log2$ on the support, for each $L$ we have
\[
 \max_{0\le j\le L}\sup_v |(v\partial_v)^jV_{k,\xi}(v)|
 \ll_L (1+|s_{k,\xi}|)^L e^{-a_k^2/4+(|J^c|+1)c_k-\xi^2}
 \ll_L w_{k,\xi}:=e^{-a_k^2/8-\xi^2/2}.
\]
At $(k,\xi)$ the length is $2^k Z^{1+\ell'}$ and the prime sums give
\[
 \prod_{i\notin J}\sum_{\fp\notin S}
 W_i(q_\fp/P_i)\bar\psi(\fp)e^{-c_k}
 (q_\fp/P_i)^{-s_{k,\xi}}\mathbf1_{\fp\mid A}.
\]
The coefficients are independent of $m$. By homogeneity assume
$\|W_i\|_\infty\le1$. In \cite[(4.17)--(4.18)]{Hu} take
$k_{\rm Hu}=m$, $f=1$, $\nu_{\rm Hu}=\bar G\psi\in\psi\Theta$ and no
additional coprimality restrictions. Then
\[
 (\bar\Lambda_F\bar G\psi)(A)\chi_A(m)
 =\bar\Lambda_F(c)\nu(c)\chi_c(m)\,
   \bar\Lambda_F(n)^3\nu(n)^3\chi_n(m)^3 .
\]
No coprimality condition on $c,n$ is required.

For fixed small $\epsilon_0>0$, ideal counting bounds the absolute
contribution of $|k|\log2>\epsilon_0\log Z$ by
\[
 \ll\sum_{|k|\log2>\epsilon_0\log Z}\int
 (Z+2^{|k|})^{O(1)}w_{k,\xi}\,d\xi\ll_D Z^{-D}
 \quad(D>0).
\]
For $|k|\log2\le\epsilon_0\log Z$ apply
\cite[Lemmas~4.3, 4.8]{Hu} to $V_{k,\xi}/w_{k,\xi}$ at fixed $(k,\xi)$,
then Minkowski in $\ell^2(\mathcal B)$, since
$\sum_k\int w_{k,\xi}\,d\xi\ll1$.

Before reflection impose $(\fp_{J^c},m)=1$, since
$\fp_{J^c}\mid A$ and $(\fp_{J^c},m)\ne1$ imply $\chi_A(m)=0$.
Write $mR=m_{\rm pow}d_1$ with
$m_{\rm pow}=\prod_{\fp^j\parallel m,\,j\ge2}\fp^j$.
On each dyadic range put
\[
 q_{m_{\rm pow}}\asymp Z^O,\qquad q_{d_1}\asymp Z^H,\qquad
 \Delta_H=M'-O-H,\qquad \theta_N=k\log2/\log Z .
\]
The completed length is $2^k Z^{1+\ell'}=Z^{N_*}$, where
$N_*=1+\ell'+\theta_N$ as in \cite[proof of Proposition~6.2]{Hu}.
The dual squarefree and cube variables have norms of orders $Z^v$
and $Z^{\ell_b}$, respectively. Let $P$ be the product of the
$\fp_i$, $i\in J^c$, at which the dual frequency has valuation
$-2$ \cite[Theorem~3.5, proof]{Hu}, and put
$z_a=\sum_{\fp_i\mid P}\ell_i$. Write $A_0,S_0,N_0,B_0\ge0$
for Hu's local exponents.

For characters in $\Theta\cup\psi\Theta$ and exponents in fixed
bounded intervals, \cite[Theorem~3.5, Lemma~4.8, (4.9), (4.19)--(4.20)]{Hu}
bounds the second moment on this range by $O(Z^{E_{\rm ref}+\eps})$, where
\[
 E_{\rm ref}=\frac O2+\max(H,v+\ell_b)-S_0-B_0+z_a-u_0-\ell_b
 -\frac12\pos{T_d-v-3\ell_b},
\]
\[
 T_d=2H+2A_0+2z_a-N_*-N_0-3B_0,\qquad
 u_0=\min\{v,z_a,(v+z_a)/3\}.
\]
For each fixed $\tau>0$ the ranges with $v+3\ell_b>T_d+\tau$
contribute $O_D(Z^{-D})$ for every $D>0$. We use
\begin{equation}\label{eq:ledger}
 N_*=1+\ell'+\theta_N,\quad 2A_0\le O+o(1),\quad N_0\le A_0,\quad
 z_a\le\ell',\quad \Delta_H\ge-o(1).
\end{equation}
Indeed $|\theta_N|\le\epsilon_0$, $P\mid\fp_{J^c}$ and
$O+H\le M'+o(1)$ by \cite[(4.21)]{Hu}. For $f=1$ the radical
$f_0$ in \cite[p.~26]{Hu} satisfies $q_{f_0}\asymp Z^{A_0}$,
$f_0^2\mid m_{\rm pow}$, and both factors of norms
$\asymp Z^{N_0},\asymp Z^{B_0}$ divide $f_0$.
See the proofs of \cite[Proposition~6.2]{Hu} and \cite[Lemma~13.3]{NF3}.

To apply Appendix~\ref{app:cubic}, fix $m_{\rm pow},f_0$,
$I=\{i\in J^c:\fp_i\nmid P\}$, $(\fp_i)_{i\in I}$ and the minimum
local exponents of \cite[pp.~26--27]{Hu}. Thus $(P,m_{\rm pow})=1$
restricts $P$ alone, and $(d_1,\fp_I)=1$ restricts $d_1$ alone.
In \cite[(4.22)]{Hu} write
\[
 a'=a_{\min}x^3,\quad \operatorname{rad}(x)\mid f_0,\quad
 (n',f_0)=1,\quad b_1=xn',\qquad a'(n')^3=a_{\min}b_1^3.
\]
For $\fp\mid f_0$ write $j=v_\fp(a')$. Then
\[
 x=\prod_{\fp\mid f_0}\fp^{v_\fp(b_1)},\qquad
 v_\fp(a_{\min})=\begin{cases}
 0,&j=0,\\
 1,&j\equiv1\pmod3,\\
 3,&j>0,\ 3\mid j.
 \end{cases}
\]
The first case requires $v_\fp(b_1)=0$, independently of $P,d_1$.
Since $(c'P,f_0)=1$, $\chi_{c'}(x)^6=\chi_P(x)^6=1$,
whereas $\chi_{d_1}(a')=\chi_{d_1}(a_{\min})\chi_{d_1}(x)^3$. The unit class and the sixth-power classes
of $d_1,c',P,b_1$ at $S$ determine the class of the integral kernel.

By disjointness of the supports, $P$ determines
$(\fp_i)_{i\in J^c\setminus I}$. The mixed factor is
\[
 \chi_{d_1}(c'b_1)^3\overline{\chi_P(c')^2}
 \mathbf1_{(P,d_1)=1}\mathbf1_{(P,b_1)=1}.
\]
Neither $(c',b_1)=1$ nor $(\fp_I,c'b_1)=1$ is required.
By Minkowski in $d_1$ and ideal counting, the sum over
$(\fp_i)_{i\in I}$ introduces
$\prod_{i\in I}\sum_{P_i<q_\fp<2P_i}q_\fp^{-1}\ll1$.

Separate the variables by Fourier inversion
\cite[(4.23)--(4.24)]{Hu}. With $q_P^{-1/2}$ included in the
mixed sum of Appendix~\ref{app:cubic}, the exponents of $Z$, up to
$\eps$, are bounded by
\[
 \begin{array}{rl}
 \text{square of the scalar}&-v-2\ell_b-S_0-B_0-\tfrac12\pos{T_d-v-3\ell_b},\\
 \text{mixed second moment}&\max(H,v+\ell_b)+\ell_b+v+z_a-u_0,\\
 \text{number of powerful parts}& O/2 .
 \end{array}
\]
The sets of $m$ for distinct $m_{\rm pow}$ are disjoint, so the
three exponents add to $E_{\rm ref}$.

Let $\rho=o(1)$ bound the absolute rounding errors in
\eqref{eq:ledger}, allowing $z_a\le\ell'+\rho$. Then
\[
 T_d\le2H+O+\ell'-1-\theta_N+3\rho
 \le H-3d-\theta_N+4\rho
\]
since $O+H\le M'+\rho$. Hence, with
$\tau'=\tau+\epsilon_0+4\rho$ and $\tau''=\tau'+\epsilon_0/4+\rho$,
\[
 v+3\ell_b\le T_d+\tau\quad\Longrightarrow\quad
 \max(H,v+\ell_b)\le H+\tau'.
\]
If $T_d\le-c$ uniformly for some $c>\tau$, the $J$-term is negligible.
For example, when $d=\ell$ we have $H\le1-3\ell+\rho$, hence
$T_d+\tau\le1-6\ell+\epsilon_0+\tau+5\rho<0$ for large $Z$
provided $\epsilon_0+\tau<6\ell-1$.

If $u_0=z_a$, then
\[
 E_{\rm ref}\le O/2+H+\tau'=M'-O/2-\Delta_H+\tau'\le M'+\tau''.
\]
Otherwise $u_0\ge v/4$. In fact, throughout this argument one may
replace $u_0$ by $\min(z_a,v/4)$ using \eqref{eq:cubic-short} in
Appendix~\ref{app:cubic}. In either case, if $u_0\ne z_a$ then
\[
 4u_0+4\ell_b+2\pos{T_d-v-3\ell_b}
 \ge T_d+\ell_b+|T_d-v-3\ell_b|\ge T_d .
\]
Substituting
$H=M'-O-\Delta_H$ gives
\[
 \frac O2+\Delta_H+S_0+B_0+\frac{T_d}4
 =\frac{2M'+2z_a-1-\ell'-\theta_N+2\Delta_H}4
  +\frac{2A_0-N_0+B_0+4S_0}4.
\]
The last term is nonnegative by \eqref{eq:ledger}. Thus
\begin{align*}
 E_{\rm ref}&\le M'+z_a-\frac{2M'+2z_a-1-\ell'-\theta_N+2\Delta_H}4+\tau'\\
 &\le M'+\frac{3\ell'-2M'+1}{4}+\tau''
 =M'+\frac{d+5\ell-1}4+\tau'' ,
\end{align*}
using $(z_a-\ell'-\Delta_H)/2+\theta_N/4\le\rho+\epsilon_0/4$ and
$3(\ell-d)-2(1-\ell-2d)+1=d+5\ell-1$. In both cases
\[
 E_{\rm ref}\le M'+\frac14\pos{d+5\ell-1}+\tau'' .
\]

After omitting the tails, $O((\log Z)^C)$ dyadic ranges remain. For each $m_{\rm pow}$
the number of choices of the minimum local exponents is at most
$C_1^{\omega_0(m_{\rm pow})}=Z^{o(1)}$, since $b_1$ already includes $x$.
The sum over $m_{\rm pow}$ is included in \cite[Lemma~4.8]{Hu}.
Taking $\tau,\epsilon_0$ and the exponents of the preliminary
$Z^\eps$ factors sufficiently small proves \eqref{eq:energy}.
For finite-order characters the same inequalities give \cite[(13.6)]{NF3}.
\end{proof}

\begin{lemma}[Second moment of the additive Gauss sum]\label{lem:gram}
Write $r_{\mathfrak b}=q_{\mathfrak b}/Y'$ and put
\[
 \widetilde A_m(\nu)=Y'^{-3/2}\sum_{\mathfrak b}
 W_{1,\mathrm{add}}(r_{\mathfrak b})r_{\mathfrak b}^{-1+i\nu}
 g_{\mathfrak b}(-m).
\]
For some fixed $J_{\rm Gr}$ and every $\nu\in\mathbb R$,
\begin{align*}
 \sum_{m\in\mathcal B}|\widetilde A_m(\nu)|^2
 &\ll(1+|\nu|)^{J_{\rm Gr}}\frac{Q_0}{Y'}
 \Bigl(1+P_a^{1/6}+\frac{P_a^2}{Y'}\Bigr)Z^{\eps}\\
 &\ll(1+|\nu|)^{J_{\rm Gr}}Z^{M'-(l_y-d)+\max(0,\,b/6,\,2b-l_y+d)+\eps}.
\end{align*}
\end{lemma}

\begin{proof}
Apply \cite[Proposition~3.8, (3.33)--(3.34)]{Hu} with
$c(\mathfrak b)=1$ and $(Q,Y)=(Q_0,Y')$. Indeed
\[
 l_y\ge l_x>\ell\ge d\quad\Longrightarrow\quad
 Q_0\asymp Z^{M'}\ge1,\qquad Y'\asymp Z^{l_y-d}\ge1,\qquad P_a=Z^b\ge1
\]
for large $Z$. Substitution gives the second bound.

For Theorem~\ref{thm:A} we can argue directly. If $b=0$, then
$Q_0=Y'^2$. On the support $q_{\mathfrak b}\le C_1Y'$, and
$\{m/\ell_{Q_0}:m\in\mathcal B\}$ lies in a fixed compact set $K\subset F_S$.
Choose $0\le\phi\in C_c^\infty(F_S)$ of integral one supported
sufficiently near zero that
\[
 \inf_K|\check\phi|\ge\tfrac12,\qquad
 \operatorname{supp}\phi-\operatorname{supp}\phi
 \subset\{y:|y|_S<C_1^{-2}\}.
\]
Then $\Psi=4|\check\phi|^2\ge\mathbf1_K$ and $\widehat\Psi$ has
support in this same neighborhood.

Majorize the sum over $\mathcal B$ by the sum over $R$ with weight
$\Psi(m/\ell_{Q_0})$. Expand each Gauss sum into reduced fractions
$d/\mathfrak b$ using the allowed generators. For a difference $\alpha$
of two such fractions, Poisson summation on the self-dual lattice
$R$ \cite[Proposition~3.1(i)]{Hu} gives
\[
 \sum_{m\in R}\Psi(m/\ell_{Q_0})\mathbf e_S(m\alpha)
 =Q_0\sum_{h\in R}\widehat\Psi(\ell_{Q_0}(h-\alpha)).
\]
For $\alpha=d/\mathfrak b-d'/\mathfrak b'$ we have
\[
 h\ne\alpha\ \Longrightarrow\
 Q_0|h-\alpha|_S\ge\frac{Q_0}{q_{\mathfrak b}q_{\mathfrak b'}}
 \ge C_1^{-2}.
\]
Thus only $\alpha\in R$ contributes, hence $\mathfrak b=\mathfrak b'$
and $d\equiv d'\pmod{\mathfrak b}$ by coprimality. Uniformly in $\nu$,
\[
 \sum_{m\in\mathcal B}|\widetilde A_m(\nu)|^2
 \ll Q_0Y'^{-3}\sum_{q_{\mathfrak b}\le C_1Y'}q_{\mathfrak b}
 \ll Q_0/Y'.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:direct}]
For fixed $J,(\fp_i)_{i\in J}$ we have
$g_{\mathfrak b}(-\gamma m)B_{\gamma m}^J
 =g_{\mathfrak b}(-m)B_m^J$ for $\gamma\in\Gamma$.
Since $W_0(0)=0$, unfolding over $T_0/\Gamma$ gives the weight
\[
 \Omega\left(\frac{q_m}{Q_0r_{\mathfrak b}}\right),\qquad
 \Omega(x)=\int_{T_0}W_0(t\ell_x)\,dt\in C_c^\infty(0,\infty).
\]
The supports restrict $m$ to $\mathcal B$ before Mellin inversion.
With
$\alpha_J=(-1)^{|J|}q_{\fp_J}^{-3/2}\prod_{i\in J}W_i(q_{\fp_i}/P_i)$,
the contribution is
\[
 \frac{\alpha_J Q_0^{-1/2}}{2\pi}\int_{\mathbb R}\widehat\Omega(i\nu)
 \sum_{m\in\mathcal B}(q_m/Q_0)^{-i\nu}\widetilde A_m(\nu) B_m^J\,d\nu,
 \qquad \widehat\Omega(s)=\int_0^\infty\Omega(x)x^s\,\frac{dx}{x}.
\]
Indeed $Y'^{-1}X'^{-1/2}q_{\mathfrak b}^{-1}
=Q_0^{-1/2}Y'^{-3/2}r_{\mathfrak b}^{-1}$.

Since $|(q_m/Q_0)^{-i\nu}|=1$, Cauchy--Schwarz and
Lemmas~\ref{lem:energy}--\ref{lem:gram} give
\[
 Q_0^{-1/2}\Bigl(\sum|\widetilde A_m(\nu)|^2\Bigr)^{1/2}
 \Bigl(\sum|B^J_m|^2\Bigr)^{1/2}
 \ll(1+|\nu|)^{J_{\rm Gr}/2}Z^{\frac{l_x-d}2+\frac{(d+5\ell-1)_+}8
     +\frac12\max(0,\frac b6,2b-l_y+d)+\eps},
\]
since $-M'/2-(l_y-d)/2+M'=(1-\ell-l_y-d)/2=(l_x-d)/2$.
Since $\Omega\in C_c^\infty(0,\infty)$, integration by parts in $\log x$
gives $|\widehat\Omega(i\nu)|\ll_A(1+|\nu|)^{-A}$ for every $A>0$.
Take $A>1+J_{\rm Gr}/2$.
Since
\[
 \sum_{(\fp_i)_{i\in J}}q_{\fp_J}^{-3/2}
 \prod_{i\in J}|W_i(q_{\fp_i}/P_i)|
 \ll Z^{d}Z^{-3d/2}=Z^{-d/2},
\]
the contribution of $J$ is $\ll Z^{L(d)+\eps}$ with
\begin{equation}\label{eq:Ld}
 L(d)=\frac{l_x}2-d+\frac{\pos{d+5\ell-1}}8
 +\frac12\max\Bigl(0,\frac b6,2b-l_y+d\Bigr),
\end{equation}
as in the display preceding \cite[(13.8)]{NF3}. By \eqref{eq:direct-hyp},
\[
 \pos{d+5\ell-1}\le d,\qquad \max(0,b/6,2b-l_y+d)\le b/6+d .
\]
Consequently
\[
 L(d)\le\frac{l_x}2+\frac b{12}-\frac{3d}8\le\frac{l_x}2+\frac b{12}.
\]
Sum over $J$ and use $\mathcal N(Z)^{-1}\ll(\log Z)^{J_0}$.
\end{proof}

\begin{remark}\label{rem:direct-beyond}
Dropping only $\ell\le1/5$ in \eqref{eq:direct-hyp}, we obtain
\[
 L(d)\le L(0)-3d/8,\qquad
 L(0)=l_x/2+b/12+\pos{5\ell-1}/8.
\]
Thus $|J_\psi(Z)|\ll Z^{C(B_{\rm low}(\ell))+\eps}$, where
\begin{equation}\label{eq:B-low}
 B_{\rm low}(\ell)=\frac{11}{12}-\frac\ell4+\frac{\pos{5\ell-1}}8.
\end{equation}
The slopes on either side of $\ell=1/5$ are $-1/4$ and $3/8$,
respectively. Hence $B_{\rm low}(1/5)=13/15$ is the minimum.

For $\ell\ge1/5$, \eqref{eq:ledger} alone permits equality in the
bound for $E_{\rm ref}$ at $d=0$. Indeed, take
\[
 O=H=(1-\ell)/2,\qquad z_a=\ell,\qquad
 A_0=S_0=N_0=B_0=v=\ell_b=\theta_N=0.
\]
Then $T_d=0$ and $E_{\rm ref}=3(1-\ell)/4+\ell=M'+(5\ell-1)/4$.
This equality concerns only the exponents in the estimate.
\end{remark}

\section{Estimates for the Fourier expansion}
\label{sec:high}

In this section we estimate $J_\psi-f_\psi$ using \S\ref{subsec:mellin}.
We group the nonprincipal frequencies by the zeros of the $L$-functions
in \eqref{eq:paired} and evaluate the principal term by residues.
Section~\ref{sec:proof} combines this estimate with Proposition~\ref{prop:direct}.

Assume $F\supseteq\mu_{12}$ and \GRHf$(F)$. For finite-order characters
we combine \GRHf$(F)$ with \S\ref{subsec:boundary} and the Euler product
to obtain nonvanishing throughout $\Rea s>1/2$.
Let $\omega$ be a continuous
unitary Hecke character of $F$ with $\omega\ne\theta\N^{it}$ for every
finite-order $\theta$ and $t\in\mathbb R$. Fix $\psi\in\cF_\omega^\infty$
with the orientation of \S\ref{subsec:twistfamily}. In Definition~\ref{def:geometry}
take
\[
 \beta=\beta_\omega,\qquad
 \frac{13}{15}<B<\min\{\beta,7/8\},\qquad \beta\le1,\qquad 0\le b<b_{\max}(B).
\]
Put $d_{\min}=1/100$. By Lemma~\ref{lem:geometry}(4) we may choose
$1/2<a_f\le51/100$ and $\zeta>0$ such that
\begin{equation}\label{eq:floor-condition}
 \Delta:=-\Bigl(C_0+\bigl(a_f-\tfrac12\bigr)+\zeta\Bigr)>0.
\end{equation}
In particular,
\[
 \delta_f=2a_f-1>0,\qquad 0<\zeta<-C_0<1/24,\qquad h+\zeta<1.
\]

Choose $e,\eta,\eps,\eps_1$ in terms of $\Delta$, the parameters of
\S\ref{subsec:geometry} and $J_0$ alone
\cite[(13.20) and the paragraph following it]{NF3}, \cite[\S8.1]{Hu}.
For each $\psi$, fix $S$ and the tests, determine the exponents in
the height bounds, then choose $\tau>0$ in $T_1=Z^\tau$ and finally
the orders of decay. The implied constants and $\tau$ may depend on
$\psi$, but $m$ in Proposition~\ref{prop:high} is uniform in $\psi$.

\subsection{Zero detection and the number of frequencies}

In this subsection we adapt the argument of \cite[Lemma~13.7]{NF3}
to the family of \S\ref{subsec:paired}. Keeping the product $M_{r_1} S_{r_2}$ gives a common
height bound in Lemma~\ref{lem:count}.

\begin{lemma}[Zero detection]\label{lem:detector}
Fix $\eps_1>0$, $0<e\le1/1000$ and sufficiently small $\tau>0$.
Set $T_1=Z^\tau$, $U=Z^d\ge U_0>1$, $d_{\min}\le d\le h+\zeta$.
The classes depend on $Z$ through $T_1$.
For $U_0$ sufficiently large the frequencies $U\le q_u<2U$ split
into $O_e(1)$ classes indexed by
$a'\in(a_f+e\mathbb Z_{\ge0})\cap[a_f,\beta]$ with the following properties.
\begin{enumerate}
\item For every $\chi\in\cX_u$,
\[
 \Rea s\ge a'+e,\quad |\Ima s|\le3T_1
 \quad\Longrightarrow\quad L_F^S(s,\chi)\ne0.
\]
\item For every $\chi\in\cX_u$,
\[
 \Rea s\ge a'+6e,\quad |\Ima s|\le T_1
 \quad\Longrightarrow\quad |L_F^S(s,\chi)|^{\pm1}\ll U^{\eps_1}.
\]
\item If $a'>a_f$, there exist $\chi\in\cX_u$, $T\in[-4T_1,4T_1]$,
dyadic $D=U^{r_1}$, $N=U^{r_2}$ and $W_k\in C_c^\infty((1/2,2))$,
$\|(x\partial_x)^jW_k\|_\infty\ll_j1$ $(k=1,2)$, such that the sums
\begin{align*}
 M_{r_1}(u)&=D^{-1/2}\sum_{\mathfrak l}\mu_F(\mathfrak l)\chi(\mathfrak l)
 W_1\Bigl(\frac{q_{\mathfrak l}}D\Bigr)\Bigl(\frac{q_{\mathfrak l}}D\Bigr)^{-iT},
 \\
 S_{r_2}(u)&=N^{-1/2}\sum_{\mathfrak k}\chi(\mathfrak k)
 W_2\Bigl(\frac{q_{\mathfrak k}}N\Bigr)\Bigl(\frac{q_{\mathfrak k}}N\Bigr)^{-iT}
\end{align*}
satisfy, with $\delta'=2a'-1$,
\[
 1\le D\le4U,\quad 1\le N\le U^{21},\quad DN\ge U/8,\qquad
 |M_{r_1}(u)S_{r_2}(u)|^2\gg U^{\delta'}(\log U)^{-4}.
\]
\item In \textup{(3)}, $\chi$ may be chosen in $\{\psi\theta\bar\chi_u,\bar\psi\theta\chi_u:\theta\in\Theta\}$.
\end{enumerate}
For fixed $U$ there are $O((\log U)^2)$ possible pairs $(D,N)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:paired}(1)--(2), $L_F^S(s,\chi)$ is entire for
$\chi\in\cX_u$ and $\N\ff_\chi\ll_\psi U$. In Lemma~\ref{lem:poly}
take $\mathfrak S$ to consist of the finite primes in $S$ and the
prime divisors of $u$. Since
\[
 \prod_{\fp\mid u}(1+q_\fp^{1/10})
 \le 2^{\omega_0(u)}q_u^{1/10}\ll U^{1/10+o(1)},
\]
we obtain
\begin{equation}\label{eq:poly-paired}
 |L_F^S(s,\chi)|\ll_{\psi}U\,(3+|\Ima s|)^{A_F}\qquad
 (-\tfrac1{10}\le\Rea s\le2).
\end{equation}

\emph{Classes.} Put
\[
 \beta_u(T_1)=\max\bigl(\{a_f\}\cup\{\Rea\rho:\ L_F(\rho,\chi^*)=0,\
 \chi\in\cX_u,\ \Rea\rho\ge a_f,\ |\Ima\rho|\le3T_1\}\bigr).
\]
The set of zeros is finite by holomorphy and nonvanishing on
$\Rea s\ge1$. By \eqref{eq:beta},
\[
 a'=a_f+e\left\lfloor\frac{\beta_u(T_1)-a_f}{e}\right\rfloor
 \quad\Longrightarrow\quad
 a'\le \beta_u(T_1)<a'+e,\qquad \beta_u(T_1)\le\beta .
\]
The deleted Euler factors have no zeros for
$\Rea s>0$, proving (1).

\emph{Bounds for the logarithm.} For $|t_0|\le T_1$ and $T_1\ge2$,
\[
 |s-(2+it_0)|<2-a'-2e
 \quad\Longrightarrow\quad
 \Rea s>a'+2e,\qquad |\Ima s|<3T_1.
\]
By (1), \eqref{eq:poly-paired} and the Euler product for $\Rea s>2$,
on this disc we have
\[
 0<|L_F^S(s,\chi)|\le Q=C_\psi U(3+3T_1)^{A_F}\le U^2
\]
for $U\ge U_0$, since $T_1\le U^{\tau/d_{\min}}$ and
$A_F\tau<d_{\min}$. Lemma~\ref{lem:bc} with
$(\sigma_1,\eta)=(a'+2e,4e)$ gives, for some $\alpha<1$,
\[
 |\log L_F^S(\sigma+it_0,\chi)|\ll_e(\log U)^\alpha
 \qquad(a'+6e\le\sigma\le2).
\]
This proves (2), using the Euler product for $\sigma>2$.

\emph{Detection.} If $a'>a_f$, choose $\chi\in\cX_u$ and
$\rho=\sigma+i\gamma$ with
\[
 L_F(\rho,\chi^*)=0,\quad \sigma=\beta_u(T_1)\in[a',a'+e),\quad |\gamma|\le3T_1 .
\]
Put $D_*=U$, $Y_*=U^{20}$. Fix a smooth $V_\le$ on $[0,\infty)$
with $\mathbf1_{[0,1]}\le V_\le\le\mathbf1_{[0,2)}$. Define
\[
 C_\chi(s)=\sum_{\mathfrak l}\mu_F(\mathfrak l)\chi(\mathfrak l)
 V_\le(q_{\mathfrak l}/D_*)q_{\mathfrak l}^{-s},\qquad
 \mathcal J=\frac1{2\pi i}\int_{(2)}Y_*^z\Gamma(z)L_F^S(\rho+z,\chi)
 C_\chi(\rho+z)\,dz .
\]
Shift to $\Rea z=-1/4$. The pole of $\Gamma(z)$ at $0$ is
cancelled by $L_F^S(\rho,\chi)=0$. On the new line,
\[
 1/4<\Rea(\rho+z)<3/4,\qquad
 |C_\chi(\rho+z)|\le\sum_{q_{\mathfrak l}\le2D_*}
 q_{\mathfrak l}^{1/4-\sigma}\ll D_*^{5/4-\sigma}.
\]
By \eqref{eq:poly-paired}, Stirling's formula and $A_F\tau<d_{\min}$,
\[
 |\mathcal J|\ll Y_*^{-1/4}U D_*^{5/4-\sigma}(1+T_1)^{A_F}
 \le U^{-13/4}(1+T_1)^{A_F}=o(1).
\]

On $\Rea z=2$, absolute convergence and Mellin inversion give
\[
 \mathcal J=\sum_{\mathfrak l,\mathfrak k}\mu_F(\mathfrak l)
 \chi(\mathfrak l\mathfrak k)V_\le(q_{\mathfrak l}/D_*)
 (q_{\mathfrak l}q_{\mathfrak k})^{-\rho}e^{-q_{\mathfrak l}q_{\mathfrak k}/Y_*}.
\]
Set $\mathfrak n=\mathfrak l\mathfrak k$. On the support of
$V_\le(2q_{\mathfrak n}/D_*)$ we have
$q_{\mathfrak l}\le q_{\mathfrak n}<D_*$, hence
\[
 \sum_{\mathfrak l\mid\mathfrak n}\mu_F(\mathfrak l)
 V_\le(q_{\mathfrak l}/D_*)=\mathbf1_{\mathfrak n=(1)} .
\]
Thus the sum $\mathcal J_1$ obtained by inserting
$1-V_\le(2q_{\mathfrak n}/D_*)$ satisfies
$\mathcal J_1=\mathcal J-e^{-1/Y_*}=-1+o(1)$.

\emph{Separation of the two sums.} Take $\varphi\in C_c^\infty((1/2,2))$ with
$\sum_{j\in\mathbb Z}\varphi(2^{-j}x)=1$ on $x>0$, and split $\mathcal
J_1=\sum_{D,N}\mathcal J_1(D,N)$ over dyadic $D,N$ with weights
$\varphi(q_{\mathfrak l}/D)\varphi(q_{\mathfrak k}/N)$. The support gives
\[
 D,N\ge1,\qquad D\le4D_*,\qquad DN\ge D_*/8.
\]
Moreover,
\[
 \sum_{DN>U^{21}}|\mathcal J_1(D,N)|
 \ll\sum_{q_{\mathfrak n}>U^{21}/4}\tau_F(\mathfrak n)
 e^{-q_{\mathfrak n}/U^{20}}=o(1).
\]
Hence one of the remaining $O((\log U)^2)$ pairs satisfies
$|\mathcal J_1(D,N)|\gg(\log U)^{-2}$. Write
\[
 \mathcal J_1(D,N)=(DN)^{-\rho}\sum_{\mathfrak l,\mathfrak k}
 \mu_F(\mathfrak l)\chi(\mathfrak l\mathfrak k)
 \Phi_1\Bigl(\frac{q_{\mathfrak l}}D\Bigr)\Phi_2\Bigl(\frac{q_{\mathfrak k}}N\Bigr)
 g\Bigl(\frac{q_{\mathfrak l}q_{\mathfrak k}}{DN}\Bigr),
\]
$\Phi_1(x)=\varphi(x)V_\le(Dx/D_*)x^{-\rho}$,
$\Phi_2(y)=\varphi(y)y^{-\rho}$,
$g(v)=(1-V_\le(2DNv/D_*))e^{-DNv/Y_*}$.

Choose $\kappa\in C_c^\infty((-\log8,\log8))$ equal to one on
$[-\log4,\log4]$ and put $G(x)=\kappa(x)g(e^x)$. Since
$\sup_{y>0}|(y\partial_y)^j e^{-y}|\ll_j1$ and the corresponding
bound holds for $V_\le$, we have
\[
 \|G^{(j)}\|_\infty\ll_j1,\qquad
 |\widehat G(\nu)|\ll_j(1+|\nu|)^{-j}
\]
uniformly in $D,N,U$. Fourier inversion on $1/4\le v\le4$ gives
$g(v)=(2\pi)^{-1}\int\widehat G(\nu)v^{i\nu}\,d\nu$. Hence
\[
 \mathcal J_1(D,N)=\frac{(DN)^{-\rho}}{2\pi}\int\widehat G(\nu)
 A_1(\nu)A_2(\nu)\,d\nu,\quad
 A_1(\nu)=\sum_{\mathfrak l}\mu_F(\mathfrak l)\chi(\mathfrak l)\Phi_1\Bigl(\frac{q_{\mathfrak l}}D\Bigr)
 \Bigl(\frac{q_{\mathfrak l}}D\Bigr)^{i\nu},
\]
and $A_2$ is defined similarly with $(\Phi_2,N)$ and without $\mu_F$.

For $N'\tau>23$, the bound $|A_1A_2|\ll DN\le U^{21}$ gives
\[
 \int_{|\nu|>T_1/4}|\widehat G(\nu)A_1(\nu)A_2(\nu)|\,d\nu
 \ll U^{21}T_1^{-N'}\le U^{21-N'\tau}=o((\log U)^{-2}).
\]
Since $\|\widehat G\|_1\ll1$, some $|\nu|\le T_1/4$ satisfies
$|A_1(\nu)A_2(\nu)|\gg(DN)^\sigma(\log U)^{-2}$.
Take $T=\gamma-\nu$ and
\[
 W_1(x)=\varphi(x)V_\le(Dx/D_*)x^{-\sigma},\qquad
 W_2(y)=\varphi(y)y^{-\sigma}.
\]
The seminorms are uniform for $\sigma\in[a_f,1]$, $D/D_*\le4$.
Then $|T|\le4T_1$, $M_{r_1}=D^{-1/2}A_1(\nu)$, $S_{r_2}=N^{-1/2}A_2(\nu)$ and
\begin{equation}\label{eq:product-lower}
 |M_{r_1}S_{r_2}|^2\gg(\log U)^{-4}(DN)^{2\sigma-1}\ge(\log U)^{-4}U^{\delta'(r_1+r_2)}.
\end{equation}

Since $(DN)^{\delta'}\ge(U/8)^{\delta'}\ge U^{\delta'}/8$, this gives (3).

By \GRHf$(F)$ and nonvanishing on $\Rea s\ge1$,
$L_F(\rho,\theta\chi_u^{\pm1})\ne0$ for $\theta\in\Theta$.
This proves (4).

For fixed $a_f,\eps_1,e$, choose $\tau$ as above, then $N'$ with
$N'\tau>23$, and finally $U_0$.
\end{proof}

\begin{lemma}[Number of frequencies]\label{lem:count}
For each class $a'>a_f$ put $\delta'=2a'-1$. For every $\eps>0$,
\[
 \#\{u\text{ in the class}:\ U\le q_u<2U\}
 \ll U^{1-2\delta'/3+\eps}(1+T_1)^A .
\]
\end{lemma}

\begin{proof}
Fix $(D,N)$ and the form of $\chi$ in Lemma~\ref{lem:detector}(4),
including $\theta$. There are $O_\psi((\log U)^2)$ choices.
Conjugating one sum together with its test and renaming $\theta$ if
necessary, we may use $\psi\theta\bar\chi_u$ in $M_{r_1}$ and
$\bar\psi\bar\theta\chi_u$ in $S_{r_2}$. For each such group we prove,
for every $\lambda>0$,
\begin{equation}\label{eq:moments}
 \sum_u |M_{r_1}(u)|^2+\sum_u |S_{r_2}(u)|^4
 \ll U^{1+\lambda}(1+T_1)^A .
\end{equation}

We use Hu's two moment theorems with no prescribed primes.
As explained after \cite[(4.5)]{Hu}, Hu extends the arguments of
\cite[Lemmas~17.1 and~18.1, pp.~115, 153]{QRH} to number fields and the paired
characters \eqref{eq:paired}. We apply both estimates first to fixed tests.

\emph{Second moment.} In \cite[Theorem~4.1]{Hu} take the product
of prime sums to be empty. Set
\[
 0<\xi<\min(1,\lambda/4),\quad Z_*=U^{1+\xi},\quad
 c_1=\frac{\xi}{2(1+\xi)},\quad r_*=\log_{Z_*}D.
\]
For $U$ large,
\[
 q_u<2U\le Z_*,\qquad
 0\le r_*\le\frac{\log(4U)}{(1+\xi)\log U}\le1-c_1,\qquad
 2r_*\le2=3-c_2\quad(c_2=1).
\]
Thus Hu's hypotheses hold with $m_{\rm Hu}=1$, $z=0$.
Enlarge the sum to $q_u\le Z_*$, taking $\lambda_0>0$ with
$(1+\xi)(1+\lambda_0)\le1+\lambda$.

Then $Z_*^{1+\lambda_0}\le U^{1+\lambda}$. The only exclusions
are those at $S$ and the zeros of the residue character at primes dividing $u$.

\emph{Fourth moment.} Apply \cite[Theorem~4.2, (4.4)--(4.5)]{Hu}
with base $U$, no prime sums, and no further coprimality conditions.
The parameters are
\[
 m_{\rm Hu}=1,\quad \kappa=1,\quad z=0,\quad n_1=n_2=r_2\in[0,21].
\]
At $z=0$ there is no further restriction on $n_1+n_2$ and no
zero-free hypothesis. Lemma~\ref{lem:paired}(4) gives
$\xi_0\bar\psi\bar\theta\chi_u\ne\N^{it}$ for all finite-order
$\xi_0$ and real $t$, so no residue occurs.

In the estimate following \cite[(4.36), p.~32]{Hu}, the numerator
contributes the factor $\prod_{\fp\mid R_0}(1+q_\fp^{-1/2})$.
For the squarefree product $R_0$ of omitted unramified primes,
summing over integral ideals of $\mathcal O_F$, including primes in $S$, gives
\[
 \sum_{\substack{\mathfrak d\mid R_0\\\operatorname{rad}(\mathfrak h)\mid R_0}}
 (q_{\mathfrak d}q_{\mathfrak h})^{-1/2}
 =\prod_{\fp\mid R_0}\frac{1+q_\fp^{-1/2}}{1-q_\fp^{-1/2}}
 \ll_\eta (\N R_0)^\eta\qquad(\eta>0).
\]
Indeed each factor is at most $q_\fp^\eta$ outside a fixed finite set.
For our initial character $\bar\psi\bar\theta\chi_u$ the product is
$O_S(1)$, since every $\fp\mid u$ outside $S$ is ramified by the proof
of Lemma~\ref{lem:paired}(2).

\emph{Uniformity in the test functions.} For fixed $D,N,U$ the
parameters depending on $u$ are
\[
 (\sigma,t)=(\sigma,T/(4T_1))\in K_0=[a_f,1]\times[-1,1].
\]
Twice applying the one-variable Sobolev inequality gives, for $p=2,4$,
\[
 \sup_{K_0}|f|^p\ll\sum_{j,k=0}^1
 \int_{K_0}|\partial_\sigma^j\partial_t^k f|^p\,d\sigma\,dt .
\]
On the test support,
\[
 \partial_\sigma^j\partial_t^k x^{-\sigma\pm4iT_1t}
 =(-\log x)^j(\pm4iT_1\log x)^k x^{-\sigma\pm4iT_1t}.
\]
Applying the fixed-test estimates before integration gives
\eqref{eq:moments} by the seminorm bounds of \cite[\S4]{Hu}.

For the frequencies $\mathfrak B$ in this group, H\"older's inequality now gives
\[
 |\mathfrak B|\,U^{2\delta'/3}(\log U)^{-8/3}
 \ll\sum_{\mathfrak B}|M_{r_1} S_{r_2}|^{4/3}
 \le\Bigl(\sum_u|M_{r_1}|^2\Bigr)^{2/3}
     \Bigl(\sum_u|S_{r_2}|^4\Bigr)^{1/3}.
\]
Use \eqref{eq:moments} with $\lambda=\eps/2$ and sum over the groups.
\end{proof}

\subsection{Local factors for nonprincipal frequencies}
\label{subsec:localfreq}

In this subsection we estimate the Euler factors of \eqref{eq:correction} in
\S\ref{subsec:mellin} throughout the region needed for the shifts
in \S\ref{subsec:contours}. The bounds include $\beta=1$.

For $0<e\le1/1000$ put
\[
 \mathcal R_e=\{(s,w,z):\ \Rea s\ge1/2+16e,\quad
 \Rea w\ge1/2,\quad \Rea z\ge1/3\}.
\]
\begin{lemma}\label{lem:region}
On $\mathcal R_e$ the factors in \eqref{eq:correction} are holomorphic
and satisfy, uniformly in the heights and unitary phases, with $q=q_\fp$,
\begin{enumerate}
\item $H_\fp=1+O(q^{-1-16e})$ if $\fp\nmid u$. The product over
any subset of these primes is absolutely convergent and bounded.
\item $G_\fp+\bar\chi_u(\fp)H_\fp\ll q^{-1/2}$ if $\fp\nmid u$.
\item $H_\fp=1+O(q^{-16e})$ and $G_\fp\ll q^{1/2}$ if $\fp\mid u$.
\end{enumerate}
\end{lemma}

\begin{proof}
Following \cite[(13.9)]{NF3}, let $\pi$ be the allowed generator of $\fp$,
$j=v_\fp(u)$, $\rho=\chi_\fp(u/\pi^j)$, and put
\[
 T=q^{-s},\quad Y_0=q^{-w},\quad V=q^{-6z},\quad
 \lambda=\psi(\fp),\quad W=\mathbf1_{j=0}\rho Y_0,\quad
 D=\mathbf1_{j=0}\lambda\bar\rho T.
\]
Write $a=\bar\Lambda_F(\fp)^3\lambda^3$,
$b_0=\bar\Lambda_F(\fp)^2\lambda^2\overline{\chi_\fp(4)}$ and
$E=a^2q^4T^6V$. Let $P_j^*$ denote the local sum restricted to
$\fp\mid cn^3$. Then
\begin{align*}
 (1-E)P_j^*&=\frac{E(1-q^{-1})-\lambda(q-1)TY_0V^{\mathbf1_{j\le1}}}{1-V}+\mathcal J_j,\\
 \mathcal J_0&=-\lambda\bar\rho T+\rho Y_0E,\qquad \mathcal J_1=\lambda TY_0,\qquad
 \mathcal J_2=a\bar\rho^3 q^{3/2}T^3,\\
 \mathcal J_3&=-\lambda b_0\bar\rho^2q^2T^3Y_0+b_0^2\bar\rho^4q^2T^4,\\
 \mathcal J_4&=-\lambda a\bar\rho^3q^{5/2}T^4Y_0,\qquad
 \mathcal J_5=-a^2q^3T^6 .
\end{align*}
For $A=cn^3$, $|\lambda|=1$, use the transform \cite[(6.4)]{Hu}
\[
 q_{\mathfrak b}^{-1}\sum_{m\bmod\mathfrak b A}
 \chi_A(m)g_{\mathfrak b}(-m)\mathbf e_S(h'm/(\mathfrak b A)),
 \qquad h'=ur^6 .
\]
At $\fp=(\pi)$ put $A=\pi^t A'$, $\mathfrak b=\pi^k b'$,
$t=e_0+3l$ with $e_0\in\{0,1\}$. In the Chinese remainder theorem take
$m\equiv A'b'm_\fp\bmod\pi^{t+k}$ and, in $g_{\mathfrak b}(-m)$,
$d\equiv (A')^{-1}d_\fp\bmod\pi^k$. The local factors are
\[
 \mathbf e_S\left(\frac{(h'-\pi^t d_\fp)m_\fp}{\pi^{t+k}}\right),
 \qquad \chi_\fp(m_\fp)^t\chi_\fp(d_\fp)^k,\qquad
 \chi_\fp(A'b')^t\chi_\fp(A')^{-k},
\]
omitting the $m_\fp$-character if $t=0$ and the $d_\fp$-character if $k=0$.
For two distinct
primes the exponent from the last factor and $\gamma_2(c)$ is, by reciprocity,
\[
 t(t'+k')-kt'+t'(t+k)-k't+4e_0e'_0
 =2tt'+4e_0e'_0\equiv0\pmod6 .
\]

Put $m'=v_\fp(r)$, $k=v_\fp(\mathfrak b)$, $J=v_\fp(h')=j+6m'$ and
\[
 T_v(y)=\sum_{x\bmod\fp}^{*}\chi_\fp(x)^v \mathbf e_S(xy/\pi)
 =\begin{cases}
 \bar\chi_\fp(y)^v\tau_v,&\fp\nmid y,\\
 (q-1)\mathbf1_{6\mid v},&\fp\mid y,
 \end{cases}
 \qquad \tau_v=T_v(1).
\]
Here $\tau_0=-1$, $\gamma_2\gamma_4=\gamma_3^2=1$ since
$q\equiv1\bmod12$, and $\chi_\fp((r/\pi^{m'})^6)=1$.
For $t>0$ only units $m$ contribute. Summing over the last residue digit gives
\[
 q^{t-1}\begin{cases}
 T_t(h'/\pi^{t-1}),&k=0,\ J\ge t-1,\\
 \tau_1 T_{t-1}(h'/\pi^t),&k=1,\ J\ge t,\\
 0,&\text{otherwise}.
 \end{cases}
\]
After multiplication by
$\gamma_2(\fp)^{e_0}\vartheta(\fp)^t q^{-e_0/2-l}T^tY_0^kV^{m'}$,
the multiplier under $(t,J)\mapsto(t+6,J+6)$ is $E$.
For $t\in\{1,3,4,6\}$ the nonzero terms with $J>t-1+k$
have $(k,t)=(0,6),(1,1)$ and sum geometrically to the fraction
in $(1-E)P_j^*$. Those with $J=t-1+k$ give $\mathcal J_j$ by
\[
 \vartheta(\fp)^3\gamma_3(\fp)=a,\qquad
 \vartheta(\fp)^3\gamma_1(\fp)\gamma_2(\fp)=-\lambda b_0,\qquad
 \vartheta(\fp)^4=b_0^2,\quad \vartheta(\fp)^6=a^2 .
\]

The terms $t=0$ give $(1-V)^{-1}+W/(1-W)$. In the selected
factor the divisibility term multiplies $P_j^*$ by
$\bar\lambda q^{s+z-1}$, while the rescaling term multiplies the
full sum by $-q^{-3/2}q^{z-1/2}q^{1-w}=-q^{z-1-w}$. Consequently
\[
 H_\fp=\frac{1-VW+(1-V)(1-W)P_j^*}{1-D},\qquad
 G_\fp=\frac{\bar\lambda}{T}\frac{(1-V)(1-W)P_j^*}{1-D}-Y_0 H_\fp .
\]

On $\mathcal R_e$ we have $|V|\le q^{-2}$,
$|E|\le q^{-1-96e}$ and $|E/T|\le q^{-1/2-80e}$.
The factors $1-V,1-W,1-D,1-E$ are bounded away from zero.
For $j=0$, $|D|=|T|$ and $|E|\le |D|q^{-1/2-80e}$. Hence
\[
 P_0^*=-D+O(|E|+|D|q^{-3/2}),\qquad
 P_0^*/D=-1+O(q^{-1/2-80e}).
\]
Since $|DW|\le q^{-1-16e}$ and $\bar\lambda D/T=\bar\rho$,
substitution gives (1) and (2).

For $j>0$ the bounds for
$|\mathcal J_j/T|$ in order of increasing $j$ are
\[
 q^{-1/2},\quad q^{1/2-32e},\quad
 q^{1/2-32e}+q^{1/2-48e},\quad q^{1/2-48e},\quad q^{1/2-80e}.
\]
Together with $q|Y_0|\le q^{1/2}$ these imply
$P_j^*/T\ll q^{1/2}$. This gives (3) since $D=W=0$.
\end{proof}

\subsection{The contribution of a class of frequencies}
\label{subsec:classfreq}

In this subsection we combine Lemma~\ref{lem:region} of \S\ref{subsec:localfreq} with
the estimate for prime sums in \S\ref{sec:hyp}. For each class in
Lemma~\ref{lem:detector}, the exponent $R$ below measures its cardinality.

For $a'\in[a_f,1]$, $R\in[0,1]$, $d>0$ and $\eta\ge0$ put
\begin{equation}\label{eq:Phi}
 \Phi_\eta(d;a',R)=a'-B+h\Bigl(z_0-\frac16\Bigr)-\frac{l_y}2-\frac\ell2
 +d(R-z_0)+16e+(l_y+\ell)\eta .
\end{equation}

\begin{proposition}\label{prop:frequency}
Let $0<\eta\le1/4$ and let $\mathfrak B$ be a subset of one class
$a'$ of Lemma~\ref{lem:detector} satisfying
\[
 U\le q_u<2U,\quad U=Z^d,\quad d_{\min}\le d\le h+\zeta,\qquad
 \#\mathfrak B\ll U^{R+\eps}(1+T_1)^A .
\]
On $\Rea(s,w,z)=(a'+16e,1/2+\eta,z_0)$ with
$\max(|\Ima s|,|\Ima w|,|\Ima z|)\le T_1$, its contribution
to $J_\psi(Z)$ in \eqref{eq:J-f} and \eqref{eq:mellin} is
\[
 \ll_\psi Z^{C(B)+\Phi_\eta(d;a',R)+\eps'}(1+T_1)^{A'},
 \qquad \eps'=5\eps+\eps_1 .
\]
\end{proposition}

\begin{proof}
For $u\in\mathfrak B$ the powers of $X,Y,Z,q_u$ satisfy
\[
 |X^{1/2-z}Z^{s+z-1}Y^{w-1}q_u^{-z}|
\le Z^{l_x(1/2-z_0)+a'+16e+z_0-1+l_y(\eta-1/2)}U^{-z_0}.
\]
The product $e^{(s+z-1)^2}\cM(z)\widehat W_{1,\mathrm{add}}(w)$ is rapidly decreasing in the heights.

Since $\psi\bar\chi_u\in\cX_u$, Lemma~\ref{lem:detector}(2) gives
$|L_F^S(s,\psi\bar\chi_u)|^{-1}\ll U^{\eps_1}$.
The primitive character $\chi_u^*$ inducing $\chi_u$ is nonprincipal
of finite order and $\N\ff_{\chi_u^*}\ll U$. Hence
\[
 L_F^S(w,\chi_u)=L_F(w,\chi_u^*)
 \prod_{\substack{\fp\in S\ \mathrm{or}\ \fp\mid u\\
                  \fp\nmid\ff_{\chi_u^*}}}
 (1-\chi_u^*(\fp)q_\fp^{-w}).
\]
The product has modulus at most $2^{|S|+\omega_0(u)}\ll_\eps U^\eps$.
By \GRHf$(F)$ and Lemma~\ref{lem:lindelof},
\[
 |L_F^S(w,\chi_u)|\ll_\eps U^{\eps}(3+T_1)^{\eps}.
\]

For $\fp\nmid u$ write
$G_\fp=-\bar\chi_u(\fp)H_\fp+O(q_\fp^{-1/2})$
by Lemma~\ref{lem:region}(2). The main term of \eqref{eq:correction} is
\[
 \Bigl(\prod_{\fp\notin S}H_\fp\Bigr)
 \prod_i\bigl(-P_i^{z-1/2}Q_i(u;z)\bigr)
\]
where
\[
 Q_i(u;z)=P_i^{-1/2}\sum_{\fp\notin S,\ \fp\nmid u}\bar\chi_u(\fp)
 W_i\Bigl(\frac{q_\fp}{P_i}\Bigr)\Bigl(\frac{q_\fp}{P_i}\Bigr)^{z-1}.
\]
As in \cite[(6.10)]{Hu}, the character is $\bar\chi_u$,
nonprincipal by Lemma~\ref{lem:paired}(2). In
Lemma~\ref{lem:prime-sums} take
$V(x)=W_i(x)x^{z_0-1}$, $\gamma=\Ima z$ and
$\mathfrak a=(uR)\cap\mathcal O_F$. By \GRHf$(F)$,
\[
 |Q_i(u;z)|\ll_\eta P_i^{\eta}\log(U(3+T_1))(3+T_1)^2 .
\]

In the other terms fix the primes at which $\fp_i\mid u$ or
the error term occurs. Elsewhere $H_{\fp_i}$ reappears, so
disjointness of the supports gives independent sums $Q_i$
without division by $H_{\fp_i}$. By Lemma~\ref{lem:region}(1),(3)
the remaining Euler product is $\ll_\eps U^\eps$.
For the fixed indices Lemma~\ref{lem:region}(2)--(3) gives
\begin{align*}
 \sum_{\substack{P_i<q_\fp<2P_i\\\fp\nmid u,\ \fp\notin S}}
 q_\fp^{z_0-1}|G_\fp+\bar\chi_u(\fp)H_\fp|
 &\ll P_i^{z_0-1/2},\\
 \sum_{\substack{P_i<q_\fp<2P_i\\\fp\mid u,\ \fp\notin S}}
 q_\fp^{z_0-1}|G_\fp|
 &\ll \omega_0(u)P_i^{z_0-1/2}.
\end{align*}
Since $(1+\omega_0(u))^{J_0}\ll_\eps U^\eps$, we obtain
\[
 |\cH_{\psi,u,Z}(s,w,z)|\ll Z^{\ell(z_0-1/2)+\ell\eta+\eps}U^{\eps}(3+T_1)^{A}.
\]
Integrating and summing over $\mathfrak B$ gives for $I_{\psi,\rm mod}$
\[
 \ll Z^{l_x(1/2-z_0)+a'+16e+z_0-1+l_y(\eta-1/2)+\ell(z_0-1/2)+\ell\eta+\eps}
 U^{R-z_0+\eps_1+3\eps}(1+T_1)^{A'} .
\]
The count, numerator and Euler product each contribute $U^\eps$. Since $U\le Z$ and $\mathcal N(Z)^{-1}\ll(\log Z)^{J_0}
\ll_\eps Z^\eps$, the exponent apart from $\eps'$ relative to
$C(B)=B-(4+b)/6$ is
\[
 \frac{l_x}2+(1-l_x+\ell)z_0+a'-1-\frac{l_y}2-\frac\ell2-B+\frac{4+b}6
 +d(R-z_0)+16e+(l_y+\ell)\eta ,
\]
and $1-l_x+\ell=h$, $l_x/2-1+(4+b)/6=-h/6$ (Lemma~\ref{lem:geometry}(1))
turn it into $\Phi_\eta(d;a',R)$.
\end{proof}

\subsection{Shifting the lines of integration}
\label{subsec:contours}

In this subsection we pass from the lines in \S\ref{subsec:mellin} to those of
Proposition~\ref{prop:frequency}. Set $\sigma_g=\beta+20e$.
For $q_u>1$ the numerator is entire, and the reciprocal in
\eqref{eq:mellin} is holomorphic for $\Rea s>\beta$.

Shift the lines successively in the order
\[
 (4,4,2)\longrightarrow(4,4,z_0)
 \longrightarrow(\sigma_g,4,z_0)
 \longrightarrow(\sigma_g,1/2+\eta,z_0)
\]
in coordinates $(\Rea s,\Rea w,\Rea z)$.
Here $6z_0=2>1$. Truncate all three
integrals at height $T_1$. In class $a'$ move the remaining
$s$-segment to $\Rea s=a'+16e$ within the zero-free rectangle
of Lemma~\ref{lem:detector}(1).

The horizontal integrals and the discarded tails are
$O_{\psi,L}(Z^{D_\psi}T_1^{-L})$ for every $L>0$, with $D_\psi$
independent of $L$. Indeed,
\[
 \max\{|\Ima s|,|\Ima w|,|\Ima z|\}
 \le 2\max\{|\Ima(s+z)|,|\Ima w|,|\Ima z|\}.
\]
The Gaussian and the two Mellin transforms thus give arbitrary decay
on the fixed strips. On the horizontal segments use Lemma~\ref{lem:detector}(2),
and on $\Rea s\ge\sigma_g$ use \eqref{eq:global-line} below.
Lemma~\ref{lem:region} bounds the correction by a fixed power
of $Z$ even with absolute values inside the prime sums. The number
of frequencies here is $O(Z^{h+\zeta})$ by ideal counting and finiteness
of $R^\times/\Gamma$.

For $q_u>1$ take $\chi\in\cX_u$ and for $q_u=1$ take
$\chi=\psi\bar\chi_u$ (including $\chi=\psi$ when $u=1$).
By Lemma~\ref{lem:paired} and \eqref{eq:beta}, $L_F^S(s,\chi)$
is entire and zero-free for $\Rea s>\beta$. By \eqref{eq:poly-paired},
Lemma~\ref{lem:poly} and the Euler product for $\Rea s>2$,
\[
 \sup_{|s-(2+it)|<2-\beta-e}|L_F^S(s,\chi)|
 \ll_\psi (q_u(3+|t|))^{A_F+1}.
\]
Lemma~\ref{lem:bc} with $(\sigma_1,\eta)=(\beta+e,19e)$ gives
\begin{equation}\label{eq:global-line}
 |L_F^S(s,\chi)|^{\pm1}\ll_{\eps}(q_u(3+|t|))^{\eps}\qquad(\Rea s\ge\sigma_g).
\end{equation}

\begin{lemma}\label{lem:Phi-identity}
With $\delta'=2a'-1$,
\[
 \Phi_0(d;a',R)=C_0+\frac{\delta'}2-h(1-R)-(h-d)(R-z_0)+16e .
\]
\end{lemma}

\begin{proof}
Since $B=11/12-\ell/4$, substitution from \eqref{eq:geometry} gives
\begin{align*}
 \Phi_0(h;a',R)-16e
 &=a'-B-h/6-l_y/2-\ell/2+hR\\
 &=-3/4-\ell/4-b/3+hR+\delta'/2\\
 &=C_0-h(1-R)+\delta'/2 .
\end{align*}
Now subtract $(h-d)(R-z_0)$.
\end{proof}

\subsection{Small and large frequencies}
\label{subsec:outerfreq}

In this subsection we estimate \eqref{eq:mellin} directly outside $Z^{d_{\min}}<q_u\le Z^{h+\zeta}$. For small $q_u$ we use
\eqref{eq:global-line} of \S\ref{subsec:contours}, and for large
$q_u$ we increase $\Rea z$.

\begin{lemma}\label{lem:outer}
\begin{enumerate}
\item \textup{(Small frequencies.)} For $0<\eta\le1/4$ the frequencies $u\ne1$ with
$q_u\le Z^{d_{\min}}$, including those with $q_u=1$, contribute, on the
lines $(\sigma_g,1/2+\eta,z_0)$,
\[
 \ll_\psi Z^{C(\beta)+h/6-l_y/2+2d_{\min}/3+20e+l_y\eta+\eps}(1+T_1)^{A}.
\]
\item \textup{(Large frequencies.)} For every $D>0$ there is $z_\infty>2$
such that the frequencies with $q_u>Z^{h+\zeta}$ contribute
$\ll_\psi Z^{-D}$ on the lines $(2,2,z_\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $u\ne1$, $U\le q_u<2U$, Lemmas~\ref{lem:paired}(2)--(3)
and~\ref{lem:lindelof} give
$L_F^S(w,\chi_u)\ll_\eps (U(3+|\Ima w|))^\eps$.
Use \eqref{eq:global-line} for the reciprocal and
Lemma~\ref{lem:region} on $\mathcal R_e$ for
\[
 |q_\fp^{z-1}G_\fp|\ll
 \begin{cases}q_\fp^{z_0-1},&\fp\nmid u,\\
 q_\fp^{z_0-1/2},&\fp\mid u.
 \end{cases}
\]
There are at most $\omega_0(u)$ primes of the second kind. Thus
\[
 |\cH_{\psi,u,Z}|\ll Z^{\ell z_0+\eps}U^\eps,\qquad
 \sum_{U\le q_u<2U}q_u^{-z_0}\ll U^{1-z_0}.
\]
As in Proposition~\ref{prop:frequency}, replacing $\ell(z_0-1/2)$ by
$\ell z_0$ gives the exponent relative to $C(\beta)$
\[
 \sigma_g-\beta+h(z_0-1/6)-l_y/2+l_y\eta+d_{\min}(1-z_0)
 =20e+h/6-l_y/2+l_y\eta+2d_{\min}/3.
\]

(2) First move $z$ to $z_\infty>2$, then $s,w$ to $2$.
During these shifts the sums over $\fp_i$ are
$\ll P_i^{\Rea z}(1+\omega_0(u))$ by Lemma~\ref{lem:region}, and the
remaining local product is $\ll q_u^{\eps/4}$. Thus the sum converges
normally and the final integral is
\[
 \ll Z^{l_x/2+1+l_y+hz_\infty}\sum_{q_u>Z^{h+\zeta}}q_u^{-z_\infty+\eps/2}
 \ll Z^{l_x/2+1+l_y+h+\zeta-\zeta z_\infty+\eps},
\]
as in the tail estimate preceding \cite[(13.20)]{NF3}. Take $z_\infty>(l_x/2+1+l_y+h+\zeta+D+1)/\zeta$.
\end{proof}

\subsection{The principal frequency}
\label{subsec:principalfreq}

In this subsection we evaluate the term $u=1$ in \eqref{eq:mellin}. The factors $\zeta_F^S(w)$ and $\zeta_F^S(6z)$ in
\S\ref{subsec:mellin} have simple poles at $w=1$ and $z=1/6$,
respectively. We identify the double residue after normalization
with $f_\psi$ of \S\ref{subsec:aux}, up to an explicit error.

\begin{lemma}[Principal region]\label{lem:principal-box}
Let $u=1$ and
$\mathcal R_P=\{\Rea s\ge13/15,\ \Rea w\ge19/20,\ \Rea z\ge33/200\}$.
With $V=q^{-6z}$, $W=q^{-w}$, $D=\psi(\fp)q^{-s}$,
$E=\vartheta(\fp)^6q^{4-6s}V$, $q=q_\fp$, one has the identities
\begin{align}
 (1-E)(1-D)(H_\fp-1)&=-VW+DW+DV(1-W)-(q-1)DVW(1-W)\notag\\
 &\quad+E-DE-EW^2(1-V)-E(1-W)/q,\label{eq:H-identity}\\
 (1-V)(1-D)(1-E)(G_\fp+1)&=-D-qVW+V+\frac ED+\mathcal P_\fp,\label{eq:G-identity}
\end{align}
where $\mathcal P_\fp$ is a polynomial with bounded integer
coefficients in $V,W,D,E,D^{-1}E,q^{\pm1}$ each of whose monomials has
modulus $\le q^{-9/5}$ on $\mathcal R_P$. Consequently, uniformly on
$\mathcal R_P$, in the heights and in all unitary phases,
\[
 |H_\fp-1|\ll q_\fp^{-9/5},\qquad |G_\fp+1|\ll q_\fp^{-13/15}.
\]
\end{lemma}

\begin{proof}
\eqref{eq:H-identity} follows from \eqref{eq:local-P} with $u=1$ by
clearing denominators, as in \cite[display after (13.12)]{NF3} with
$\eta\mapsto\psi$. For \eqref{eq:G-identity} expand
\cite[(6.11), (6.13)]{Hu}
\begin{align*}
 (1-D)G_\fp&=(D^{-1}-W)(1-V)(1-W)P^*_\fp-W(1-VW),\\
 (1-E)P_\fp^*&=E\Bigl(\frac{1-q^{-1}}{1-V}+W\Bigr)
 -D\Bigl(1+\frac{(q-1)WV}{1-V}\Bigr).
\end{align*}
At $(\Rea s,\Rea w,\Rea z)=(13/15,19/20,33/200)$ write each
monomial's modulus as $q^{-\kappa}$. We obtain
\begin{center}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
\eqref{eq:H-identity} & $VW$ & $DW$ & $DV$ & $qDVW$ & $E$ & $DE$ & $E/q$ & others\\
$300\kappa$ & $582$ & $545$ & $557$ & $542$ & $657$ & $917$ & $957$ & $\ge825$\\
\midrule
\eqref{eq:G-identity} & $D$ & $qVW$ & $V$ & $E/D$ & $DW$ & $DV$ & $qVW^2$ & others\\
$300\kappa$ & $260$ & $282$ & $297$ & $397$ & $545$ & $557$ & $567$ & $\ge579$\\
\bottomrule
\end{tabular}
\end{center}
Each $\kappa$ is a nonnegative combination of $\Rea s,\Rea w,6\Rea z$
plus a constant, hence nondecreasing on $\mathcal R_P$. Since
$|D|\le q^{-13/15}$, $|V|\le q^{-99/100}$ and $|E|\le q^{-219/100}$, the
denominators are bounded away from zero. The smallest exponents are
$13/15$ for $G_\fp+1$ and $271/150>9/5$ for $H_\fp-1$.
\end{proof}

\begin{lemma}[Principal term]\label{lem:principal}
Let $\omega_P=\frac{13}{30}\min_i\ell_i$ and $\sigma_g=\beta+20e$. The
contribution of $u=1$ to $J_\psi(Z)$ equals
\[
 f_\psi(Z)+O_\psi\bigl(Z^{C(\beta)-m_P}\bigr),\qquad
 m_P=\frac12\min\Bigl\{\frac{l_y}{20},\frac h{600},\omega_P\Bigr\},
\]
provided $e<m_P/(100(21+h))$.
\end{lemma}

\begin{proof}
On fixed strips away from its pole $\zeta_F^S$ has polynomial
vertical growth by the argument of Lemma~\ref{lem:poly} applied to
$(s-1)\zeta_F^S(s)/(s+2)$ near the critical strip.

Following \cite[\S13.5, ``The principal residues explicitly'']{NF3},
move
\[
 (4,4,2)\longrightarrow(\sigma_g,1+e,1/6+e)
 \longrightarrow(\sigma_g,19/20,1/6+e).
\]
In the residue at $w=1$ move $\Rea z$ to $33/200$, crossing $z=1/6$.
Throughout, $\sigma_g>13/15$ and $(s,w,z)\in\mathcal R_P$.
By Lemma~\ref{lem:principal-box},
$\cH_{\psi,1,Z}\ll Z^{\ell\Rea z+\eps}$.
The reciprocal $1/L_F^S(s,\psi)$ is holomorphic for $\Rea s\ge\sigma_g$
and satisfies \eqref{eq:global-line}. The exponent before $Z^\eps$ is
\[
 l_x/2+\Rea s-1+h\Rea z+l_y(\Rea w-1)
 =C(\Rea s)+h(\Rea z-1/6)+l_y(\Rea w-1).
\]
Thus the two remaining integrals are bounded, respectively, by
\[
 Z^{C(\beta)-l_y/20+(20+h)e+\eps},\qquad
 Z^{C(\beta)-h/600+20e+\eps}
\]
up to constants \cite[(13.19)]{NF3}. The double residue of the integrand for $I_{\psi,\rm mod}$ at
$(w,z)=(1,1/6)$ is
\[
 c_\psi X^{1/3}Z^{s-5/6}e^{(s-5/6)^2}
 \frac{\cH_{\psi,1,Z}(s,1,1/6)}{L_F^S(s,\psi)}.
\]
At the double residue put $v=q^{-1}$, $E=\vartheta(\fp)^6q^{3-6s}$,
$D=\psi(\fp)q^{-s}$ and $K_\fp=1-vE-(1-v)D$. Substitution gives
\cite[(6.15)--(6.16)]{Hu}
\[
 H_\fp=\frac{(1-v^2)K_\fp}{(1-E)(1-D)},\qquad
 B_\fp+1=\frac{(1-v)(E/D-vE-(1-v)D)}{K_\fp},\quad B_\fp=G_\fp/H_\fp .
\]
For $\sigma=\Rea s>2/3$, $v|E|+(1-v)|D|<1$ and
$H_\fp-1\ll q^{-2}+q^{-1-\sigma}+q^{3-6\sigma}$ locally uniformly.
Hence $H_\psi$ is holomorphic and nonzero there.

For $\sigma\ge3/4$
we have $|E/D|=q^{3-5\sigma}\le q^{-\sigma}$ and
$B_\fp+1\ll q^{-\sigma}$. The disjoint prime supports now give
\[
 \frac{(-1)^{J_0}\cH_{\psi,1,Z}(s,1,1/6)}{Z^{\ell/6}\mathcal N(Z)}
 =H_\psi(s)\prod_i\sum_\fp\mu_{i,Z}(\fp)\bigl(-B_\fp(s)\bigr)
 =H_\psi(s)\bigl(1+O(Z^{-(13/15)\min_i\ell_i})\bigr)
\]
on $\Rea s\ge13/15$, where
$\mu_{i,Z}(\fp)=W_i(q_\fp/P_i)q_\fp^{-5/6}/S_i(Z)$. Since $X^{1/3}Z^{s-5/6+\ell/6}=Z^{C(s)}$, the main term
is $f_\psi(Z)$ after returning the $s$-line to $2$ by
\eqref{eq:global-line} and Gaussian decay. On $\sigma_g$ the error
is $\ll Z^{C(\beta)+20e-2\omega_P}$.
\end{proof}

\subsection{The estimate for \texorpdfstring{$J_\psi-f_\psi$}{the remainder}}

In this subsection we combine the estimates of \S\S\ref{subsec:classfreq}--\ref{subsec:principalfreq}.
The exponent $m$ must be independent of $\psi$ for the Mellin
inversion argument in \S\ref{sec:proof}.

\begin{proposition}\label{prop:high}
There is $m>0$, depending only on $B,b$, $a_f$, $\zeta$ and
$J_0$, such that for every oriented $\psi\in\cF_\omega^\infty$,
\[
 |J_\psi(Z)-f_\psi(Z)|\ll_\psi Z^{C(\beta)-m}\qquad(Z\ge Z_0(\psi)).
\]
\end{proposition}

\begin{proof}
By absolute convergence in \eqref{eq:mellin}, separate $u=1$
and divide the remaining frequencies into
\[
 q_u\le Z^{d_{\min}},\qquad
 Z^{d_{\min}}<q_u\le Z^{h+\zeta},\qquad q_u>Z^{h+\zeta}.
\]
Apply Lemma~\ref{lem:principal} to $u=1$ and Lemma~\ref{lem:outer}
to the first and last ranges. In the middle range intersect
$[U,2U)$, $U=2^j Z^{d_{\min}}$, $j\ge0$, with the indicated interval.

In Proposition~\ref{prop:frequency} use the trivial count at $a_f$
and Lemma~\ref{lem:count} otherwise. By Lemma~\ref{lem:scalar} below,
\[
 R=\begin{cases}1,&a'=a_f,\\1-2\delta'/3,&a'>a_f\end{cases}
 \quad\Longrightarrow\quad
 \Phi_0(d;a',R)\le -\Delta+16e .
\]
We may enlarge $C(B)$ to $C(\beta)$ in the class estimates.
By Lemma~\ref{lem:geometry}(5) we may take
\[
 \Delta_s=l_y/2-h/6-1/150>1/100,\qquad
 m=\tfrac14\min\{\Delta,\Delta_s,m_P\}>0.
\]
Choose $\eps,\eps_1,\eta$ sufficiently small, then $0<e\le1/1000$ with
\[
 16e+(l_y+\ell)\eta+\eps'<m,\quad 20e+l_y\eta+\eps<m,\quad
 e<\frac{m_P}{100(21+h)}.
\]
Take $A'$ at least as large as all the exponents of $1+T_1$.
Choose $\tau$ sufficiently small for Lemma~\ref{lem:detector}, then
the decay order $L$ sufficiently large, so that \cite[(13.20)]{NF3}
\[
 A'\tau<m,\qquad L\tau>D_\psi-C(\beta)+2m.
\]
Summing over the $O_e(1)$ classes, $O(\log Z)$ dyadic intervals
and finitely many character families introduces a factor $Z^{o(1)}$.
Thus $J_\psi(Z)-f_\psi(Z)\ll_\psi Z^{C(\beta)-m}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}
\label{sec:proof}

In this section we combine the estimates of Sections~\ref{sec:direct} and~\ref{sec:high}. The first lemma compares the exponents for the
different classes of frequencies. The second uses Mellin inversion
to deduce a common zero-free half-plane for all twists.

\begin{lemma}[Comparison of exponents]\label{lem:scalar}
Under the hypotheses of Section~\ref{sec:high}, let
$d_{\min}\le d\le h+\zeta$, $a_f<a'\le1$ and $R'=1-2(2a'-1)/3$.
Then
\begin{enumerate}
\item $\Phi_0(d;a_f,1)\le-\Delta+16e$.
\item $\Phi_0(d;a',R')\le C_0+\zeta+16e\le-\Delta+16e$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:Phi-identity}, for $\delta'=2a'-1$,
\[
 \Phi_0(d;a',R)-C_0-16e
 =\delta'/2-h(1-R)+(d-h)(R-z_0).
\]
For $a'=a_f$, $R=1$, the right side is at most
$a_f-1/2+2\zeta/3\le-\Delta-C_0$.

For $a'>a_f$, $0\le R'-z_0=2(1-\delta')/3\le2/3$.
Since $h>3/4$ by Lemma~\ref{lem:geometry}(2),
\[
 \Phi_0(d;a',R')-16e
 \le C_0-\delta'(2h/3-1/2)+2\zeta/3
 < C_0+\zeta<-\Delta .\qedhere
\]
\end{proof}

\begin{lemma}[Nonvanishing by Mellin inversion]\label{lem:closure}
Let $F\supseteq\mu_{12}$ satisfy \GRHf$(F)$. Let $\omega$ be a
continuous unitary Hecke character of $F$ with $\omega\ne\theta\N^{it}$
for all finite-order $\theta$ and $t\in\mathbb R$. Put
$\beta=\beta_\omega>1/2$ and take $13/15<B<\min\{\beta,7/8\}$,
$m>0$. Suppose that for every oriented $\psi\in\cF_\omega^\infty$ the
function $J_\psi$ and its principal part $f_\psi$ of \eqref{eq:J-f}
satisfy, for every $\eps>0$ and $Z\ge Z_0(\psi,\eps)$,
\[
 |J_\psi(Z)|\ll_{\psi,\eps}Z^{C(B)+\eps},\qquad
 |J_\psi(Z)-f_\psi(Z)|\ll_\psi Z^{C(\beta)-m}.
\]
Then $\beta_\omega\le\max\{B,\beta_\omega-m\}$. Hence the hypotheses
cannot all hold.
\end{lemma}

\begin{proof}
Following \cite[Lemma~8.1]{Hu}, put $\sigma_*=\max\{B,\beta-m\}$.
The hypotheses at infinity and a shift to the right in
\eqref{eq:J-f} at zero give, for every $A,\eps>0$,
\[
 f_\psi(Z)\ll
 \begin{cases}
 Z^{C(B)+\eps}+Z^{C(\beta)-m},& Z\to\infty,\\
 Z^A,& Z\downarrow0 .
 \end{cases}
\]
On a compact subset $K$ of $\Rea s>\sigma_*$ choose
$0<\eps<\min_{s\in K}(\Rea s-B)$ and $A>\max_{s\in K}\Rea C(s)$.
Thus $\mathcal I_\psi(s)=\int_0^\infty f_\psi(Z)Z^{-C(s)}\,dZ/Z$
converges locally uniformly and is holomorphic there. On $\Rea s=2$,
$Z^{-C(2)}f_\psi(Z)\in L^1(dZ/Z)$, and the inverse Mellin integrand
in \eqref{eq:J-f} is integrable by Gaussian decay and absolute
convergence of the Euler products. Since $L_F^S(s,\psi)$ is entire,
Fourier inversion in $\log Z$ on this line and the identity theorem give
\[
 L_F^S(s,\psi)\mathcal I_\psi(s)=e^{(s-5/6)^2}H_\psi(s)\ne0
 \qquad(\Rea s>\sigma_*),
\]
where the last assertion follows from Lemma~\ref{lem:principal}
and $\sigma_*>2/3$.

The omitted Euler factors are nonzero there. Conjugation and imaginary
translation preserve real parts of zeros, so \eqref{eq:beta-infinite}
gives $\beta\le\sigma_*<\beta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $F=K(\zeta_{12})$ and $\omega_F=\omega\circ\N_{F/K}$.
All factors in \eqref{eq:base-change} are holomorphic in the open
critical strip. Thus \cite[(2.1), Lemma~2.1]{Hu} gives
\[
 0<\Rea\rho<1,\quad L_K(\rho,\omega)=0
 \quad\Longrightarrow\quad L_F(\rho,\omega_F)=0 .
\]
Section~\ref{subsec:boundary} treats $\Rea s\ge1$. If
$\omega_F=\theta\N^{it}$ with $\theta$ of finite order, then
$L_F(s,\omega_F)=L_F(s-it,\theta)\ne0$ for $1/2<\Rea s<1$ by
\GRHf$(F)$.

In the remaining case suppose $\beta=\beta_{\omega_F}>13/15$.
In Definition~\ref{def:geometry} and \eqref{eq:floor-condition} take
\[
 13/15<B<\min\{\beta,7/8\},\quad b=0,\quad J_0=1,\qquad
 a_f-1/2=\zeta=\min\{1/100,-C_0/4\}.
\]
By Lemma~\ref{lem:geometry}, \eqref{eq:direct-hyp} holds and
$\Delta=-C_0-2\zeta>0$. Propositions~\ref{prop:direct} and
\ref{prop:high} give, for every oriented $\psi\in\cF_{\omega_F}^\infty$,
\[
 |J_\psi(Z)|\ll_{\psi,\eps}Z^{C(B)+\eps},\qquad
 |J_\psi(Z)-f_\psi(Z)|\ll_\psi Z^{C(\beta)-m}
\]
with $m>0$ independent of $\psi$. Lemma~\ref{lem:closure} now
gives a contradiction. Hence $\beta_{\omega_F}\le13/15$.
\end{proof}

\begin{remark}[Results used in the proof]\label{rem:inputs}
The arithmetic conventions and Poisson formula are those of \cite[Proposition~3.1, Lemma~3.6]{Hu}.
We use \cite[Theorem~3.5, Lemmas~4.3, 4.8]{Hu} for the second moment with prescribed
prime divisors and \cite[Theorems~4.1, 4.2]{Hu} for the two moments
without prescribed prime divisors. Lemma~\ref{lem:gram} gives a
direct proof for $b=0$.

The initial bound is $\beta\le1$ by the Euler product. Since $R'\ge z_0=1/3$,
Lemma~\ref{lem:scalar} applies even at $\beta=1$. Neither the
zero-free region of \cite{Hu} nor its Proposition~6.3 is needed.
\end{remark}

\section{Orders of Weil \texorpdfstring{$L$}{L}-functions above a Hecke character}
\label{sec:orders}

In this section we deduce Theorem~\ref{thm:B} from Theorem~\ref{thm:A} of
Section~\ref{sec:proof} by comparing orders above a fixed unitary
character $\chi$ of $C_E$. Section~\ref{sec:realshifts} treats the
nonunitary case.

\subsection{Relative Weil groups}
\label{subsec:relative}
In this subsection we recall the induction formula used in \S\ref{subsec:orderrelation}.
For a finite Galois extension $E/F$ put $\fG=\operatorname{Gal}(E/F)$.
The relative Weil group $\cW=W_{E/F}$ fits into the exact sequence
\[
 1\longrightarrow C_E\longrightarrow\cW\longrightarrow\fG\longrightarrow1.
\]
Conjugation by a lift of $g\in\fG$ acts on $C_E$ by $g$.
For $\fU\le\fG$ write $\cW_\fU$ for its inverse image. By
\cite[\S1.1, (1.1.1), (1.2.2), pp.~3--4]{Tate},
\[
 \cW_\fU=W_{E/E^\fU},\qquad \cW_\fU^{\rm ab}=C_{E^\fU},\qquad
 (C_E\to\cW_\fU^{\rm ab})=\N_{E/E^\fU}.
\]
Via $\cW_\fU^{\rm ab}=C_{E^\fU}$, a character $\eta$ of $\cW_\fU$
defines a Hecke character $\eta'$ of $E^\fU$. Restriction gives
$\eta'\circ\N_{E/E^\fU}=\eta|_{C_E}$.

Every continuous finite-dimensional representation $V$ of $W_F$ factors
through some $W_{E/F}$ \cite[\S1.1, (W$_4$), and \S2.1]{Tate}. Indeed, choose
a neighborhood of the identity in $\mathrm{GL}(V)$ containing no
nontrivial subgroup. Its inverse image under the representation
contains $\ker(W_F\to W_{E/F})$ for some $E$ by the inverse limit
topology, so this kernel acts trivially.

For a representation
$\rho$ of $\cW_\fU$ and a character $\eta$ as above,
\cite[(2.3.5), (3.3.1)--(3.3.2)]{Tate} gives
\[
 L_F(s,\Ind_{\cW_\fU}^{\cW}\rho)=L_{E^\fU}(s,\rho),\qquad
 L_{E^\fU}(s,\eta)=L_{E^\fU}(s,\eta').
\]
Meromorphic continuation follows from \cite[(3.5.3) and its proof]{Tate}
on removing the meromorphic archimedean factors, which respect induction.

For unitary $V\simeq\bigoplus_j V_j$ with $V_j$ irreducible, we have
$L_F(s,V)=\prod_jL_F(s,V_j)$, and
\[
 |\log L_F(s,V)|\le(\dim V)\log\zeta_F(\Rea s)\qquad(\Rea s>1)
\]
by absolute convergence of the Euler logarithm.
For unitary $\eta'$ we use the following consequences of
\S\ref{subsec:boundary} and the Euler product
\cite[Chapters~XIV--XV]{Lang}.
\begin{enumerate}
\item[(H1)] $L(s,\eta')$ is holomorphic on $\Rea s>0$ except for a simple
pole at $s=1+i\tau$ when $\eta'=\N^{i\tau}$.
\item[(H2)] $L(s,\eta')$ has no zeros in $\Rea s\ge1$.
\end{enumerate}

\subsection{The stabilizer of a character and its projective representations}
\label{subsec:projective}
In this subsection we use Clifford theory \cite{Clifford} to describe the irreducible
unitary representations of $\cW$ whose
restriction to $C_E$ contains a fixed unitary character $\chi$.
The multiplicities in Lemma~\ref{lem:clifford} enter the order
formula in \S\ref{subsec:orderrelation}.

Put $\chi^g=\chi\circ g^{-1}$ and $\fH=\{g\in\fG:\chi^g=\chi\}$.
Choose lifts $t_h$ of $h\in\fH$ with $t_1=1$. Write
\[
 \cW_\fH=\bigsqcup_{h\in\fH}C_Et_h,\qquad
 \tilde c(g,h)=t_gt_ht_{gh}^{-1},\qquad c(g,h)=\chi(\tilde c(g,h)).
\]
Associativity and $\chi\circ g=\chi$ give
\[
 c(g,h)c(gh,k)=c(h,k)c(g,hk),\qquad c(1,h)=c(h,1)=1,\qquad |c|=1.
\]
Let $\Irr_c(\fH)$ denote the equivalence classes of irreducible unitary
projective representations with multiplier $c$, that is,
\[
 P:\fH\to U(d_P),\qquad P(g)P(h)=c(g,h)P(gh),\qquad d_P=\dim P .
\]
Here $P\simeq Q$ means $Q(h)=TP(h)T^{-1}$ for all $h\in\fH$
with a single invertible $T$. For each such $P$ put
\[
 U_P(at_h)=\chi(a)P(h),\qquad V_P=\Ind_{\cW_\fH}^{\cW}U_P .
\]
Indeed, $(at_g)(bt_h)=a\,g(b)\tilde c(g,h)t_{gh}$ gives
\[
 U_P((at_g)(bt_h))=\chi(ab)c(g,h)P(gh)=U_P(at_g)U_P(bt_h).
\]
Conversely, for irreducible unitary $U$ of $\cW_\fH$ with
$U(a)=\chi(a)I$ on $C_E$, take $P(h)=U(t_h)$.

\begin{lemma}\label{lem:schur}
\begin{enumerate}
\item For $P,Q\in\Irr_c(\fH)$,
$|\fH|^{-1}\sum_{h\in\fH}\tr P(h)\overline{\tr Q(h)}=\delta_{PQ}$.
\item $\Irr_c(\fH)$ is finite and $\sum_{P}(\dim P)^2=|\fH|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $R,Q$ be unitary $c$-representations. On $\Hom(Q,R)$ the
multipliers cancel, so $h\mapsto(X\mapsto R(h)XQ(h)^{-1})$ is a
representation of $\fH$. Averaging its character gives
\[
 \dim\Hom_c(Q,R)=\frac1{|\fH|}\sum_{h\in\fH}
 \tr R(h)\overline{\tr Q(h)}.
\]
For $R=P$ and $P,Q$ irreducible, Schur's lemma gives (1).

(2) On $\mathbb C^{\fH}$ put $L(g)e_h=c(g,h)e_{gh}$. The cocycle
identity gives $L(g)L(h)=c(g,h)L(gh)$. Since $L$ is unitary and
$\tr L(g)=|\fH|\delta_{g,1}$, the multiplicity formula gives
\[
 \dim\Hom_c(P,L)=d_P,\qquad
 L\cong\bigoplus_{P\in\Irr_c(\fH)}P^{\oplus d_P}.
\]
Thus every $P$ occurs and $|\fH|=\sum_Pd_P^2$.
\end{proof}

\begin{lemma}\label{lem:clifford}
\begin{enumerate}
\item Each $V_P$ is irreducible, and $V_P\cong V_Q$ only if $P\cong Q$.
\item Every irreducible unitary representation of $\cW$ whose restriction
to $C_E$ contains $\chi$ is isomorphic to $V_P$ for a unique
$P\in\Irr_c(\fH)$.
\item Let $\fU\le\fH$ and let $\eta$ be a character of $\cW_\fU$ with
$\eta|_{C_E}=\chi$. Put $e_\eta(h)=\eta(t_h)$ for $h\in\fU$. Then
\[
 \Ind_{\cW_\fU}^{\cW}\eta\cong\bigoplus_PV_P^{\oplus m_{\eta P}},\qquad
 m_{\eta P}=|\fU|^{-1}\sum_{h\in\fU}\overline{e_\eta(h)}\tr P(h).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By induction from $\cW_\fH$,
\[
 V_P|_{C_E}\cong\bigoplus_{g\in\fG/\fH}(\chi^g)^{\oplus d_P},
 \qquad (V_P)_\chi\cong U_P\quad(\cW_\fH\text{-equivariantly}).
\]
The $\chi^g$ are distinct. By Frobenius reciprocity and Schur's lemma,
\[
 \Hom_\cW(V_P,V_Q)\cong\Hom_{\cW_\fH}(U_P,U_Q)\cong\Hom_c(P,Q),
 \qquad\dim\Hom_c(P,Q)=\delta_{PQ}.
\]
Complete reducibility gives (1).

(2) For $V$ as in (2), simultaneous diagonalization on $C_E$ gives $V=\bigoplus_\xi V_\xi$.
For $w$ above $g$ one has $wV_\chi=V_{\chi^g}$. Hence any nonzero
$\cW_\fH$-submodule $U'\subset V_\chi$ satisfies
\[
 V=\bigoplus_{w\in\cW/\cW_\fH}wU'\quad\Longrightarrow\quad V_\chi=U'
\]
by irreducibility of $V$. Thus $V_\chi\simeq U_P$ for some $P$, and
$\Hom_\cW(V_P,V)\cong\Hom_{\cW_\fH}(U_P,V_\chi)\ne0$. Apply (1).

(3) The character $|\eta|$ factors through the finite group $\fU$,
so $|\eta|=1$. Since
\[
 (\Ind_{\cW_\fU}^\cW\eta)|_{C_E}
 \cong\bigoplus_{g\in\fG/\fH}(\chi^g)^{\oplus[\fH:\fU]},
\]
every irreducible constituent contains a $\chi^g$, hence also $\chi$,
and (2) applies.

On $\fU$, $e_\eta(g)e_\eta(h)=c(g,h)e_\eta(gh)$. Averaging the
ordinary representation $\overline{e_\eta}P|_\fU$ gives
\[
 m_{\eta P}=\dim\Hom_{\cW_\fU}(\eta,V_P)
 =\dim\Hom_{\cW_\fU}(\eta,U_P)
 =\frac1{|\fU|}\sum_{h\in\fU}\overline{e_\eta(h)}\tr P(h)
\]
by Frobenius reciprocity and $(V_P)_\chi\simeq U_P$.
\end{proof}

Suppose $\fU=\langle h_0\rangle$ has order $e$. Choose $w$ above $h_0$
and $z\in S^1$ with $z^e=\chi(w^e)$. The invariance of $\chi$ under
$h_0$ gives an extension $\eta_0(aw^j)=\chi(a)z^j$ for $0\le j<e$.
All extensions are $\eta_0\xi$ with $\xi\in\widehat\fU$. Thus
\[
 \Ind_{C_E}^{\cW_\fU}\chi\cong\bigoplus_{\xi\in\widehat\fU}\eta_0\xi
\]
by Frobenius reciprocity and dimension. Since $e_{\eta_0\xi}=e_{\eta_0}\xi$
and $|e_{\eta_0}|=1$, the $e_\eta$ form an orthonormal basis for
normalized counting measure on $\fU$. Lemma~\ref{lem:clifford}(3) gives
\begin{equation}\label{eq:trace-expansion}
 \tr P(h)=\sum_\eta m_{\eta P}\,e_\eta(h)\qquad(h\in\fU).
\end{equation}

\subsection{The order relation}
\label{subsec:orderrelation}
In this subsection we combine induction from \S\ref{subsec:relative} with the character
expansion \eqref{eq:trace-expansion} of \S\ref{subsec:projective}.
At a fixed $s_0$ with $\Rea s_0>0$ the orders for the extensions of
$\chi$ are all nonnegative or all nonpositive by (H1)--(H2).

\begin{theorem}\label{thm:orders}
Let $\Rea s_0>0$, and put
\[
 n_P=\ord_{s_0}L_F(s,V_P)\quad(P\in\Irr_c(\fH)),\qquad
 M=\ord_{s_0}L_E(s,\chi).
\]
Then
\begin{equation}\label{eq:ordeq}
 \sum_P(\dim P)\,n_P=M,\qquad \sum_Pn_P^2\le M^2 .
\end{equation}
Thus $M=0$ implies $n_P=0$ for all $P$. If $|M|=1$, there is a unique
$P$ with $n_P\ne0$, and $(d_P,n_P)=(1,M)$.
\end{theorem}

\begin{proof}
Let $\fU\le\fH$ be cyclic and $\eta$ an extension of $\chi$ to $\cW_\fU$.
By Lemma~\ref{lem:clifford}(3) and inductivity,
\[
 a_\eta:=\sum_Pm_{\eta P}n_P=\ord_{s_0}L_F(s,\Ind_{\cW_\fU}^{\cW}\eta)
 =\ord_{s_0}L_{E^\fU}(s,\eta'),
\]
and transitivity of induction gives
\[
 \bigoplus_\eta\Ind_{\cW_\fU}^{\cW}\eta\cong\Ind_{C_E}^{\cW}\chi,
 \qquad \sum_\eta a_\eta=M.
\]
For $\fU=1$ we have $\eta=\chi$ and $m_{\chi P}=d_P$, proving the
first identity in \eqref{eq:ordeq}.

By (H1)--(H2),
\[
 a_\eta\ge0\ (0<\Rea s_0<1),\quad
 a_\eta\le0\ (\Rea s_0=1),\quad
 a_\eta=0\ (\Rea s_0>1).
\]
Hence $\sum_\eta|a_\eta|=|\sum_\eta a_\eta|=|M|$.
For $h\in\fH$ take $\fU=\langle h\rangle$
in \eqref{eq:trace-expansion}. Then
\[
 \Theta(h):=\sum_Pn_P\tr P(h)=\sum_\eta a_\eta e_\eta(h),
 \qquad |\Theta(h)|\le |M|.
\]
By Lemma~\ref{lem:schur}(1),
\[
 \sum_Pn_P^2=|\fH|^{-1}\sum_{h\in\fH}|\Theta(h)|^2\le M^2 .
\]
If $|M|=1$, integrality gives one nonzero $n_P$, equal to $\pm1$, and the
first identity gives $\dim P=1$ and $n_P=M$.
\end{proof}

In particular, $\ord_{s_0}L_F(s,V_P)\ne0$ implies
$\ord_{s_0}L_E(s,\chi)\ne0$ for $\Rea s_0>0$.

\begin{corollary}\label{cor:orders}
\begin{enumerate}
\item If $[c]\ne1$ in $H^2(\fH,S^1)$, every zero of $L_E(s,\chi)$
in $0<\Rea s<1$ has multiplicity at least two.
\item Fix $1/2\le\theta<1$. In $\theta<\Rea s<1$ the following are equivalent.
\begin{itemize}
\item $L_K(s,\eta)\ne0$ for every number field $K$ and unitary Hecke character $\eta$.
\item $\ord_s L_F(s,V)=0$ for every number field $F$ and finite-dimensional
continuous unitary representation $V$ of $W_F$.
\end{itemize}
In the first assertion it suffices to take $K$ Galois over $\mathbb Q$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) A simple zero would give $d_P=1$ for some $P$ by
Theorem~\ref{thm:orders}. Then $c(g,h)=P(g)P(h)/P(gh)$ is a coboundary.

(2) The one-dimensional case gives the Hecke assertion by
\S\ref{subsec:relative}. Conversely, enlarge $E$ to be Galois over
$\mathbb Q$ and decompose $V$ into irreducibles of $W_{E/F}$.
By Lemma~\ref{lem:clifford}(2) each is some $V_P$. For
$\theta<\Rea s_0<1$, Theorem~\ref{thm:orders} gives
\[
 L_E(s_0,\chi)\ne0\quad\Longrightarrow\quad
 M=0\quad\Longrightarrow\quad n_P=0.\qedhere
\]
\end{proof}

\subsection{Divisibility and pole orders}
\label{subsec:divisibility}
In this subsection we refine Corollary~\ref{cor:orders}(1) using the dimensions in
\S\ref{subsec:projective}. By the definition of $c$ and
\cite[\S1.2]{Tate}, $[c]$ is the image of the fundamental class of
$E/E^{\fH}$ under $\chi_*:H^2(\fH,C_E)\to H^2(\fH,S^1)$.

Let $t$ be the order of $[c]$ in
$H^2(\fH,S^1)$ and $g_0=\gcd_P d_P$. Taking determinants gives
\[
 c(g,h)^{d_P}=\frac{\det P(g)\det P(h)}{\det P(gh)},
 \qquad t\mid g_0\mid M
\]
by \eqref{eq:ordeq}.

Suppose $0<\Rea s_0<1$ and $n_Q=-r<0$. By Cauchy--Schwarz,
\eqref{eq:ordeq} and Lemma~\ref{lem:schur}(2),
\[
 0<M+rd_Q=\sum_{P\ne Q}d_Pn_P
 \le\bigl(|\fH|-d_Q^2\bigr)^{1/2}\bigl(M^2-r^2\bigr)^{1/2}.
\]
Since $M\ge0$, we obtain $M\ge r+1$.

\begin{remark}[Artin representations]\label{rem:artin}
For $\chi=1$ we have $\fH=\fG$, $c=1$ and $V_P=P=\rho\in\Irr(\fG)$.
Thus \eqref{eq:ordeq} reads
\[
 \sum_\rho\rho(1)n_\rho=M,\qquad \sum_\rho n_\rho^2\le M^2,\qquad
 M=\ord_{s_0}\zeta_E(s).
\]
Heilbronn \cite{Heilbronn} treated real simple zeros of $\zeta_E$.
Stark \cite[Theorem~3]{Stark} treated simple zeros in the open strip,
and Foote and Murty \cite{FM} proved the sum-of-squares inequality.
For twists by Artin representations see Yamashita \cite{Yamashita}.
In Theorem~\ref{thm:orders} the character $\chi$ of $C_E$ may have
infinite order, and the sum runs over $\Irr_c(\fH)$.

For finite-order $\chi$, each $V_P$ has finite image since
$[\,\cW:C_E\,]<\infty$ and $V_P(C_E)$ is finite.
Both $\fH\ne\fG$ and $[c]\ne1$ can occur. Let $L$ be the compositum
of the splitting fields of $X^4-2$ and $X^3-3$ over $\mathbb Q$.
Their Galois groups are dihedral of order eight and $S_3$, respectively.
Indeed, both polynomials are Eisenstein at the respective primes
$2$ and $3$. The first splitting field $\mathbb Q(2^{1/4},i)$ has degree
eight and complex conjugation inverts the rotation
$2^{1/4}\mapsto i2^{1/4}$ fixing $i$. The cubic has discriminant $-3^5$.

The fields are linearly disjoint since the quadratic subfields of the first
are $\mathbb Q(i),\mathbb Q(\sqrt2),\mathbb Q(\sqrt{-2})$, whereas
every nontrivial Galois subextension of the second contains
$\mathbb Q(\sqrt{-3})$. Write
\[
 \operatorname{Gal}(L/\mathbb Q)=D_8\times S_3,\quad
 A=Z(D_8)\times A_3,\quad E=L^A,\quad F=\mathbb Q .
\]
Since $L/E$ is abelian, the map $W_{\mathbb Q}\to\operatorname{Gal}(L/\mathbb Q)$
kills the closure of the commutator subgroup of $W_E$, hence factors through
$\cW=W_{E/\mathbb Q}$. Since $W_E$ maps onto $A$, so does $C_E$.
Let $\chi$ be the pullback of a faithful character of $A\simeq C_6$.
Odd permutations invert $A_3$, so $\fH=(D_8\times A_3)/A\subsetneq\fG$.

If $[c]=1$, a one-dimensional $P$ would extend $\chi$ via $U_P$
to $\cW_\fH$. This extension would factor through $D_8\times A_3$,
since the kernel of $\cW_\fH\to D_8\times A_3$ lies in $\ker\chi$.
But every such character kills $[D_8,D_8]=Z(D_8)$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:B} and Corollary~\ref{cor:artin}}
In this subsection we apply \S\ref{subsec:orderrelation} to each irreducible constituent
of $V$. In the Artin case $\chi=1$, and the Hecke $L$-function in
Theorem~\ref{thm:orders} is $\zeta_E$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Write $V=\bigoplus_j V_j$ with $V_j$ irreducible unitary representations
of $\cW=W_{E/F}$. Choose a character $\chi_j$ in $V_j|_{C_E}$, with
stabilizer $\fH_j$ and multiplier $c_j$. By Lemma~\ref{lem:clifford}(2),
$V_j\cong V_{P_j}$ for some $P_j\in\Irr_{c_j}(\fH_j)$.

Let $\Rea s_0>13/15$. Theorem~\ref{thm:A} over $E$ gives
\[
 M_j=\ord_{s_0}L_E(s,\chi_j)=
 \begin{cases}
 -1 & \text{if }s_0=1+i\tau,\ \chi_j=\N^{i\tau},\\
 0 & \text{otherwise}.
 \end{cases}
\]
If $M_j=0$, then $\ord_{s_0}L_F(s,V_j)=0$ by Theorem~\ref{thm:orders}.

If $M_j=-1$, then $\fH_j=\fG$ and $\nu_{i\tau}|_{C_E}=\chi_j$.
Thus $\nu_{i\tau}=V_{P_0}$ for some $P_0$ of dimension one. Since
\[
 \ord_{s_0}L_F(s,\nu_{i\tau})=\ord_{s_0}\zeta_F(s-i\tau)=-1,
\]
Theorem~\ref{thm:orders} gives $n_P=0$ for $P\ne P_0$.
Every one-dimensional subrepresentation of $V$ is unitary, so
$\Hom_{W_F}(\nu_{s_0-1},V)=0$ for $\Rea s_0\ne1$.
At $s_0=1+i\tau$ we obtain
\[
 \ord_{1+i\tau}L_F(s,V)
 =-\#\{j:V_j\cong\nu_{i\tau}\}
 =-\dim\Hom_{W_F}(\nu_{i\tau},V).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:artin}]
Assume only that $\zeta_E$ has no zeros in $1/2<\Rea s<1$.
By \S\ref{subsec:boundary} and the Euler product,
$\ord_z\zeta_E=-\mathbf1_{z=1}$ for $\Rea z>1/2$.
At $z=1$ the trivial representation already contributes
$\ord_1\zeta_F=-1$. Thus Theorem~\ref{thm:orders} with $\chi=1$ gives
\[
 \ord_z L_F(s,\rho)=-\mathbf1_{\rho=\mathbf1}\mathbf1_{z=1}
 \qquad(\rho\in\Irr(\fG),\ \Rea z>1/2).
\]
The only norm character of finite order is $\nu_0$. Hence for $\Rea s_0>1/2$,
\begin{align*}
 \ord_{s_0}L_F(s,r)
 &=\sum_k\ord_{s_0-i\tau_k}L_F(s,\rho_k)\\
 &=-\#\{k:\rho_k=\mathbf1,\ s_0=1+i\tau_k\}
 =-\dim\Hom_{W_F}(\nu_{s_0-1},r).\qedhere
\end{align*}
\end{proof}

\section{Arbitrary finite-dimensional representations}
\label{sec:realshifts}

In this section we prove Theorem~\ref{thm:C} by applying
Theorem~\ref{thm:B} of Section~\ref{sec:orders} to the unitary twists
of the irreducible constituents of $D$. Proposition~\ref{prop:counter}
shows why the real shifts are necessary.

\begin{lemma}\label{lem:normalization}
Let $E/F$ be finite Galois and $\cW=W_{E/F}$.
\begin{enumerate}
\item Every irreducible continuous finite-dimensional representation of
$\cW$ is $V\otimes\nu_t$ with $V$ irreducible unitary and $t\in\mathbb R$
unique.
\item For every continuous finite-dimensional representation $D$ of $\cW$,
$L_F(s,D)=L_F(s,D^{\rm ss})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $x>0$ let $\sigma_E(x)$ be the class of the idele
with components $x^{1/[E:\mathbb Q]}$ at infinity and $1$ elsewhere.
Then $\sigma_E(x)\in C_E^{\fG}\subset Z(\cW)$.
By \cite[(1.2.2), (1.4.6)]{Tate} and the definition of $\sigma_E$,
\[
 \N_F|_{C_E}=\|\cdot\|_E^{-1},\qquad \|\sigma_E(x)\|_E=x,\qquad
 \cW=\cW^1\times\sigma_E(\mathbb R_{>0}),\quad \cW^1=\ker\N_F.
\]
By \cite[\S4.3]{Thesis}, $C_E^1$ is compact. Since
$\cW^1/C_E^1$ embeds in $\fG$, $\cW^1$ is compact.

For irreducible $D$, Schur's lemma and continuity give
$D(\sigma_E(x))=x^z I$ for some $z\in\mathbb C$. Thus
\[
 t=-\Rea z,\qquad
 (D\otimes\nu_{-t})(\sigma_E(x))=x^{z+t}I=x^{i\Ima z}I .
\]
Averaging a Hermitian form over $\cW^1$ makes $D\otimes\nu_{-t}$
unitary. Conversely $D\cong V\otimes\nu_t$ with $V$ unitary implies
$x^{\Rea z}=x^{-t}$ for all $x>0$, proving uniqueness.

(2) Averaging over compact inertia gives exactness at each finite prime,
\[
 0\to D'\to D\to D''\to0
 \quad\Longrightarrow\quad
 0\to(D')^{I_\fp}\to D^{I_\fp}\to(D'')^{I_\fp}\to0 .
\]
Thus $L_F(s,D)=L_F(s,D')L_F(s,D'')$ by multiplicativity of the
Frobenius determinant. Apply this to a composition series of $D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Lemma~\ref{lem:normalization} gives
\[
 D^{\rm ss}\cong\bigoplus_j V_j\otimes\nu_{t_j},\qquad
 L_F(s,D)=\prod_j L_F(s,V_j\otimes\nu_{t_j})
 =\prod_j L_F(s-t_j,V_j).
\]
This proves (1). Both $\nu_{t_j}$ and $V_j\otimes\nu_{t_j}$ factor
through $W_{E/F}$, hence so does $V_j$. Theorem~\ref{thm:B} at
$s_0-t_j$ gives (2).

For $\Rea s_0>13/15+\max_jt_j$, all $\Rea(s_0-t_j)>13/15$.
Since $V_j$ is unitary, $\Hom_{W_F}(\nu_{s_0-1-t_j},V_j)=0$ unless
$\Rea s_0=1+t_j$. Thus (2) gives
\[
 \ord_{s_0}L_F(s,D)=-\sum_j\dim\Hom_{W_F}(\nu_{s_0-1-t_j},V_j)
 =-\dim\Hom_{W_F}(\nu_{s_0-1},D^{\rm ss}),
\]
proving (3).
\end{proof}

More generally, for $\Rea s_0>13/15+\min_jt_j$ put
$J(s_0)=\{j:\Rea s_0-t_j\le13/15\}$. Theorem~\ref{thm:C}(1)--(2) gives
\[
 \ord_{s_0}L_F(s,D)=\sum_{j\in J(s_0)}\ord_{s_0-t_j}L_F(s,V_j)
 -\sum_{j\notin J(s_0)}\dim\Hom_{W_F}(\nu_{s_0-1-t_j},V_j),
\]
so the zeros of $L_F(s,D)$ there are among those of the factors with
$j\in J(s_0)$. The shifts are necessary even for self-dual representations.

\begin{proposition}\label{prop:counter}
For $F=\mathbb Q$, $0<t<1/2$ and $D_t=\nu_t\oplus\nu_{-t}$,
\[
 \det D_t=1,\qquad D_t^\vee\cong D_t,\qquad
 L(s,D_t)=\zeta(s-t)\zeta(s+t).
\]
This product has simple poles at $1\pm t$ and infinitely many zeros
on each line $\Rea s=1/2\pm t$. Thus for every $\theta<1$ some $D_t$
has zeros in $\theta<\Rea s<1$.
\end{proposition}

For instance, $t=2/5$ gives $1/2+t=9/10\in(13/15,1)$.

\begin{proof}[Proof of Proposition~\ref{prop:counter}]
For $D_t=\nu_t\oplus\nu_{-t}$, the identities $\nu_t^\vee=\nu_{-t}$ and $\nu_t\nu_{-t}=1$ give
\[
 \det D_t=1,\qquad D_t^\vee\cong D_t,\qquad
 L(s,D_t)=\zeta(s-t)\zeta(s+t).
\]
For infinitely many $\gamma\ne0$, Hardy's theorem \cite{Hardy} gives
$\zeta(1/2+i\gamma)=0$. Hence
\[
 L(1/2\pm t+i\gamma,D_t)=\zeta(1/2+i\gamma)\zeta(1/2\pm2t+i\gamma)=0,
\]
since $\gamma\ne0$ excludes a pole.

The poles at $1\pm t$ are simple since $\zeta(1+2t)>0$ and
$\zeta(1-2t)<0$. Indeed
\[
 (1-2^{1-x})\zeta(x)=\sum_{n\ge1}(-1)^{n-1}n^{-x}>0\qquad(0<x<1).
\]
Given $\theta<1$, choose $\max(0,\theta-1/2)<t<1/2$.
Then $\theta<1/2+t<1$.
\end{proof}

\begin{remark}\label{rem:shifts}
In Theorem~\ref{thm:C}(2) the half-plane $\Rea s>13/15+t_j$ depends
on the constituent. Proposition~\ref{prop:counter} excludes a common
zero-free half-plane $\Rea s>\theta$ with $\theta<1$ independent of the
shifts, even for $D\cong D^\vee$ with $\det D=1$.

Likewise, the Riemann hypothesis for unitary Weil representations would
give, for each $j$,
\[
 t_j<\Rea s_0<1+t_j,\qquad \ord_{s_0}L_F(s-t_j,V_j)\ne0
 \quad\Longrightarrow\quad \Rea s_0=1/2+t_j.
\]
\end{remark}

\section{The limiting exponent \texorpdfstring{$13/15$}{13/15}}
\label{sec:threshold}

In this section we minimize the larger of the two exponents required
by the proof in Section~\ref{sec:proof}. The conclusion concerns the
specific estimates of Sections~\ref{sec:direct} and~\ref{sec:high}
with $l_x+l_y+\ell=1$, $h=1-l_x+\ell$ and $B=11/12-\ell/4$.

For $\ell,b\ge0$ we compare the limiting exponents in the two
estimates. Beyond the range of Definition~\ref{def:geometry}
we compare only the formulas. To obtain a strict saving over
$C(\beta)$ from both bounds we need
\begin{align}
 \beta&>B_{\rm low}(\ell)=\frac{11}{12}-\frac\ell4+\frac{\pos{5\ell-1}}8,
 \label{eq:need-low}\\
 \beta&>B_{\rm min}(\ell,b)=\frac23+\ell+\frac b6 .
 \label{eq:need-floor}
\end{align}
By Proposition~\ref{prop:direct} and Remark~\ref{rem:direct-beyond},
\[
 |J_\psi(Z)|\ll Z^{C(B_{\rm low}(\ell))+\eps},\qquad
 C(B_{\rm low}(\ell))<C(\beta)\iff B_{\rm low}(\ell)<\beta.
\]
Lemma~\ref{lem:outer}(2) applies only beyond $Z^{h+\zeta}$,
so we must include $d=h$. For the lowest class take $R=1$ and
let $a_f\downarrow1/2$ in \eqref{eq:Phi}. Then
\[
 \Phi_0(h;\tfrac12,1)+C(B)-16e
 =\tfrac12+\tfrac56h-\tfrac12(l_y+\ell)-\tfrac{4+b}6
 =\ell .
\]
In the proof of Proposition~\ref{prop:high} we impose
$\ell+(a_f-1/2)+\zeta<C(B)$ and then choose $e$ sufficiently small.
At the limiting exponent we need $\ell<C(\beta)$, equivalently
\eqref{eq:need-floor}.

For $P_a=Z^b\ge1$ as in \cite[Proposition~3.8]{Hu},
\[
 \max\{B_{\rm low},B_{\rm min}\}
 \ge\frac{4B_{\rm low}+B_{\rm min}}5
 =\frac{13}{15}+\frac b{30}+\frac{\pos{5\ell-1}}{10}.
\]
Equality with $13/15$ requires $b=0$, $\ell\le1/5$ and
$B_{\rm low}=B_{\rm min}$, hence $(\ell,b)=(1/5,0)$.
Conversely this pair gives equality and $h=4/5$.

At these limiting parameters, for $d=h$ and $R'=1-2\delta'/3$,
\[
 \Phi_0(h;a',R')-16e=\delta'(1/2-2h/3)=-\delta'/30
 \longrightarrow 0\qquad(\delta'\downarrow0).
\]
We therefore fix $B>13/15$ before choosing $a_f$ and the error parameters.

\begin{remark}[Dependence of the limiting exponents on zero estimates]\label{rem:no-zeros}
The direct estimate \eqref{eq:need-low} uses no zero-free region
in the open critical strip. The bound \eqref{eq:need-floor} uses only $R=1$ for the lowest
class. Improving the count in every class $a'>a_f$, even to zero,
would leave this bound unchanged.

Thus an improvement requires a sharper direct estimate and, if
$\ell+b/6\ge1/5$, a sharper estimate for the lowest class as well.
\end{remark}

\begin{remark}[Zeros of characters of infinite order]\label{rem:where}
For $u\ne1$ the two bounds \eqref{eq:intro-two-uses} follow from
\GRHf$(F)$, and $\zeta_F^S(6z)$ converges absolutely at $\Rea z=z_0$.
For $u=1$ Lemma~\ref{lem:principal} evaluates both zeta residues.

Zeros of characters of infinite order enter through
\[
 L_F^S(s,\psi\bar\chi_u)^{-1},\qquad L_F^S(s,\psi)^{-1}
\]
and the definition of the classes $a'>a_f$
(Lemma~\ref{lem:detector}(4)). For these classes
Lemma~\ref{lem:count} gives $O(U^{1-2\delta'/3+\eps}(1+T_1)^A)$
frequencies, as required in Lemma~\ref{lem:scalar}(2).
\end{remark}

\begin{remark}[Comparison with earlier estimates]\label{rem:compare}
For $1/2<a_f\le51/100$ the exponent for the lowest class is
\[
 \begin{cases}
 \ell+(a_f-\tfrac12)(1+3\ell)
 &\text{in \cite[Proposition~8.22, (90), pp.~69--70]{MarkedV2}},\\
 \ell+(a_f-\tfrac12)&\text{here at }d=h,\ e=\eta=0 .
 \end{cases}
\]
In the earlier argument the numerator is estimated by convexity on
$\Rea w=1-a'-6e$, and the frequencies are grouped by the sizes of
the prime sums \cite[(13.17)--(13.20)]{NF3}. Theorem~\ref{hyp:grh}
allows us to use $\Rea w=1/2+\eta$ and \eqref{eq:intro-two-uses}
instead. The limiting conditions are \eqref{eq:need-low}
and \eqref{eq:need-floor}.
\end{remark}

\appendix
\section{Cubic and mixed estimates for allowed generators}\label{app:cubic}

In this appendix we prove the cubic large sieve and the mixed
quadratic and cubic estimate used in Lemma~\ref{lem:energy} of
Section~\ref{sec:direct}. Heath-Brown \cite{HB} proved the cubic
large sieve over $\mathbb Q(\sqrt{-3})$. Over $F$ we follow the
iteration of Blomer, Goldmakher and Louvel
\cite[Theorem~1.3, \S3]{BGL} for the allowed generators, using
the orbital Poisson summation formula of \cite[Lemma~3.6]{Hu}
with the measures of \S\ref{subsec:paired}. These estimates enter
\cite[Lemmas~4.7--4.8]{Hu}.

Write $a\sim M$ for $M\le q_a<2M$ and $a\sim^* M$ if also $a$ is
squarefree. All ideals are integral and prime to $S$. For squarefree
$b$ and $a\in R$ put $\xi_b(a)=\chi_b(a)^2$, using the residue
character modulo $b$ extended by zero when $(a,b)\ne1$. For an ideal
argument $a$ we evaluate at its allowed generator. In this case
$\xi_b(a)=\chi_a(b)^2$ by reciprocity. For $M,N\ge1$ write
\[
 \mathcal S_\lambda(a)=\sum_{b\sim^* N}\lambda_b\xi_b(a),\qquad
 \|\lambda\|_2^2=\sum_{b\sim^* N}|\lambda_b|^2,
\]
and set
\[
 B(M,N)=\sup_{\|\lambda\|_2\le1}\sum_{a\sim^* M}|\mathcal S_\lambda(a)|^2,
 \qquad
 A(M,N)=\sup_{\|\lambda\|_2\le1}\sum_{a\sim M}|\mathcal S_\lambda(a)|^2.
\]
Subdivide any fixed enlargement into dyadic intervals. Extend $\lambda$ by zero outside $b\sim^* N$. Both suprema
are invariant under $\xi_b\mapsto\bar\xi_b$. Reciprocity and duality give
$B(M,N)=B(N,M)$. We prove
\begin{equation}\label{eq:cubicapp}
 B(M,N)\ll_\eps (2MN)^\eps\bigl(M+N+(MN)^{2/3}\bigr),
\end{equation}
which gives \cite[Lemma~4.5, (4.13)]{Hu} by dyadic summation. Below $\ll_*$ permits
$(2MN)^\eps$ for every $\eps>0$.

\paragraph{A shorter estimate sufficient for Lemma~\ref{lem:energy}.}
We first prove
\begin{equation}\label{eq:cubic-short}
 B(M,N)\ll_* M+NM^{3/4}.
\end{equation}
This avoids the iteration below. Put $Q=M+N^2$. For each squarefree
$b\sim N$, primitivity and finite Parseval give
\[
 \xi_b(a)=\sum_{r\bmod b}^{*}c_b(r)\mathbf e_S(ar/b),\qquad
 \sum_{r\bmod b}^{*}|c_b(r)|^2\le1 .
\]
Indeed the local Fourier sum at a nonunit vanishes by the nontriviality
of the cubic character at each prime dividing $b$. For $b=(1)$ use
the constant character. Take one balanced allowed generator for each
$a\sim M$. Then $a/\ell_Q$ lies in a fixed compact subset of $F_S$.
For $h\in R$,
\[
 h-r/b+r'/b'\ne0\quad\Longrightarrow\quad
 Q|h-r/b+r'/b'|_S\ge Q/(q_bq_{b'})>1/4.
\]
Apply the Poisson majorant of Lemma~\ref{lem:gram} with scale $Q$ and
Fourier support in $|y|_S<1/4$. Only identical reduced fractions
modulo $R$ contribute. Hence $A(M,N)\ll M+N^2$.

For squarefree $a$, reciprocity gives
\[
 \mathcal S_\lambda(a)^2=\sum_{N^2\le q_u<4N^2}\xi_a(u)c(u),\qquad
 c(u)=\sum_{b_1b_2=u}\lambda_{b_1}\lambda_{b_2},\qquad
 \sum_u|c(u)|^2\ll_* \|\lambda\|_2^4
\]
by Cauchy--Schwarz and the divisor bound. No squarefreeness of $u$
is needed. Transposing the two matrices for $A(N^2,M)$ and $A(2N^2,M)$
therefore gives
\[
 \sum_{a\sim^* M}|\mathcal S_\lambda(a)|^4
 \ll_* (N^2+M^2)\|\lambda\|_2^4 .
\]
Cauchy--Schwarz and the first bound yield
\[
 B(M,N)\ll_* \min\{M+N^2,M^{1/2}(N+M)\}\ll M+NM^{3/4},
\]
by splitting at $N=M^{3/4}$.

\paragraph{Poisson summation for \eqref{eq:cubicapp}.}
For $\|\lambda\|_2\le1$ we have
\[
 \sum_{a\sim^* M}|\mathcal S_\lambda(a)|^2\le\sum_{[a]\ne0}W(q_a/M)\Big|\sum_b\lambda_b\xi_b(a)\Big|^2
\]
where $[a]\in\Gamma\backslash(R\setminus\{0\})$ and
$0\le W\in C_c^\infty(0,\infty)$ with $W\ge1$ on $[1,2]$.
The diagonal is $O(M)$ by ideal counting and $[R^\times:\Gamma]<\infty$.

For $b_1\ne b_2$ write
\[
 b_1=gu,\quad b_2=gv,\quad (u,v)=(u,g)=(v,g)=1,\quad
 u,v\sim^* H,\quad H=N/q_g.
\]
Since $u\ne v$, we have $H>1$ (otherwise $q_u,q_v<2$).
By M\"obius inversion,
\[
 \xi_{b_1}(a)\overline{\xi_{b_2}(a)}
 =\xi_u(a)\bar\xi_v(a)\sum_{e\mid g,\,e\mid a}\mu_F(e).
\]
Putting $a=ea'$ gives the factor $\xi_u(e)\bar\xi_v(e)$.

Each local component of $f=\xi_u\bar\xi_v\bmod uv$ is nontrivial,
so $f$ is primitive and nonprincipal. For the additive character
$\mathbf e_S$ of $F_S$, put
$\tau(\xi_u)=\sum_{r\bmod u}\xi_u(r)\mathbf e_S(r/u)$.
Substituting $a'=vr+us$ ($r\bmod u$, $s\bmod v$) gives
\begin{align*}
 \sum_{a'\bmod uv} f(a')\mathbf e_S(ka'/uv)
 &=\tau(\xi_u)\overline{\tau(\xi_v)}
 \bar\xi_u(k)\xi_v(k)\xi_u(v)\bar\xi_v(u)\\
 &=\tau(\xi_u)\overline{\tau(\xi_v)}\bar\xi_u(k)\xi_v(k)
\end{align*}
by $\xi_v(-1)=1$ and reciprocity. At a prime dividing both $k$ and
$uv$ the local sum vanishes. Since $R^\perp=R$, the pairing modulo
$u$ is perfect, so Plancherel gives $|\tau(\xi_u)|^2=q_u$.

Choose $\phi\in C_c^\infty(F_S^\times)$ with
$\int_{T_0}\phi(t\ell_x)\,dt=W(x)$, and put
$W^\vee(x)=\int_{T_0}\widehat\phi(t\ell_x)\,dt$ using the negative
Fourier sign. Integrating over $T_0/\Gamma$ unfolds the sum over
$\Gamma$-orbits. In \cite[(3.31)]{Hu} the term at zero vanishes
since $uv\ne1$ and $f(0)=0$. The dual zero term vanishes since
$\sum_{a\bmod uv}f(a)=0$ by nonprincipality.
The covolume of $uvR$ is $q_uq_v$. Thus the contribution at
$[k]\ne[0]$ for fixed $u,v,e$, before multiplication by
$\mu_F(e)\lambda_{gu}\overline{\lambda_{gv}}$, is
\[
 \xi_u(e)\bar\xi_v(e)
 \frac{\tau(\xi_u)\overline{\tau(\xi_v)}}{\sqrt{q_uq_v}}
 \bar\xi_u(k)\xi_v(k)\,
 \frac{M}{q_e\sqrt{q_uq_v}}\,
 W^\vee\!\left(\frac{M q_k}{q_e q_u q_v}\right).
\]
For $k=\epsilon k_0$ with $k_0$ allowed and $\epsilon\in R^\times/\Gamma$,
$\bar\xi_u(k)\xi_v(k)=\bar\xi_u(\epsilon)\xi_v(\epsilon)
\bar\xi_u(k_0)\xi_v(k_0)$.

Put $D_e=q_eH^2/M$. For $L\le q_k<2L$ write
\[
 \frac{M q_k}{q_e q_u q_v}=\frac L{D_e}y,\qquad
 y=\frac{q_k}L\frac H{q_u}\frac H{q_v}\in[1/4,2].
\]
Let $\varphi\in C_c^\infty(0,\infty)$ equal one on $[1/4,2]$.
Put $F_t(x)=\varphi(e^x)W^\vee(te^x)$ for $t>0$. The estimates
following \cite[(3.31)]{Hu} and two integrations by parts give
\[
 \max_{0\le j\le2}\|F_t^{(j)}\|_\infty+\|\widehat F_t\|_1
 \ll w(t):=(1+t)^{-5}(1+|\log t|)^c
\]
for a fixed $c$. Fourier inversion at $x=\log y$ separates the norms by
\[
 y^{i\nu}=(q_k/L)^{i\nu}(H/q_u)^{i\nu}(H/q_v)^{i\nu}.
\]

Extend these separated factors to all $(u,g)=(v,g)=1$ and impose
$\mathbf1_{(u,v)=1}=\sum_{d\mid u,v}\mu_F(d)$.
For fixed $d,\epsilon,\nu$, factor out $M/(q_eH)$. The remaining
coefficients satisfy
$|\alpha_u|,|\beta_u|\le\mathbf1_{d\mid u}(H/q_u)^{1/2}|\lambda_{gu}|$.
By Cauchy--Schwarz,
\[
 \Big|\sum_{k_0\sim L}(q_{k_0}/L)^{i\nu}
  \Big(\sum_u\alpha_u\bar\xi_u(k_0)\Big)
  \Big(\sum_v\beta_v\xi_v(k_0)\Big)\Big|
 \le A(L,H)\|\alpha\|_2\|\beta\|_2 .
\]
Here $\|\alpha\|_2\|\beta\|_2\le\sum_{u:\,d\mid u}|\lambda_{gu}|^2$.
Summing in $d,\epsilon,L$ and integrating in $\nu$ bounds the
contribution for fixed $g,e$ by
\begin{equation}\label{eq:dual-dyads}
 |\mathcal E_{g,e}|\ll \frac M{q_e H}
 \sum_u\tau_F(u)|\lambda_{gu}|^2
 \sum_{L=1,2,4,\ldots}w(L/D_e) A(L,H),
\end{equation}
where $\tau_F$ counts ideal divisors. Geometric summation gives
\[
 \sum_{L=1,2,4,\ldots} w(L/D)L^\rho\ll D^\rho
 \qquad(D>0,\quad 1/3\le\rho\le3)
\]
uniformly, even for $D<1$. Moreover,
\[
 \sum_g\sum_{e\mid g}\sum_u\tau_F(u)|\lambda_{gu}|^2
 \le\sum_b\tau_F(b)^2|\lambda_b|^2\ll_*1 .
\]
Thus $A(L,H)\ll LH$ gives $B(M,N)\ll_*M+N^2$,
since $MD_e/q_e=H^2$.

\paragraph{Iteration.}
Suppose $B(X,Y)\ll_* X^\alpha+Y+(XY)^{2/3}$ for
$4/3<\alpha\le2$. By symmetry we may start with $\alpha=2$.
Write
\[
 a=a_1a_2^2a_3^3,\quad (a_1,a_2)=1,\quad
 a_1\sim^* X_1,\quad a_2\sim^* X_2,\quad a_3\sim X_3 .
\]
There is no restriction on $(a_1a_2,a_3)$. Put
$X=\max(X_1,X_2)$ and $P=X_1X_2X_3/X$. Since
\[
 \xi_b(a)=\xi_b(a_1)\bar\xi_b(a_2)\mathbf1_{(a_3,b)=1},
\]
fixing $a_3$ and the $a_i$ with smaller $X_i$ only multiplies
$\lambda_b$ by factors of modulus $\le1$. Drop $a\sim L$ and
$(a_1,a_2)=1$ after squaring the sum over $b$. There are $O(P)$
choices of the fixed ideals, with
\[
 \max(P^3,P^{3/2}X)\le X_1X_2^2X_3^3\asymp L .
\]
Summing $P B(X,H)$ over the dyadic intervals gives
\[
 A(L,H)\ll_{\eta,\alpha}(2LH)^\eta
 \bigl(L^\alpha+L^{1/3}H+(LH)^{2/3}\bigr)\qquad(0<\eta<1).
\]
Insert this in \eqref{eq:dual-dyads}. For
$\rho=\alpha,1/3,2/3$ we have
\[
 \sum_{L=1,2,4,\ldots}w(L/D_e)(2LH)^\eta L^\rho
 \ll (2HD_e)^\eta D_e^\rho,\qquad HD_e=q_eH^3/M\le N^3 .
\]
Apart from the divisor sum in \eqref{eq:dual-dyads} and
$(2N^3)^\eta$, the three bounds are
\[
 T_1=M^{1-\alpha}q_e^{\alpha-1}H^{2\alpha-1},\qquad
 T_2=(MH/q_e)^{2/3},\qquad T_3=M^{1/3}Hq_e^{-1/3}.
\]
For $M\le q_eH$ we have
$T_1/T_3=(q_eH/M)^{\alpha-2/3}H^{\alpha-4/3}\ge1$,
and for $M>q_eH$ we have $T_2/T_3=(M/(q_eH))^{1/3}>1$.
Since $q_e\le q_g$ and $H=N/q_g$,
\[
 B(M,N)\ll_* M+M^{1-\alpha}N^{2\alpha-1}+(MN)^{2/3}.
\]
For $M\ge M_0=N^{2-3/(3\alpha-1)}$ we have
$M^{1-\alpha}N^{2\alpha-1}\le(MN)^{2/3}$.

For $M<M_0$ put $M'=(2MN)^\delta M_0$, $0<\delta<1$.
For $MN$ large the prime ideal theorem \cite{Landau} gives a set $\mathcal P$
of $\lceil5/\delta\rceil+5$ primes outside $S$ with
$M'/M\le q_p<2M'/M$. Partition $a,b$ separately by divisibility
at $\mathcal P$. Since $\prod_{p\in\mathcal P}q_p>4MN>q_aq_b$,
each pair of nonempty classes admits a common $p\in\mathcal P$
with $p\nmid ab$. Thus
\[
 \xi_b(a)=\bar\xi_b(p)\xi_b(pa),\qquad
 pa\ \text{squarefree},\quad M'\le q_{pa}<4M'.
\]
The map $a\mapsto pa$ is injective. By Cauchy--Schwarz over the
$O_\delta(1)$ pairs,
$B(M,N)\ll_\delta B(M',N)+B(2M',N)$.

Since $M_0\le (M_0N)^{2/3}=N^{2-2/(3\alpha-1)}$, choosing
$\delta$ sufficiently small at each step absorbs $(2MN)^{O(\delta)}$
and gives in both ranges
\[
 B(M,N)\ll_* M+N^{2-2/(3\alpha-1)}+(MN)^{2/3}.
\]
Transposition restores the induction hypothesis with
$\alpha'=2-2/(3\alpha-1)$. Since
\[
 \alpha'-4/3=\frac{2}{3\alpha-1}(\alpha-4/3)
 \le\tfrac23(\alpha-4/3),
\]
finitely many steps give $\alpha\le4/3+\eps/2$. Use the better
of the two orientations with the factor $(2MN)^{\eps/2}$ and
$\min(M,N)^{4/3}\le(MN)^{2/3}$ to obtain \eqref{eq:cubicapp}.

\paragraph{The mixed estimate.}
We prove Hu's estimate \cite[Lemma~4.7, (4.16)]{Hu} by the
factorization of \cite[Lemma~14.2]{QRH}, keeping both coprimality conditions.
In this paragraph $K,N,B,L\ge1$ are norm bounds and $\ll_*$
allows $(2KNBL)^\eps$ for every $\eps>0$. Let $k,n,P$ be squarefree,
$q_k\le K$, $q_n\asymp N$, $q_P\asymp L$ and let $b$ be unrestricted
with $q_b\asymp B$.
For coefficients $|a(P)|,|\beta(n,b)|\le1$ depending only on
the indicated variables put
\[
 T_k=\sum_P\frac{a(P)}{\sqrt{q_P}}\mathbf1_{(P,k)=1}
       \sum_{n,b}\beta(n,b)\chi_k(nb)^3
          \bar\xi_P(n)\mathbf1_{(P,b)=1}.
\]
In the quadratic large sieve of Goldmakher and Louvel \cite[Definition~1, Theorem~1.1]{GL} take modulus
$\prod_{\fp\in S_f}\fp$, with $S_f$ the finite places of $S$.
For squarefree $j$ let $\eta_j$ be the primitive character of
$F(\sqrt j)/F$, trivial if $j=(1)$. By reciprocity and tame
ramification outside $S$,
\[
 \eta_j(k)=\chi_k(j)^3=\chi_j(k)^3,\qquad
 \eta_j^2=1\ \text{on }C_F,\quad \eta_{j,\infty}=1,\quad
 \prod_{\fp\notin S}\fp^{v_\fp(\ff_{\eta_j})}=j
\]
for squarefree $k$. We verify the family conditions as in
\cite[Lemma~6.4]{PR} and \cite[(4.12)]{Hu}.
Allowed generators define a homomorphism on exterior ideals
$j\mapsto[j]_S\in\prod_{v\in S}F_v^\times/F_v^{\times2}$
with finite image. If $(i,j)=1$ and $[i]_S=[j]_S$, then
$(\eta_i\eta_j)_v=1$ for $v\in S$ and $\ff_{\eta_i\eta_j}=ij$.

Write $nb=jt^2$ with $j$ squarefree. We adapt the argument of
\cite[Lemma~5.5]{QRH} to $F$, following \cite[Lemma~4.6]{Hu}.
For arbitrary $C(n,b)$ we obtain
\begin{equation}\label{eq:weightedquad}
 \sum_k\Big|\sum_{n,b}C(n,b)\chi_k(nb)^3\Big|^2
 \ll_* (K+NB)\sum_{n,b}q_t|C(n,b)|^2 .
\end{equation}
Indeed $\chi_k(nb)^3=\chi_k(j)^3\mathbf1_{(k,t)=1}$.
Write $C_t(j)=\sum_{nb=jt^2}C(n,b)$. Applying Cauchy--Schwarz
in $t$ with $\sum_{q_t\ll\sqrt{NB}}q_t^{-1}\ll\log(2NB)$ and then
the quadratic sieve in $j$, we obtain
\begin{align*}
 \sum_k\Big|\sum_{n,b}C(n,b)\chi_k(nb)^3\Big|^2
 &\ll_*\sum_t q_t\sum_{k:\,(k,t)=1}
       \Big|\sum_{j} C_t(j)\chi_k(j)^3\Big|^2\\
 &\ll_* \sum_t q_t(K+NB/q_t^2)\sum_j|C_t(j)|^2 .
\end{align*}
Here we drop $(k,t)=1$ after squaring and use $q_j\ll NB/q_t^2$.
For fixed $j,t$, Cauchy--Schwarz gives
\[
 |C_t(j)|^2\le\tau_F(jt^2)\sum_{nb=jt^2}|C(n,b)|^2,
\]
which proves \eqref{eq:weightedquad}.

Moreover, uniformly in $n$, writing $b=gw^2$ with $g$ squarefree
gives $t=cw$ for $c=(n,g)$ and
\[
 \sum_b q_t\ll\sum_{c\mid n}\sum_{q_w^2\ll B/q_c}
 q_c q_w\,\frac{B}{q_c q_w^2}\ll_* B.
\]

Expand the two restrictions in $T_k$ by M\"obius inversion and set
\[
 S_{D,E}(n)=\sum_{P:\,D\mid P,\,E\mid P}
       \frac{a(P)}{\sqrt{q_P}}\bar\xi_P(n),\qquad
 C_D(n,b)=\beta(n,b)\sum_{E\mid b}\mu_F(E)S_{D,E}(n).
\]
Then $T_k=\sum_{D\mid k}\mu_F(D)\sum_{n,b} C_D(n,b)\chi_k(nb)^3$.
The divisors $D,E$ may overlap. Apply Cauchy--Schwarz in $D\mid k$,
drop $D\mid k$ after squaring, and use \eqref{eq:weightedquad}.
Cauchy--Schwarz in $E\mid b$ and
$\sum_{b:E\mid b}q_t\le\sum_b q_t\ll_*B$ then give
\begin{align*}
 \sum_k|T_k|^2
 &\ll_* (K+NB)\sum_D\sum_{n,b}q_t|C_D(n,b)|^2\\
 &\ll_* (K+NB)B\sum_{D,E}\sum_n|S_{D,E}(n)|^2\\
 &\ll_* (K+NB)B\bigl(N+L+(NL)^{2/3}\bigr)
       \sum_P\frac{\tau_F(P)^2|a(P)|^2}{q_P}\\
 &\ll_* (K+NB)B\bigl(N+L+(NL)^{2/3}\bigr)
\end{align*}
by \eqref{eq:cubicapp}. With $K=C Z^H\ge q_{d_1}$ and
$(N,B,L)=(Z^v,Z^{\ell_b},Z^{z_a})$, the contribution to the exponent in Lemma~\ref{lem:energy} is
\[
 \max(H,v+\ell_b)+\ell_b+\max\{v,z_a,2(v+z_a)/3\}
 =\max(H,v+\ell_b)+\ell_b+v+z_a-u_0 .
\]
The factor $q_P^{-1/2}$ is already included. Alternatively, using
\eqref{eq:cubic-short} on each $S_{D,E}$ replaces $N+L+(NL)^{2/3}$
by $N+LN^{3/4}$. Since
\[
 \max\{v,z_a+3v/4\}=v+z_a-\min\{z_a,v/4\},
\]
this gives the alternative value of $u_0$ in Lemma~\ref{lem:energy}.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\\
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}

\end{document}